\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,amsthm,microtype}
\usepackage[paper=a4paper,left=27.5mm,right=27.5mm,top=27mm,bottom=29mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage{booktabs,xcolor,fancyhdr,enumitem}
\definecolor{ink}{RGB}{21,52,79}
\definecolor{ocean}{RGB}{6,99,107}
\usepackage{titlesec}
\usepackage[bookmarksnumbered=true,colorlinks=true,allcolors=ocean,
pdftitle={Tensor recognition for finite simple groups of type A},
pdfsubject={Complex fusion categories with the character ring of a projective special linear group},
pdfauthor={S\'ebastien Palcoux},
pdfkeywords={fusion categories, character rings, Drinfeld centers, cyclic Sylow subgroups, projective special linear groups}]{hyperref}
\usepackage{bookmark}
\usepackage[capitalize,noabbrev]{cleveref}
\usepackage{needspace}
\titleformat{\section}{\Large\bfseries\color{ink}}{\textcolor{ocean}{\thesection}}{0.65em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{0.65em}{}
\titleformat{\subsubsection}{\normalsize\bfseries\color{ink}}{\thesubsubsection}{0.65em}{}
\newtheoremstyle{mainth}{9pt plus 2pt minus 2pt}{8pt plus 2pt minus 2pt}{\itshape}{}{\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{mainth}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{mainthm}{Main theorem}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Rep}{Rep}

\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\St}{St}

\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\stage}[1]{\par\medskip\noindent{\bfseries\color{ocean}#1.}\enspace}
\setlist[enumerate]{itemsep=3pt,topsep=4pt,parsep=1pt}
\hypersetup{bookmarksdepth=2}
\title{\color{ink}Tensor recognition for\\finite simple groups of type \(A\)}
\author{S\'ebastien Palcoux}
\date{\small\itshape GPT-6.3 Astra assisted with the research and preparation of this manuscript.\\
Complete human verification is pending.}

\begin{document}
\pdfbookmark[0]{Title and abstract}{title-page}
\maketitle
\begin{abstract}
Let \(q\) be a prime power and let \(n\ge 2\) with
\((n,q)\notin\{(2,2),(2,3)\}\). Set \(G=\mathrm{PSL}_n(q)\).
We prove that every complex fusion category whose Grothendieck
ring is isomorphic as a based ring to the complex character ring
of \(G\) is tensor equivalent to \(\mathrm{Rep}_{\mathbb C}(G)\).
The modular action on the Drinfeld center associates signed integral
vectors to cyclic Sylow subgroups. For \(n=2\) we use inversion on such a
subgroup. For \(n\ge 3\), let \(r\) be the odd member of
\(\{n-1,n\}\). Moments of a transvection class sum relate the
vectors to ordinary characters. If \(r\) is prime, interpolation
and a degree bound rule out simplicity of the center. If \(r\) is
composite, comparison with shorter cycles of prime length forces
a simple object in the center to lift the Steinberg character,
again ruling out simplicity.
The proof requires no precomputed character tables or computer
verification.
\end{abstract}

\pdfbookmark[0]{Contents}{contents}
\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{2.2em}}
\fontsize{10.5}{12.8}\selectfont\tableofcontents
\makeatother
\endgroup
\clearpage

\pdfbookmark[0]{Main theorem}{main-theorem}
\markboth{Introduction}{}
\section*{Introduction}
A character ring records the multiplicity of each irreducible
in each tensor product. It does not record the isomorphisms
that relate the two ways of parenthesizing a triple product.
We ask how much freedom remains in these isomorphisms once
the multiplication table is fixed.

\smallskip
\noindent
Let \(q=p^f\) and let \(G=A_{n-1}(q)=\PSL_n(q)\) be nonabelian
simple. Write \(R(G)\) for the Grothendieck ring of
finite-dimensional complex representations, with the irreducible
characters as its distinguished basis.

\begin{mainthm}
If \(\mathcal C\) is a complex fusion category and
\(K_0(\mathcal C)\cong R(G)\) as based rings, then
\[
                  \mathcal C\simeq_\otimes\Rep_{\CC}(G).
\]
\end{mainthm}

\noindent
The theorem asserts existence of a tensor equivalence. It leaves the
induced bijection of bases unspecified. We assume no braiding, fibre
functor or integral form of the associator. The result covers the
untwisted series \(A\) in every dimension and over every finite
field for which the group is simple, including nontrivial scalar
quotients. The unitary series \({}^{2}A\) lies outside its scope.

\smallskip
\noindent
An object of the Drinfeld center \(Z(\mathcal C)\) carries a
coherent family of isomorphisms for moving it past every object
of \(\mathcal C\) in a tensor product. Our first step reduces the
theorem to finding a nontrivial proper fusion subcategory of
\(Z(\mathcal C)\). Even a single nonunit simple object of
prime-power dimension there suffices
(Proposition~\ref{prop:braidend}).

\subsection*{The three cases}
The categories and ordinary representations are over \(\CC\).
The prime \(p=\operatorname{char}(\mathbb F_q)\) enters through
the group \(G\). For instance, the degree of the Steinberg character is
\(q^{n(n-1)/2}\), a power of \(p\). A simple object of the center
whose image under the forgetful functor has this character
would therefore suffice.

\smallskip
\noindent
To obtain information about the center we use cyclic Sylow
\(\ell\)-subgroups for primes \(\ell\ne p\).
For \(n=2\) we choose an odd prime dividing \(q-1\) or \(q+1\).
For \(n\ge3\), let \(r\) be the odd member of \(\{n,n-1\}\).
We choose \(\ell\) so that \(q\) has order \(r\) modulo \(\ell\).
When \(r\) is composite, we also use primes for which that order
is a prime \(s\) with \(n/2<s\le n-2\).

\bigskip
{\small
\renewcommand{\arraystretch}{1.24}
\noindent
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\toprule
\textbf{Range} & \textbf{Decisive step} & \textbf{Conclusion}\\
\midrule
\(n=2\) & Inversion and a relation of degree zero
   & Corollary~\ref{cor:Aone}\\
\(r\) prime & Interpolation and a lower bound
   & Theorem~\ref{thm:sylowAprime}\\
\(r\) composite & Comparison with shorter cycles
   & Theorem~\ref{thm:sylowLeviSinger}, Lemma~\ref{lem:longAarith}\\
\bottomrule
\end{tabular*}
\par}
\medskip
\noindent
All three arguments use Proposition~\ref{prop:braidend}.
After completing the proof we deduce a divisibility statement
for restriction to a Sylow \(p\)-subgroup
(Corollary~\ref{cor:sylowfinal}).

\vfill
{\small\noindent
\textbf{2020 Mathematics Subject Classification.}
Primary 18M20. Secondary 20C33, 20D06, 20C15.\par
\smallskip\noindent
\textbf{Keywords.} Fusion categories, character rings, Drinfeld centers,
cyclic Sylow subgroups, projective special linear groups.\par}
\clearpage

\bookmarksetup{startatroot}
\section{How the proof works}
\label{sec:intro}

The conjecture in \cite[Conjecture 1.2]{PalcouxHexagon} predicts
that the fusion rules of \(\Rep_{\CC}(G)\) determine its tensor
category for every nonabelian finite simple group \(G\).
The example following that conjecture shows why the nonabelian
hypothesis matters. On finite-dimensional complex vector spaces
graded by \(C_2=\{0,1\}\), change the associator in degrees
\(a,b,c\) by the factor \((-1)^{abc}\). The pentagon holds
because this factor is a normalized \(3\)-cocycle. Its value at
\((1,1,1)\) is \(-1\), whereas every normalized \(3\)-coboundary
takes value \(1\) there. As \(C_2\) has no nontrivial automorphism,
the two categories are tensor inequivalent
\cite[Proposition 2.6.1 and Remark 2.6.2]{EGNO}.
Both have the fusion rules of \(\Rep_{\CC}(C_2)\).

\stage{Earlier results}
In the case of \(\PSL_2(4)\cong A_5\), Etingof, Nikshych and
Ostrik \cite[Theorem 9.12]{ENO} need only simplicity and
Frobenius--Perron dimension \(60\) to recognize
\(\Rep_{\CC}(A_5)\). In general the based ring supplies more
information than the dimension alone. It recovers the ordinary
character table and, through induction of the unit to the center,
distinguishes a simple object of the center for each conjugacy class.

Among other cases, \cite[Theorem 1.1(2)--(5)]{PalcouxHexagon} treats
\(\PSL_2(q)\) for \(q\ge4\), \(\PSL_n(q)\) for \(n\ge1280\),
\(\PSL_3(q)\) for \(q\ge3\) under an arithmetic hypothesis, and
the groups \(\PSL_4(3)\) and \(\PSL_5(2)\).
Our theorem settles the conjecture for the entire untwisted series
\(A\). In particular it removes the arithmetic hypothesis in
dimension three and covers the intermediate dimensions discussed
in \cite[\S1.4]{PalcouxHexagon}. We use the same categorical
reduction and the rotation formula from that paper, both proved
again here. We do not invoke its recognition results. The new
argument treats cyclic Sylow subgroups of arbitrary prime-power
order and compares the information from different cycle lengths.

\stage{The main difficulty}
The forgetful functor \(F\colon Z(\mathcal C)\to\mathcal C\)
can send a simple object to a reducible one. We will extract
information about individual constituents by comparing the
effect of multiplication in the center with ordinary character
calculations in \(G\). We explain this comparison first.

\subsection{From a scalar to an individual character}

Fix a based-ring identification. For a simple \(i\) of
\(\mathcal Z=Z(\mathcal C)\), let \(\chi_i\) be the ordinary
character of its image under the forgetful functor \(F\). A
\emph{lift} of an irreducible \(\rho\) means a central simple
\(i\) with \(\chi_i=\rho\). We do not assume that such lifts exist.
For the rest of this subsection and the next, take \(n\ge3\).
For a transvection \(u\) put
\[
 \kappa_\rho=|u^G|\frac{\rho(u)}{\rho(1)},\qquad
 P_i(\rho)=\frac{[\chi_i:\rho]\rho(1)}{\chi_i(1)} .
\]
The \(P_i(\rho)\) are probabilities. One central simple \(X\),
the canonical label of \(u^G\), gives a fusion eigenvalue at \(i\)
equal to the mean of \(\kappa_\rho\). We obtain its variance from the
difference between squaring the ordinary class sum and squaring
\(X\) in the center. If the variance is zero, every constituent
has the same ordinary scalar. We will use this at positions
where a separate argument singles out an ordinary irreducible.
In particular, a transvection scalar of zero distinguishes the
Steinberg character among the irreducibles of \(G\) for \(n\ge3\).

\subsection{Why we compare different Sylow subgroups}

Write \(n=r+\epsilon\), \(r\) odd and \(\epsilon=0\) or \(1\).
Consider a prime \(\ell\) for which \(q\) has order \(r\)
modulo \(\ell\). Since \(2r>n\), only \(q^r-1\) among the factors
\(q^a-1\), \(1\le a\le n\), contributes to the \(\ell\)-part of
\(|\GL_n(q)|\). Multiplication on \(\mathbb F_{q^r}\) supplies
a cyclic Sylow subgroup, which survives in \(G\) because
\(\ell\nmid q-1\). Fourier coefficients of the local modular
action give signed integral columns on the simples of
\(\mathcal Z\), each of squared norm \(r+1\) and with unit entry
one. At positions with the same nonzero entry in all these
columns, the congruences from different primes combine
in \eqref{eq:sylowLevicong}.

When \(r\) is composite, the available moments do not suffice
to separate all positions directly. Fix a column for length \(r\).
For each prime \(s\) with \(n/2<s\le n-2\), the same construction
gives a column perpendicular to it. On the ordinary side
the two signed unipotent expansions have just two common
terms. After the shorter column has been identified individually,
the unit contributes one to the inner product. Only one other
position can cancel it. The variance on the long column is
therefore zero at a specified nonunit position. Different
lengths supply distinct values of the mean. We prove a bound
on the number of such zeros that suffices to force zero variance
at every position. The Steinberg character then occurs alone
up to multiplicity. Its coefficient in the signed expansion forces
that multiplicity to be one. Its degree is a power of \(p\), so
Proposition~\ref{prop:braidend} applies.

\subsection{Organization and external inputs}

Sections~\ref{sec:transform}--\ref{sec:torus} construct the local
columns, keeping track of signs for cyclic Sylow groups of
nonprime order. In dimension two we finish by inversion.
In higher dimensions the argument depends on the odd length
\(r\). When \(r\) is prime,
interpolation determines the degrees and an independent lower
bound gives a contradiction to simplicity of the center.
When \(r\) is composite we use the comparison above.

We use the standard foundations of fusion categories, including
pseudo-unitarity for weakly integral fusion categories, the
structure and modularity of the center, and the centralizer
dimension formula. We also use generalized indicators, congruence
and Galois symmetry of modular data. On the group side the
external inputs include ordinary character theory of finite
general linear groups, Deligne--Lusztig theory, the simple-group
order theorem, the primitive divisor theorem, and elementary
prime interval estimates. The simple-group order theorem uses
the classification of finite simple groups. No result specific
to tensor recognition in another Lie type is required.

When both a published version and an arXiv version of a work
are listed, theorem and equation numbers refer to the indicated
arXiv version.

\subsection{Notation}
For an integer \(b>0\), \(b_\ell\) denotes its full
\(\ell\)-part. We also use \(b_\pi\) for a set of primes,
and \(\pi'\) for its complement. Divisibility of algebraic
numbers means divisibility in the ring \(\mathcal O\) of
algebraic integers unless a place is specified.
We use the following notation throughout the application.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning \\ \midrule
\(n,\ q=p^f,\ H=(n,q-1)\) & Dimension, field size and scalar kernel order\\
\(D,\ Q\) & Order of \(G\) and its \(p\)-part\\
\(r,\ s\) & Odd long length and a cycle length, often prime\\
\(\ell,\ P_\ell,\ R_\ell\) & Auxiliary prime, Sylow subgroup and its order\\
\(R\) & One Sylow order locally, their product when combined\\
\(T,\ d,\ Q_0,\ B\) & Centralizer, its index, \(d_p\) and \(d_{p'}\)\\
\(T_j\) & \((q^j-1)/(q-1)\)\\
\(X_g,\ X\) & Canonical central simple at \(g^G\), and \(X_u\)\\
\(d_i,\ \chi_i,\ \lambda_i\) & Degree, forgetful character and fusion eigenvalue\\
\bottomrule
\end{tabular}
\end{center}
The letter \(T\) for a subgroup is distinct from the
diagonal twist matrix \(\mathsf T\). In formulas involving
polynomials we specify the indeterminate locally.

\clearpage
\section{The categorical reduction}
\label{sec:completion}

A fusion category is called simple if its only fusion
subcategories are the trivial one and itself. The category
\(\mathcal C\) of the theorem is simple and non-pointed.
Every nontrivial irreducible of \(G\) is faithful, and the tensor
powers of a faithful representation contain all the irreducibles.
Indeed, the matrix coefficients of a faithful representation
separate points. The unital algebra they generate on a finite set is
the whole function algebra, and products are matrix coefficients
of tensor powers. Now use orthogonality of the coefficient spaces
of inequivalent irreducibles. The based ring transfers this
generation statement to \(\mathcal C\).

\subsection{The center and the canonical labels}

The positive dimension function of the based ring is evaluation
at \(1\), hence the Frobenius--Perron dimensions are integers.
Use the positive spherical structure
\cite[Proposition 9.6.5 and Corollary 9.6.6]{EGNO}. Write
\(D=|G|\) and let
\(e_i\) denote the basis vector of a simple of the center,
with \(0\) denoting the unit index. We also write \(i\)
for the corresponding basis element when taking products.
For the ordinary character \(\chi_i=[F(i)]\), write
\(d_i=\chi_i(1)\). These are the positive categorical dimensions.
For any vector \(z=\sum_i z_i e_i\) we extend these conventions
by linearity, writing \(\chi_z=\sum_i z_i\chi_i\) and
\(\deg z=\chi_z(1)\).
The global dimensions of \(\mathcal C,\mathcal Z\)
are \(D,D^2\), respectively. For the dimension and modularity
of the center see \cite[Theorem 7.16.6 and Corollary 8.20.14]{EGNO}.
We use the convention of \cite[(1.6)]{NS}, dividing the
unnormalized matrix by \(D\). In terms of the braiding \(c\),
\[
      D S_{ij}=\operatorname{Tr}
                (c_{j,i^*}\circ c_{i^*,j}),\qquad
              \mathsf T_{ii}=\theta_i .
\]
Thus the first strand is dualized. We have
\[
 S_{0i}=d_i/D,\qquad
 S^2 e_i=e_{i^*},\qquad
                \lambda_i(j)=\frac{D}{d_i}S_{ij}.
\]
Here the Verlinde formula identifies the \(\lambda_i\)
with all characters of the complexified central fusion ring.
We extend them to virtual elements by linearity. Its
multiplication by \(J\) has matrix
\(S^{-1}\operatorname{diag}(\lambda_i(J))S\).
In particular \(\lambda_i(j^*)=\overline{\lambda_i(j)}\)
because the commuting multiplication matrices for \(j\)
and \(j^*\) are adjoints. Thus \(S\) is symmetric and
\(\overline S=S S^2=S^{-1}\), so it is unitary. These
identities require no unitary structure on the category.
The \(\lambda_i(j)\)
are algebraic integers. Also \(d_i\mid D\), since
\(\sum_j\lambda_i(j)\lambda_i(j^*)=D^2/d_i^2\)
is an algebraic integer.

Let \(I\) denote the right adjoint of \(F\). The following
description uses an arbitrary finite group with the given
based ring. The irreducible characters of
\(\CC\otimes R(G)\) are the evaluations at conjugacy
classes, with formal codegrees \(f_g=|C_G(g)|\).
By the induction theorem of Ostrik \cite[Theorems 2.5
and 2.13]{O}, \(I(\mathbf1)\) has one simple summand
\(X_g\) for each class, with multiplicity one. The character
of the center obtained by composing evaluation at \(g\)
with \(F\) is \(\lambda_{X_g}\). Thus
\begin{equation}\label{eq:can}
 X_1=\mathbf1,\quad \theta_{X_g}=1,\quad
 d_{X_g}=D/f_g,\quad
 S_{X_g,i}=\chi_i(g)/f_g,\quad
             \lambda_i(X_g)=\frac{D}{f_g}\frac{\chi_i(g)}{d_i}.
\end{equation}
In using the induction theorem, switching from the trace of the
ordinary double braiding to the convention above can be accounted for by labeling the
summands by the inverse classes. We fix the labeling by
\eqref{eq:can}. Only these \emph{canonical}
labels have the trivial character in their images, by
adjunction. For a class function \(c\) write
\(x(c)=\sum_{[g]} c(g)e_{X_g}\) with one representative
per class. Then
\((S^{-1}x(c))_i=\langle c,\chi_i\rangle_G\), with the
inner product linear in the first argument. We use this
convention also on coordinate vectors, and write a transpose
explicitly for the bilinear pairing.

\subsection{The obstruction to simplicity}

The prime-power obstruction below follows from
\cite[Lemma 7.1 and Corollary 7.2]{ENO}. We include the argument
since its strict inequality will also be used separately.

\begin{lemma}\label{lem:strict}
In a non-pointed simple fusion category with commutative
based ring, let \(d\) denote Frobenius--Perron dimension.
A ring character \(\lambda\ne d\) satisfies
\(|\lambda(J)|<d_J\) on every nonunit simple \(J\).
If the category is also integral and modular, it has
no nonunit simple of prime-power dimension.
\end{lemma}
\begin{proof}
There is no nontrivial invertible, since invertibles
generate a pointed subcategory. By the spectral radius
bound \(|\lambda(J)|\le d_J\), with
\(\lambda(J^*)=\overline{\lambda(J)}\) since the
multiplication matrices are normal with involution
given by adjoint. Equality at \(J\) implies equality
with the positive dimension character on every term
of \(JJ^*\), by the equality condition in the triangle
inequality. There is a nonunit term. Applying the same
argument to products gives equality on the subcategory
it generates, a contradiction.

In the integral modular case use the positive spherical
structure and the given nondegenerate braiding. Write
\(\lambda_i\) for the corresponding normalized row characters.
Let \(i,j\ne0\) have coprime
dimensions. Then \(\lambda_i(j)/d_j=\lambda_j(i)/d_i\)
is an algebraic integer by B\'ezout. Every conjugate
has modulus less than one by the first assertion,
since the dimension character is rational and the
other characters are permuted by Galois. Thus
\(\lambda_i(j)=0\). If \(d_i\) were a power of a
prime \(p\), orthogonality with the unit row would give
\[
                 0=\sum_j d_j\lambda_i(j)\equiv1
                                    \pmod{p\mathcal O}.
\]
This proves the lemma.
\end{proof}

\begin{proposition}\label{prop:braidend}
For the group in the main theorem, a nontrivial proper
fusion subcategory of \(Z(\mathcal C)\) implies
\(\mathcal C\simeq_\otimes\Rep_{\CC}G\).
In particular it suffices to produce a nonunit simple
of prime-power dimension in \(Z(\mathcal C)\).
\end{proposition}
\begin{proof}
For the categorical reduction, compare
\cite[Proposition 2.1]{PalcouxHexagon}. We recall the argument
of Liu, Palcoux and Ren \cite[Theorem 5.1]{LPR}, who attribute
the detailed proof to Ostrik. A nontrivial fusion subcategory \(\mathcal B\)
of the center maps dominantly to \(\mathcal C\).
Indeed the subobjects of its images already form a fusion
subcategory, by additivity, tensor products and duality.
An object with image consisting only
of copies of the unit has no nonunit simple summand,
by \eqref{eq:can}, multiplicity one and triviality of
the center of \(G\). Simplicity of \(\mathcal C\)
gives dominance.

If \(\mathcal B\) is proper and nontrivial, its
M\"uger centralizer \(\mathcal B'\) has dimension
\(D^2/\dim\mathcal B\), by the centralizer dimension
formula in a nondegenerate braided fusion category
\cite[Theorem 8.21.5]{EGNO}. Thus it too is nontrivial and maps
dominantly. A dominant tensor functor between fusion
categories has source dimension at least the target
dimension, with equality only for an equivalence.
Here dimensions mean Frobenius--Perron dimensions, preserved
by a tensor functor by uniqueness of the positive dimension
function. For each source simple of dimension \(a\)
the sum of the squared dimensions of its image
summands with multiplicity is at most \(a^2\).
Every target simple must be counted at least once,
and equality forces a bijection on simples with
simple images. Applying this to both subcategories
gives equality, so \(F|_{\mathcal B}\) transfers a
braiding to \(\mathcal C\).

Its M\"uger center is either trivial or all of
\(\mathcal C\). In the first case \(\mathcal C\)
would be modular, contradicting Lemma~\ref{lem:strict}
applied to the simple labeled by the Steinberg character
of degree \(Q=q^{n(n-1)/2}>1\). The degree and existence
of this character also follow from the column partition in
Section~\ref{sec:ordinary}, valid in dimension two as well.
In the symmetric case Deligne's theorem
\cite[Corollary 0.8]{Deligne} (see also
\cite[Corollary 9.9.25]{EGNO})
gives the underlying tensor category of representations
of a finite group \(G'\), possibly with a parity in the
symmetry. Simplicity and non-pointedness imply that
\(G'\) is nonabelian simple, by inflation from quotients.
The based ring gives the ordinary character table up
to permutations, since the columns are exactly the
ring characters and the degrees are the unique positive
dimension function. In particular \(|G'|=D\).

The next subsection completes the identification of \(G'\)
with \(G\), proving the first assertion. The second follows by
applying Lemma~\ref{lem:strict} to the center if it is
simple. It is non-pointed, for instance by the dimensions
of noncentral class labels in \eqref{eq:can}.
\end{proof}

\subsection{The group determined by the table}

In fact the irreducible degrees with multiplicities already
determine \(G\) among finite groups by \cite[Theorem 1.1]{Tong}.
We give the type \(A\) argument from the table to avoid looking
up the degrees of the two groups of equal order.

By the theorem on orders of finite simple groups of Artin and
Tits, as developed by Kimmerle, Lyons, Sandling and Teague
\cite[Theorem 5.1]{KLST} (see also \cite[\S1]{Garge}), the only pair of
nonisomorphic nonabelian simple groups of the same order
involving the projective special linear series is
\(\PSL_4(2)\cong A_8\) and \(\PSL_3(4)\).
The other coincidences involve types \(B\) and \(C\) of the
same rank at least three over an odd field.
We give an argument that distinguishes projective special linear
groups in different dimensions at least three in a common
characteristic \(p\).

The table determines the \(p\)-element columns. These
are the columns congruent to the identity column at a
place above \(p\). One implication follows by
diagonalizing a \(p\)-element. For the converse,
every exterior power has the same congruence since
it too is an ordinary character. Thus all eigenvalues
on a group element reduce to one. Applying this to
the regular representation excludes any nontrivial
prime-to-\(p\) part. Column orthogonality gives the
class sizes, so we can recover the size of the union
of nonidentity \(p\)-classes of size prime to \(p\).
These are precisely the classes meeting the center of
a Sylow \(p\)-subgroup.

In \(\PSL_m(b)\) with \(m\ge3\) and \(b\) a power
of \(p\), the upper unitriangular group has center
the root subgroup in position \((1,m)\), by commutation
with elementary matrices. Its nonidentity conjugates
are all transvections. A rank-one nilpotent is
\(w\otimes f\) with \(f(w)=0\), and a change of basis
may be corrected on a spare direction to have determinant
one. Distinct unipotents remain distinct in the central
quotient, by their eigenvalues. There are \(b^m-1\) choices
of nonzero \(w\), then \(b^{m-1}-1\) choices of nonzero \(f\)
killing \(w\), and exactly \(b-1\) reciprocal rescalings of
each pair giving the same endomorphism. Consequently the size
\(U\) of the union just recovered satisfies
\[
 U=\frac{(b^m-1)(b^{m-1}-1)}{b-1},\qquad
             Q^{4/m}<U<2Q^{4/m},\qquad Q=b^{m(m-1)/2}.
\]
Here \(Q\) is the \(p\)-part of the common group order.
Divide by \(b^{2m-2}\) and use \(b^{-m}+b^{1-m}<b^{-1}\)
to get the first inequality. If \(m'>m\) is compatible
with the same \(Q\), then \(Q\ge2^{m'(m'-1)/2}\) gives
\(Q^{4/m-4/m'}\ge4\). The intervals are disjoint.
Thus the table determines \(m\) and \(b\), proving
the identification.

\section{Local modular actions}\label{sec:transform}
We return to the setup of \eqref{eq:can} and for the moment
allow \(G\) to be any finite group. Write \(\mathcal R\)
for the modular representation of its categorification's
center. We use the convention that
\[
 \begin{pmatrix}0&-1\\1&0\end{pmatrix}\longmapsto S,\qquad
 \begin{pmatrix}1&1\\0&1\end{pmatrix}\longmapsto \mathsf T .
\]
\subsection{Local factors and Galois action}
For a set of primes \(\pi\), write \(\pi'\) for its complement,
\(Q=D_\pi\), \(M=D_{\pi'}\), and let \(G_{\pi'}\) denote the set
of elements whose order is prime to every prime of \(\pi\).
This set need not be a subgroup. A \(\pi\)-section consists of
elements with conjugate \(\pi'\)-parts. By the congruence theorem
of Ng and Schauenburg \cite[Theorem 6.7]{NS}, the modular
representation of the center factors through
\(\mathrm{SL}_2(\mathbb Z/N)\) with \(N=\operatorname{ord}(\mathsf T)\).
Here \(N\) is the Frobenius--Schur exponent of
\(\mathcal C\). We use the linear representation of the center,
so there is no scalar ambiguity. The two factors given by the
Chinese remainder theorem commute. Each local factor is
generated by upper and lower unipotents. Indeed elimination
over \(\ZZ/\ell^a\) starts with a unit in the first column,
and a diagonal \(\Delta(u)=\operatorname{diag}(u,u^{-1})\)
is a product of elementary matrices by the word below. The
same holds over a product by the Chinese remainder theorem.
Subscripts restrict the group action to one factor, and for
a singleton we omit braces. We write
\[
 W=S_\pi,\qquad V=S_{\pi'},\qquad S=WV=VW
\]
for the two factors of the Weyl element. Both are symmetric
unitary matrices. To see symmetry, if \(m\equiv0\bmod N_\pi\)
and \(m\equiv1\bmod N_{\pi'}\), use
\begin{equation}\label{eq:word}
 V=\mathsf T^{-m}S \mathsf T^{-m}S^{-1}\mathsf T^{-m}.
\end{equation}
Transposition preserves the middle three factors because \(S^2\)
is charge conjugation and commutes with \(\mathsf T\).

Here are conventions for Galois symmetry used throughout.
For a unit \(a\) modulo \(N\) write \(\sigma_a\) for powering
roots by \(a\). By \cite[Theorem II]{DLN}, the representation
has entries in \(\mathbb Q(\zeta_N)\) and
\[
  G_a=\sigma_a(S)S^{-1}=\mathcal R(\Delta(a)),\qquad
  \Delta(a)=\operatorname{diag}(a,a^{-1}).
\]
In fact the word \(\mathsf T^a S\mathsf T^b S\mathsf T^a S^{-1}\)
in the cited theorem is \(\Delta(a)\) in the two-dimensional
group when \(a b\equiv1\bmod N\). Here \(S\) in that group
is itself the product of upper, lower and upper unipotents
with parameters \(-1,1,-1\), respectively. The signed
permutation \(G_a\) has positive signs by the rational
positive unit column. If
\((G_a v)_i=v_{\hat a i}\), then \(d_{\hat a i}=d_i\) and
\(\sigma_a(\lambda_i)=\lambda_{\hat a i}\).
In particular the unit is fixed. By \eqref{eq:can},
\(\hat a X_g=X_{g^a}\), lifting \(a\) to a unit also
modulo the group exponent. Thus \(G_a\) acts on the
coordinate vectors by inverse powering. More precisely,
for the \(\pi\)-factor we can impose a chosen unit power on
the \(\pi\)-parts and power one on the complementary parts
by lifting modulo \(\operatorname{lcm}(N,\exp G)\). This does
not require \(\exp G\mid N\). Moreover
\[
 \sigma_a\bigl(\mathcal R(A)\bigr)
 =\mathcal R\bigl(\operatorname{diag}(a,1) A
                        \operatorname{diag}(a^{-1},1)\bigr).
\]
This follows on the two generators. It shows that the
\(\pi\)-factor has conductor dividing \(N_\pi\), that
\(\sigma_a(W)=\mathcal R_\pi(\Delta(a))W\), and that
\(W^2\) acts by inversion on the \(\pi\)-parts of
canonical coordinates. We also have
\(\theta_{\hat a i}=\theta_i^{a^2}\) by conjugation.

\subsection{Integrality and sections}

For invariance of residue blocks under the local action see
Burciu, Dong and Palcoux \cite[Lemma 3.3]{BDP}.
The local integrality theorem and the block graph criterion
appear in \cite[Theorem 2.1 and Corollary 2.2]{RankEight}
and are developed in \cite[Theorem 2.3 and Corollary 2.4]{Local}.
For the single-prime statements on sections and labels see also
\cite[Lemmas 2.2 and 2.3]{PalcouxHexagon}.
We give proofs for the prime sets needed here.

\begin{lemma}\label{lem:local}
The matrices \(V^{\pm1}\) are integral at the primes of \(\pi\),
and \(W^{\pm1}\) are integral outside \(\pi\). In addition
\begin{enumerate}
\item \(W x(c)=x(c)\) whenever \(c\) is constant on \(\pi\)-sections.
\item If \(Q\mid d_i\), the \(\pi\)-part of the modular group fixes
\(e_i\), and \(V e_i=S e_i\).
\item The numbers \(a_i=Q W_{i0}\) and \(b_i=M V_{i0}\) are integers
with \((d_i)_\pi\mid a_i\) and \((d_i)_{\pi'}\mid b_i\).
\end{enumerate}
\end{lemma}

\begin{proof}
First fix a prime \(\ell\). To see integrality at \(\ell\) of
\(U=S \mathsf T^h S^{-1}\) when \(N_\ell\mid h\), let \(L_z\) be
multiplication by \(z\) in the fusion ring of \(\mathcal Z\).
Work in a splitting field completed at the chosen prime.
Put
\[
 B_n(z)=(S \mathsf T^n)L_z(S \mathsf T^n)^{-1},\qquad n\ge1.
\]
For \(z\) locally integral in the simple basis, \(B_n(z)\) is locally
integral and its entrywise \(\ell^b\)-th power at \(n=\ell^b\)
reduces to \(B_1(z^{\ell^b})\). Indeed let
\(N_{kl}^z=[k\otimes l:z]\). In the notation of
\cite[Proposition 6.1]{NS} the entry at row \(i\), column
\(j\) for a simple \(z\) is the generalized indicator
\(\nu_{n,1}^{U_{i,j^*}}(z)\) for the modular category
\(\mathcal Z\), using \(Z(\mathcal Z)\simeq
\mathcal Z\boxtimes\mathcal Z^{\rm rev}\). The dual in
the second slot cancels the bar on that index in the
cited formula. In our normalization the trace is
\[
     \sum_{k,l} S_{ik} S_{jl}
           (\theta_k/\theta_l)^n N_{kl}^{z}.
\]
Indeed \((L_z)_{kl}=N_{zl}^k=N_{k\,l^*}^z\) and
\((S^{-1})_{lj}=S_{j,l^*}\), so the change \(l\mapsto l^*\)
gives the matrix product. At \(n=\ell^b\), reducing and raising
the trace to the \(n\)-th power gives the reduction of the trace
of the \(n\)-th power of the rotation, since the eigenvalues
are roots of unity. By grouping all \(n\) strands this last
trace is \(\nu_{n,n}^{U_{i,j^*}}(z)=
\nu_{1,1}^{U_{i,j^*}}(z^{\otimes n})\)
\cite[Lemmas 2.5, 2.7 and Proposition 2.8]{NS}.
Frobenius additivity in the residue field and
commutativity of the fusion ring give the assertion for
locally integral combinations.

If \(U\) has a denominator, multiply it by a positive power
\(\varpi^r\) of a uniformizer, minimal for integrality. Since
\(S^2\) commutes with \(\mathsf T\), we also have
\(U=S^{-1}\mathsf T^h S\). By Verlinde diagonalization
\(\varpi^r U=L_z\) for a locally integral \(z\), as seen on
the unit column. Its eigenvalues have positive valuation,
so the reduction of \(z\) is nilpotent by Cayley--Hamilton.
Take \(n=\ell^j\) arbitrarily large with \(n\equiv1\bmod N_{\ell'}\).
The reduction identity forces \(B_n(z)\) to vanish on reduction.
But \(B_n(z)=\mathsf T^{-n}L_z \mathsf T^n\). This follows in the modular group
because \(U\) is trivial at \(\ell\), and on the complement
\(S\mathsf T=\mathsf T^{-1}\left(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\right)\)
in the standard two-dimensional notation, with the lower
unipotent commuting with the element defining \(U\).
This contradicts minimality of \(r\). The word \eqref{eq:word}
now gives the asserted local integrality, including the version with
the two sets interchanged.

For the first assertion one can work one prime at a time.
For \(\ell\mid\operatorname{ord}(\theta_i)\), the functional
\(\langle -, \chi_i\rangle_G\) annihilates the functions constant
on \(\ell\)-sections. For \(L\in\mathcal C\), on
\(\operatorname{Hom}_{\mathcal C}(F(i),L^{\otimes \ell^j})\) the
indicator rotation has \(\ell^j\)-th power \(\theta_i^{-1}\).
All power traces lie in a fixed cyclotomic field, independent
of \(j\) and the object \(L\). In fact one first groups strands
by the common divisor of the two indicator indices and then uses
modular equivariance for a primitive pair
\cite[Lemmas 2.5, 2.7, Proposition 2.8 and Theorem 5.4]{NS}.
The primitive indicator is a modular translate of the
integral multiplicity column. In particular we can take
\(\mathbb Q(\zeta_N)\) as the common field, as also follows
directly from \cite[Proposition 5.7]{NS}. Newton's identities
then show that the eigenvalue multiset is Galois invariant
over this field. The
\(\ell\)-part of the order of each eigenvalue is \(\ell^{j+v_\ell(
\operatorname{ord}(\theta_i))}\), so the orbit lengths are
divisible by \(\ell^{j-c_0}\) for a fixed \(c_0\) and \(j\) large.
The multiplicity \(\langle [L]^{\ell^j},\chi_i\rangle_G\)
therefore tends to zero \(\ell\)-adically.

We spell out the spanning step. Fix a completion containing
all ordinary character values and the modular data. Character
values on reduction are constant on \(\ell\)-sections. They
distinguish two different
\(\ell\)-regular classes, since the ordinary exterior powers determine
the characteristic polynomials, and reduction is injective on
roots of unity of order prime to \(\ell\). Over a sufficiently large
residue field the reduced characters consequently span the functions
on these sections, by point separation for a unital algebra of
functions on a finite set. Select a basis from the reduced
irreducible characters. Their \(\ell^j\)-th powers, along multiples
of the residue degree, converge to the Teichm\"uller lifts of
their values. These limits are constant on sections and still
linearly independent by reduction. This proves the annihilation
claim, first over the completed field, then for the section
indicators over characteristic zero. Since \(\mathsf T x(c)=x(c)\) and
\(S^{-1}x(c)\) has trivial \(\ell\)-twist on its support, both local
unipotent subgroups fix \(x(c)\). A function constant on
\(\pi\)-sections is constant on \(\ell\)-sections for
each \(\ell\in\pi\), proving (1). Since the ordinary
character lattice over the completed integer ring is closed
and the powers used above belong to it, so do the lifts.
The indicators of \(\ell\)-sections are integral in that
lattice, since the matrix of the selected
lifts on section representatives has unit determinant.

For (2), fix \(\ell\in\pi\) and assume \(D_\ell\mid d_i\).
Let \(E_i\) be the diagonal projection onto \(e_i\).
Then \(S E_i S^{-1}\) is integral at \(\ell\) since
\(S_{ji}=(d_i/D)\lambda_i(j)\) for a fusion-ring character
\(\lambda_i\). Hence \(S_\ell E_i S_\ell^{-1}\) is integral at \(\ell\)
by the complementary integrality just proved, and is integral at
every other prime as well. All cyclotomic conjugates are
orthogonal projections. Each diagonal entry is an algebraic integer
all of whose conjugates belong to \([0,1]\), hence is zero or one.
The projection is diagonal, so \(E_i\) commutes with
\(S_\ell^{-1}\mathsf T_\ell S_\ell\) as well as
\(\mathsf T_\ell\). The local group preserves the line.
Moreover \(S E_i S^{-1}\) commutes with \(\mathsf T_\ell\),
since it is the conjugate of the diagonal projection
\(S_\ell E_i S_\ell^{-1}\) by \(S_{\ell'}\), which commutes
with \(\mathsf T_\ell\). Its defining column \(S e_i\)
has a nonzero unit coordinate, so \(\mathsf T_\ell S e_i=S e_i\).
One of the two opposite local unipotent subgroups fixes
\(e_i\), hence so does its conjugate on this invariant line.
This proves (2).

For (3), \(V=S W^{-1}\) and Verlinde integrality give the
divisibility of \(M V_{i0}\) at primes outside \(\pi\).
At primes in \(\pi\) use local integrality. Rationality follows
from the Galois symmetry theorem \cite[Theorem II]{DLN}.
Indeed the diagonal torus acts by permutations with no signs
because the unit column of \(S\) is positive rational. These
permutations fix the unit, and Galois conjugation acts on each
local Weyl matrix by a diagonal-torus permutation of its columns.
Interchanging the prime sets proves the assertion for \(W\).
\end{proof}

\subsection{Geometric blocks}

We take \(\pi=\{\ell\}\) when using a single prime.
The valuation at any place above \(\ell\) satisfies
\begin{equation}\label{eq:mincol}
 \min_j v_\ell((W^{-1})_{ji})=-v_\ell(D/d_i),\qquad v_\ell(\ell)=1 .
\end{equation}
This holds for \(S^{-1}\) by the algebraic integrality of
the fusion characters, with equality in the unit row.
Multiplication by \(V\), invertible over the local integer
ring, preserves the minimum and gives \(W^{-1}\).

We use a geometric \(\ell\)-block, namely one equivalence class of
labels on which the fusion-ring characters \(\lambda_i\)
have the same reduction at a fixed place above \(\ell\).
The principal block contains the unit. The proof works at
each choice of place.

\begin{lemma}\label{lem:principal}
For \(R=|G|_\ell\), put \(w=RW^{-1}e_0\).
The matrix \(W\) preserves the geometric \(\ell\)-blocks.
Furthermore \(w_0\) is a unit at \(\ell\) and, for two labels
\(i,j\) of the principal block,
\[
         \frac{R}{d_i}(W^{-1})_{ij}
                   \equiv d_j w_0 \pmod{\mathfrak l}.
\]
If \(t\) is an \(\ell\)-element commuting with the \(\ell\)-regular
element \(s\), then \(X_s,X_{st}\) are in the same block.
\end{lemma}
\begin{proof}
We recall the projection argument of \cite{Local}. For the
coordinate projection \(E\) of a block, \(S E S^{-1}\)
is integral at the place. Indeed the corresponding idempotent
lies in the completed fusion order. One can choose an element
of this order separating the different residue characters over
a sufficiently large residue field, by interpolation, and raise
an element taking residue values zero and one to successive
large powers of \(\ell\). The limit is the idempotent. Its
multiplication matrix is \(S^{-1} E S\). Conjugating this
by the permutation \(S^2\) gives \(S E S^{-1}\), also integral.

Thus \(W E W^{-1}\) is integral at the place by complementary
integrality. At other places over \(\ell\) the same assertion
requires some care. The matrix entries of \(W\) lie in a
cyclotomic field of \(\ell\)-power conductor, which has only one
place over \(\ell\). Thus the projection is integral at all these
places and is also integral away from \(\ell\). As in the proof of
Lemma~\ref{lem:local}, the projection is diagonal. Hence \(E\)
commutes with the two local unipotent subgroups and with \(W\).

Use \(W^{-1}=S^{-1}V\), or the conjugate formula with
\(W\) in place of \(W^{-1}\), and the equality of the
residue characters of \(i\) and \(0\). For the inverse formula
one can use the duals of the test objects, since
\(\overline{\lambda_i(k)}=\lambda_i(k^*)\). In fact
\[
 \frac{R}{d_i}(W^{-1})_{ij}
      =\frac{1}{M}\sum_k\lambda_i(k^*) V_{kj},
                 \qquad M=D/R.
\]
The right side is integral at \(\ell\) and reduces to the
same expression with \(i=0\). This gives
\[
       \frac{R}{d_i}(W^{-1})_{ij}\equiv w_j
            \pmod{\mathfrak l}
\]
for \(i\) principal and arbitrary \(j\). At \(j=0\) it gives
\(w_i/d_i\equiv w_0\). Equation~\eqref{eq:mincol} at zero
requires some \(w_i\) to be a unit, necessarily in the principal
block. This proves both assertions. For the final one,
\(\chi_i(st)\equiv\chi_i(s)\) for all \(i\) by ordinary character
theory, and \eqref{eq:can} identifies these with the two
fusion-ring characters on \(i\).
\end{proof}

\section{A rotation identity for stable linear characters}\label{sec:rotation}

Here the Sylow subgroup of the centralizer can have arbitrary order.
We combine the generalized indicators of \cite{NS} with
Adams operations in the ordinary character ring. The adjustment
in \eqref{eq:witt} lets us prescribe the term at \(u=0\)
by an ordinary power map.

Write \(\ell^a\) for the \(\ell\)-part of the level, let \(\mathcal R_\ell\)
denote the local modular representation, and put
\[
     W=S_\ell,\quad V=S_{\ell'},\quad \mathsf T_0=\mathsf T_\ell,\qquad
     L(b)=\begin{pmatrix}1&0\\ b&1\end{pmatrix}.
\]
We understand \(\mathcal R_\ell\) to be trivial when \(a=0\).
Fix an \(\ell'\)-element \(s\), write \(H=C_G(s)\), and choose
\(P\in\operatorname{Syl}_\ell(H)\). For any stable linear
character \(\gamma\) of \(P\), define
\[
     v_\gamma=\sum_{[t]_H\subset H_\ell}\gamma(t)e_{X_{st}},
           \qquad x_s=v_1 ,
\]
where \(H_\ell\) is the set of \(\ell\)-elements of \(H\).
Here stable means constant on the intersections of the
\(H\)-classes with \(P\), so \(\gamma\) extends to \(H_\ell\)
by conjugacy. Write \(J_s\)
for the support of \(x_s\).

\begin{theorem}\label{thm:rot}
If \(n\) is a power of \(\ell\) with \(\gamma^n=1\), the vector
\[
      W \mathsf T_0^n W^{-1} v_\gamma
              =\mathcal R_\ell(L(-n))v_\gamma
\]
has support exactly \(J_s\), with every nonzero entry an
\(n\)-th root of unity. More precisely there are numbers
\(z_i\in\mu_n\) for \(i\in J_s\) such that for each \(u\in\mathbb Z\)
the following identity holds. Put \(g=\gcd(n,u)\), \(m=n/g\),
\(b=u/g\), and choose \(A\in\mathrm{SL}_2(\mathbb Z)\) with
first row \((m,b)\). Then
\begin{equation}\label{eq:phases}
      \mathcal R_\ell(A^{-1}) W^{-1}v_{\gamma^g}
              =\sum_{i\in J_s} z_i^u e_i .
\end{equation}
Consequently, if \(P\) is abelian and \(H\) induces no fusion
of elements of \(P\), then
\(\mathcal R_\ell(L(-\exp P))\) preserves the coordinate space
of \(J_s\).
\end{theorem}

\subsection{Fourier coefficients of rotations}

For a primitive pair \((m,b)\) with \(m>0\), let
\(\nu_{m,b}(c)\) be the indicator column. Its \(i\)-th
coordinate on an object \(L\) is the trace of the \(b\)-th
power of indicator rotation on
\(\operatorname{Hom}_{\mathcal C}(F(i),L^{\otimes m})\).
By \cite[Corollary 5.5]{NS} this is additive for a primitive
pair, so we extend linearly from simple inputs to \(c\).
At \((1,0)\) the column is \(S^{-1}x(c)\) by
\eqref{eq:can}. With this convention
its modular covariance reads
\begin{equation}\label{eq:covar}
 \nu_{m,b}(c)=\mathcal R(A^{-1})S^{-1}x(c),
 \qquad (1,0)A=(m,b).
\end{equation}
Here \(\mathcal R\) is the full modular representation.
The formula is independent of the second row, because lower
unipotents fix \(S^{-1}x(c)\). To check the convention, the
action on the indicator functional in \cite[Theorem 5.4]{NS}
uses conjugation by \(\operatorname{diag}(1,-1)\).
On taking the transpose this gives \(A^{-1}\), as can be
checked on the two modular generators, both symmetric.
In particular \(\nu_{m,1}(c)=S \mathsf T^m S^{-1}x(c)\).

We recall the Adams correction of
\cite[Proposition 7.1]{PalcouxHexagon}. For \(n>0\), a label \(i\),
and any \(\alpha\) with \(\alpha^n=\theta_i^{-1}\), it gives
\begin{equation}\label{eq:witt}
  \frac1n\sum_{u=0}^{n-1}\alpha^{-u}
               \nu_{n/g,u/g}(\psi^g c)_i \in\mathbb Z
     \qquad (c\in R(G),\quad g=\gcd(n,u)).
\end{equation}
Here \(\psi^g\) is taken in the ordinary character ring. For
completeness, factor the power series
\(\exp(\sum_{h\ge1}(\psi^h c)z^h/h)\) as
\(\prod_{j,\rho}(1-\rho z^j)^{-b_{j,\rho}}\) for integers
\(b_{j,\rho}\). The coefficients of the original series lie in
\(R(G)\) by ordinary symmetric powers and passage to differences.
Matching coefficients successively in the irreducible basis
therefore gives the factorization. Its logarithmic derivative
gives \(\psi^g c=\sum_{j\mid g,\rho}j b_{j,\rho}\rho^{g/j}\).
For \(j\mid n\) and an eigenvalue \(\lambda\) of rotation
on \(\operatorname{Hom}(F(i),\rho^{\otimes n/j})\), take its
\(j\) distinct \(j\)-th roots. Their \(u\)-th powers sum to
zero unless \(j\mid u\), in which case the sum is
\(j\lambda^{u/j}\). Each such root has \(n\)-th power
\(\theta_i^{-1}\). For \(j\mid g\), grouping strands gives
\[
 \nu_{n/g,u/g}(\rho^{g/j})_i
    =\nu_{n/j,u/j}(\rho)_i
    =\sum_\lambda\lambda^{u/j}
\]
by \cite[Proposition 2.8]{NS}, where the middle expression
is the actual indicator, with no primitivity required.
Since \(j\mid n\), the condition \(j\mid g\) is exactly
\(j\mid u\). Summing with the weights from the logarithmic
derivative and using Fourier orthogonality on a coset of
\(\mu_n\) now identifies \eqref{eq:witt} as a signed
multiplicity. In a scalar extension the ordinary Adams
operations act linearly over the coefficient field, so
\((\psi^g c)(x)=c(x^g)\). The left side therefore lies in
the \(\mathbb Z\)-span of the ordinary character coefficients of
\(c\). In particular, at \(u=0\) we have \(g=n\), so the
indicator in the sum is the \(i\)-th coordinate of
\(S^{-1}x(\psi^n c)\).

\subsection{Isolating the section}
\begin{lemma}\label{lem:localfourier}
Let \(n\) be any power of \(\ell\), and let \(\varphi\) be a
stable virtual character of \(P\). Use \(v_\varphi\) for its
vector of values, with the same convention as for \(\gamma\).
For \(g,m,b,A\) as in Theorem~\ref{thm:rot}, put
\[
       Y_u=\mathcal R_\ell(A^{-1})W^{-1}v_{\psi^g\varphi}.
\]
Each coordinate is the power sum of a signed integral
combination of roots of unity of \(\ell\)-power order. The only
roots at coordinate \(i\) have \(n\)-th power
\((\mathsf T_0)_{ii}^{-1}\).
\end{lemma}
\begin{proof}
First the function on \(H\) given by \(\varphi\) on \(H_\ell\)
and zero elsewhere is integral in the character basis at \(\ell\).
Indeed on \(H_\ell\) it is the quotient of
\(\operatorname{Ind}_P^H\varphi\) by \(\operatorname{Ind}_P^H1\).
The denominator counts cosets in \(H/P\) fixed by an
\(\ell\)-element, so it is congruent to \([H:P]\) modulo
\(\ell\) there, and vanishes outside \(H_\ell\). Add the indicator
of the complement of \(H_\ell\) to the denominator. The result is
integral in the character basis at \(\ell\) by the section
argument, and is a unit there by taking the determinant of
multiplication in the character ring.

Let \(c\) be zero outside the \(\ell\)-section of \(s^n\) and
put \(c(s^n t)=\varphi(t)\) for \(t\in H_\ell\). Its ordinary
coefficients are integral at \(\ell\). To see this, on \(H\)
translate the preceding function by \(s^n\) and induce to \(G\).
Translation by a central element multiplies each irreducible by
a root of unity. Induction gives \(c\), since \(C_G(s^n)=H\)
and \(C_G(s^n t)=C_H(t)\).
Moreover the coefficients of \(c\) lie in a cyclotomic
field of conductor prime to \(\ell\). In
\[
     \langle c,\rho\rangle_G
          =\frac1{|H|}\sum_{t\in H_\ell}\varphi(t)\bar\rho(s^n t)
\]
an automorphism acting only on roots of \(\ell\)-power order
permutes the terms by powering \(t\).

The definitions give \(Y_{u+kn}=\mathsf T_0^{-k}Y_u\), because one
may replace \(A\) by \(A\left(\begin{smallmatrix}1&k\\0&1\end{smallmatrix}\right)\).
The same replacement in \eqref{eq:witt} keeps \(g\) fixed and
multiplies the indicator at \(i\) by \(\theta_i^{-k}\).
This cancels the factor \(\alpha^{-kn}\), so the global sum
can also be taken over any representatives modulo \(n\).
At a label with \(\ell\)-twist \(\tau\), consider the Fourier
coefficients
\begin{equation}\label{eq:wloc}
                  w_{i,\omega}=\frac1n\sum_{u\bmod n}
                             \omega^{-u} Y_u(i),
                   \qquad \omega^n=\tau^{-1}.
\end{equation}
These lie in a cyclotomic field of \(\ell\)-power conductor and
are integral away from \(\ell\).

To compute at \(\ell\), choose representatives \(u\) unchanged
modulo \(nN_\ell\) and divisible by \(N_{\ell'}\). Then the
complementary part of the first row of \(A\) is \((m,0)\).
If \(A\) reduces there to
\(\left(\begin{smallmatrix}m&0\\c'&m^{-1}\end{smallmatrix}\right)\),
then in the two-dimensional group
\[
      A^{-1} S^{-1}=S^{-1}
          \begin{pmatrix}m&c'\\0&m^{-1}\end{pmatrix}.
\]
The upper unipotent part fixes the canonical coordinates.
The diagonal acts on coordinate
vectors by inverse powering by \(m\) on prime-to-\(\ell\) parts.
Now \(\psi^g c\) is supported on the section of \(s^m\), with
value \(\varphi(t^g)\) on \(s^m t\). Thus the global indicator
in \eqref{eq:witt} is \(V^{-1}Y_u\), by \eqref{eq:covar}.
One may take the representatives also divisible by the
prime-to-\(\ell\) part of the group exponent, so all powers here
can be lifted simultaneously.

On each \(\tau\)-eigenspace, multiply \(\omega\) at each label
by the unique root of order prime to \(\ell\) whose \(n\)-th
power is the inverse complementary twist of that label. Its
\(u\)-th power is one for our chosen representatives.
Because \(V\) commutes with \(\mathsf T_0\), the column in the global
formula is \(V^{-1}w_\omega\) on this eigenspace.
By \eqref{eq:witt} and the properties of \(c\) it is integral
at \(\ell\) and belongs to a field of conductor prime to \(\ell\).
The same holds after applying \(V\). The intersection with
the field of \(\ell\)-power conductor is \(\mathbb Q\).
Consequently each \(w_{i,\omega}\) is a rational integer.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rot}]
Apply Lemma~\ref{lem:localfourier} with \(\varphi=\gamma\).
The conclusion now follows from equality in an elementary
norm bound. All \(Y_u\) have squared norm \(|J_s|\), since
the entries of \(\gamma\) have absolute value one. Also
\(Y_0=W^{-1}v_1=x_s\). Parseval's identity gives
\[
      \sum_i\sum_{\omega^n=(\mathsf T_0)_{ii}^{-1}}w_{i,\omega}^2
              =|J_s|
              =\sum_i\sum_{\omega^n=(\mathsf T_0)_{ii}^{-1}}w_{i,\omega}.
\]
An integer \(w\) satisfies \(w^2\ge w\), with equality just
for \(0,1\). Hence the coefficients are zero or one, and
their sum at a label is the corresponding coordinate of
\(x_s\). There is a unique selected root at each \(i\in J_s\)
and no root elsewhere. Fourier inversion proves
\eqref{eq:phases}. For \(u=1\) use
\(A^{-1}=\left(\begin{smallmatrix}0&-1\\1&n\end{smallmatrix}\right)\).
In the final assertion the \(v_\gamma\) form a basis by
ordinary Fourier inversion on \(P\).
\end{proof}

\section{An entire local block from a cyclic Sylow subgroup}
\label{sec:cyclic}

We retain \(s,H,P\) from Section~\ref{sec:rotation}. The
prime \(\ell\) is arbitrary. There is no hypothesis on the size
of a Sylow \(\ell\)-subgroup of \(G\) itself. A block here is a
connected component of the support graph of \(W=S_\ell\).

\begin{theorem}\label{thm:cyclic}
Suppose \(P\) is cyclic of order \(R\) and no two elements of
\(P\) are conjugate in \(H=C_G(s)\). Let
\(\lambda\) be a faithful linear character of \(P\). Then the block
of \(X_s\) has the following properties.
\begin{enumerate}
\item It has precisely \(R^2\) labels. The canonical ones are
\(J_0=\{\xi_t=X_{st}:t\in P\}\).
\item There is a partition into sets \(J_c\) of size \(R\)
indexed by \(c\in\mathbb Z/R\), with \(J_0\) as above. With
signs \(\varepsilon_i\), all positive on \(J_0\), one has
\[
       W_{i,\xi_t}=\frac{\varepsilon_i}{R}\lambda(t)^c
              \qquad(i\in J_c).
\]
Every entry of \(R W\) on the block is a root of unity.
\item Throughout the block, \((D/d_i)_\ell=R\) and
\((\theta_i)_{\ell'}=1\). For any representative \(0\le c<R\)
there is a coset \(\Lambda_c\) of \(\mu_R\) in the roots of
unity of \(\ell\)-power order and a bijection
\(\Lambda_c\to J_c\), \(\omega\mapsto i(c,\omega)\), such that
\[
           \theta_{i(c,\omega)}=\omega^{-c}.
\]
\end{enumerate}
\end{theorem}

We first give the rank argument underlying the proof. It will
also apply with nontrivial fusion in \(H\).

\subsection{An array of rotation traces}

For any stable virtual character \(\varphi\) of \(P\), define a
vector \(Y(a,b)\) for every nonzero integral pair. Write
\(g=\gcd(a,b)>0\) and choose \(A\in\mathrm{SL}_2(\mathbb Z)\)
of first row \((a/g,b/g)\). Set
\[
       Y(a,b)=\mathcal R_\ell(A^{-1})W^{-1}v_{\psi^g\varphi},
       \qquad Y(0,0)=\varphi(1)x_s.
\]
Indeed a change of the second row multiplies \(A\) on the left
by a lower unipotent. Conjugating it across \(W^{-1}\)
gives an upper unipotent, which fixes the canonical coordinates.
By construction
\begin{align}
 Y((a,b)B)&=\mathcal R_\ell(B^{-1})Y(a,b)
             &&(B\in\mathrm{SL}_2(\mathbb Z)), \label{eq:arrayaction}\\
 W^{-1}Y(a,b)&=Y(b,-a),&
 Y(a,b+a)&=\mathsf T_0^{-1}Y(a,b), \label{eq:arrayswap}\\
 Y(0,b)&=v_{\psi^b\varphi},&
 Y(a,0)&=W^{-1}v_{\psi^a\varphi}. \label{eq:arrayaxes}
\end{align}
The axes formulas for negative integers use \(W^2\), which inverts
the \(\ell\)-parts of the canonical labels. At zero use
\(\psi^0\varphi=\varphi(1)1\).

\begin{lemma}\label{lem:array}
For every \(a\) there is a unique finite expansion
\begin{equation}\label{eq:array}
       Y(a,b)=\sum_\omega \omega^b z_{a,\omega}
           \qquad (b\in\mathbb Z)
\end{equation}
with \(z_{a,\omega}\) integral vectors and \(\omega\) of
\(\ell\)-power order. A nonzero coordinate \(z_{a,\omega}(i)\)
requires \(\omega^a=(\mathsf T_0)_{ii}^{-1}\). At every prime above \(\ell\),
\[
                 Y(a,b)\equiv Y(a,0)
                 \pmod{\mathfrak l}.
\]
\end{lemma}

\begin{proof}
At \(a=0\) use eigenvalues in the ordinary virtual representation
of \(P\). For \(a\) a positive power of \(\ell\) or \(1\), use
Lemma~\ref{lem:localfourier}. To treat other \(a\), one may
remove the prime-to-\(\ell\) part of the gcd in the definition.
In detail let \(g=\ell^j d\) with \(d\) prime to \(\ell\). The
local diagonal matrix \(\Delta(d)=\operatorname{diag}(d,d^{-1})\)
acts on vectors of values by \(\psi^d\) in the \(\ell\)-variable.
As \(W\) inverts the diagonal torus, one can replace \(A\)
by \(\Delta(d)A\) locally and \(g\) by \(\ell^j\) in the Adams
operation, without changing the vector. Thus locally the first
row is \((a/\ell^j,b/\ell^j)\), read modulo \(N_\ell\). Any two
completions with the same first row differ on the left by a
lower unipotent. Put \(A_0=(|a|)_\ell\) for \(a\ne0\).
Adding \(A_0 N_\ell\) to \(b\) preserves
\(j=\min(v_\ell(a),v_\ell(b))\) and both reduced entries of
this row. Thus the period divides \(A_0 N_\ell\).
Writing \(a=u(|a|)_\ell\), choose \(b'\)
with \(u b'\equiv b\bmod (|a|)_\ell N_\ell\). Then
\[
        Y_\varphi(a,b)=Y_{\psi^u\varphi}((|a|)_\ell,b').
\]
Indeed the two reduced rows differ by the unit \(u\), so
the same diagonal calculation applies, also for negative
\(u\). Substitution of an invertible
multiple of the second variable permutes its Fourier
frequencies. This proves integrality in general.
The support condition follows by the shift in \eqref{eq:arrayswap},
and the congruence follows since each \(\omega\) reduces to one.
\end{proof}

\begin{lemma}\label{lem:hankel}
Suppose the axis \(Y(b,0)\) has period dividing \(R\), a power
of \(\ell\), and some coordinate of
\(\sum_{b=0}^{R-1}Y(b,0)\) is a unit at a prime above \(\ell\).
Then for each \(a\) at least \(R\) distinct frequencies
in \eqref{eq:array} have nonzero vector coefficients.
\end{lemma}

\begin{proof}
Fix such a coordinate \(j\) and define
\[
     F_a(b)=Y(b,-a)_j=(W^{-1}Y(a,b))_j.
\]
By Lemma~\ref{lem:array} applied to \(Y(k+l,-a)\), the matrix
\((F_a(k+l))_{0\le k,l<R}\) is integral at the prime, even
though \(W^{-1}\) need not be. Its reduction has entries \(Y(k+l,0)_j\)
on the cyclic group of order \(R\). Up to reversing a coordinate,
this is multiplication in the residual group algebra by the
polynomial with coefficients \(Y(b,0)_j\). That polynomial is
a unit because its value at \(1\) is nonzero and
\(X^R-1=(X-1)^R\) in the residue field. The matrix has rank
\(R\), also before reduction. In characteristic zero each
frequency in \eqref{eq:array} contributes at most a rank-one
matrix, namely a scalar times \((\omega^k\omega^l)_{k,l}\).
This proves the lower bound.
\end{proof}

\subsection{Equality for a faithful linear character}

We use the valuation formula \eqref{eq:mincol} in a form
that will also apply after a change of primes.

\begin{lemma}\label{lem:signed}
Let \(P\) be a cyclic group of order \(R\), a power of \(\ell\).
Take \(R\) distinct coordinate vectors \(e_{\xi_t}\), \(t\in P\),
allowing an initial sign change on any of the coordinates.
In this basis put \(v_c=\sum_t\lambda(t)^c e_{\xi_t}\) for
a faithful linear character \(\lambda\). Assume that
\begin{enumerate}
\item the sum \(v_0\) is fixed by the local modular group,
\item there is an array satisfying \eqref{eq:arrayaction}--%
\eqref{eq:arrayaxes}, with axes \(v_b,W^{-1}v_a\), and
Lemma~\ref{lem:array} in this basis,
\item for at least one \(t\), \((D/d_{\xi_t})_\ell=R\).
\end{enumerate}
Then the block has size \(R^2\) and the matrix and frequency
conclusions of Theorem~\ref{thm:cyclic} hold for \(W,\mathsf T_0\) in
this basis, with \(J_0=\{\xi_t:t\in P\}\). More precisely,
for every integer \(a\) one has
\[
 Y(a,b)=\sum_{\omega\in\Lambda_a}\omega^b
             \varepsilon_{i(a,\omega)}e_{i(a,\omega)}
\]
where \(\omega\mapsto i(a,\omega)\) bijects \(\Lambda_a\)
with \(J_{a\bmod R}\). Here \(\Lambda_0=\mu_R\) and
\(i(0,\lambda(t))=\xi_t\).
\end{lemma}

\begin{proof}
Sign changes conjugate the matrices by a real diagonal involution
and preserve symmetry and \eqref{eq:mincol}. The axis \(Y(b,0)\)
has period \(R\). For the \(t\) in (3), Fourier orthogonality gives
\[
        \sum_{b=0}^{R-1}\lambda(t)^{-b}Y(b,0)=R W^{-1}e_{\xi_t}.
\]
This vector has a unit coordinate at \(\ell\) by \eqref{eq:mincol}.
As the axis is integral and \(\lambda(t)\) reduces to one, the
unweighted sum has the same property.

Every \(Y(a,b)\) has squared norm \(R\). Indeed each nonzero
pair is obtained from \((g,0)\) by a unimodular matrix, and
\(W^{-1}v_g\) and \(v_0\) have this norm squared.
Parseval and Lemma~\ref{lem:hankel} give
\[
        R=\sum_\omega\|z_{a,\omega}\|^2
           \ \ge\ \#\{\omega:z_{a,\omega}\ne0\}\ \ge\ R .
\]
Here \(\|\cdot\|\) is the ordinary Euclidean norm of a column.
Each nonzero coefficient is consequently a signed coordinate
vector. Denote its index by \(i(a,\omega)\), its sign by
\(\varepsilon_{a,\omega}\), and the set of the \(R\) frequencies
by \(\Lambda_a\). At this stage the indices need not be distinct.

Because \(v_0\) is locally invariant,
\[
       \langle Y(a,b),v_0\rangle
           =\begin{cases}
             R& R\mid a,\ R\mid b,\\
             0&\text{otherwise}.
           \end{cases}
\]
For \(R\nmid a\) the identity for all \(b\) implies that each
\(z_{a,\omega}\) has zero sum on \(J_0\). A signed coordinate
vector with that property is supported outside \(J_0\).
For \(R\mid a\) all the coefficients are in \(J_0\), with
positive signs, because \(R\) signed coordinate vectors sum to
\(Y(a,0)=v_0\), which has \(R\) entries equal to one.

For \(t\in P\), it follows that the function
\[
       b\longmapsto (W^{-1}Y(a,b))_{\xi_t}=Y(b,-a)_{\xi_t}
\]
vanishes unless \(R\mid b\), and at zero has value
\(\lambda(t)^{-a}\). Multiplying this function by \(\zeta^b\)
for \(\zeta\in\mu_R\) leaves it unchanged. Its Fourier
coefficients are therefore constant on cosets of \(\mu_R\).
There are at most \(R\) of them and the function is nonzero.
This proves that \(\Lambda_a\) is one coset and that
\begin{equation}\label{eq:cyclicentry}
       \varepsilon_{a,\omega}(W^{-1})_{\xi_t,i(a,\omega)}
                     =R^{-1}\lambda(t)^{-a}.
\end{equation}
By symmetry and Fourier inversion the coordinate
\(i=i(a,\omega)\) in \(Y(c,0)=W^{-1}v_c\) is exactly
\[
           \varepsilon_{a,\omega}\,1_{c\equiv a\bmod R}.
\]
In particular two occurrences of the same label must have the
same sign and the same residue of the first parameter.
For fixed \(a\) they cannot occur twice, since on summing
the frequencies at \(b=0\) the coefficient is just that sign.
The \(R\) coordinates for \(a\) thus form a set \(J_a\)
depending only on \(a\bmod R\), and these sets are disjoint.

More precisely let \(i=i(c,\eta)\), \(j=i(a,\omega)\).
The function \(b\mapsto Y(b+c,-a)_i\) vanishes unless
\(R\mid b\), and at zero it equals \(\varepsilon_i\eta^{-a}\).
Writing this same function as \((W^{-1}Y(a,b+c))_i\), its
coefficient at \(\omega\) is
\((W^{-1})_{ij}\varepsilon_j\omega^c\). The coset argument
in \eqref{eq:cyclicentry} gives
\[
       (W^{-1})_{ij}
       =R^{-1}\varepsilon_i\varepsilon_j\eta^{-a}\omega^{-c}.
\]
These \(R^2\) entries in each such column already exhaust its
squared norm. The union of the \(J_a\) is an entire block.

Complex conjugating \eqref{eq:cyclicentry} gives
\(W_{i,\xi_t}=\varepsilon_i\lambda(t)^a/R\).
The minimum valuation in any of these columns is
\(-v_\ell(R)\), hence \((D/d_i)_\ell=R\) by \eqref{eq:mincol}.
The formula for the \(\ell\)-twist is the frequency support
condition. The axis \(Y(0,b)=v_b\) identifies \(\Lambda_0\)
and its indexing.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cyclic}]
Use \(\varphi=\lambda\), stable by the conjugacy hypothesis.
The section sum is locally invariant by Lemma~\ref{lem:local}
and \((D/d_{\xi_1})_\ell=|H|_\ell=R\). Apply Lemma~\ref{lem:signed}.
Every different \(\ell\)-section has canonical sum fixed by the
local modular group and orthogonal to each \(v_c\). Each
Fourier coefficient is therefore orthogonal to such sums,
excluding any additional canonical label. The block has
trivial complementary twist since \(W\) commutes with \(\mathsf T_{\ell'}\).
\end{proof}

\subsection{Determination by one phase}

\begin{corollary}\label{cor:phase}
In Lemma~\ref{lem:signed} there is a \(\beta\in\mu_R\) with
\[
  \Lambda_a=\{\omega:\omega^R=\beta^a\},\quad
  Y(a,b+R)=\beta^aY(a,b),\quad
  Y(a+R,b)=\beta^{-b}Y(a,b).
\]
In the signed basis indexed by \(0\le a<R\), \(\omega\in\Lambda_a\)
from that lemma, the entire local representation and the array
are determined by \(\beta\). On the vector \(W^{-1}v_1\),
\(\mathsf T_0^{-R}\) acts by \(\beta\).
\end{corollary}
\begin{proof}
Write \(\beta_a=\omega^R\) for \(\omega\in\Lambda_a\).
Then \(Y(a,-R)=\beta_a^{-1}W^{-1}v_a\), whence
\(Y(R,a)=\beta_a^{-1}v_a\) by \eqref{eq:arrayswap}.
The \(\xi_1\) coordinate of \(Y(R,a)\) is the \(a\)-th
power of a fixed \(R\)-th root of unity. Indeed
\(J_R=J_0\) as a set of indices, with positive signs. The
shift condition for the first parameter \(R\) gives
\(\omega^R=1\) on \(\Lambda_R\), since the twist on \(J_0\)
is trivial by the same condition at zero.
This proves \(\beta_a=\beta_1^a\), with \(\beta_1^R=1\).
Shifting the second variable now gives the first translation,
and applying \(W^{-1}\) gives the other one. In the indicated
basis the array is therefore specified at all pairs.
Fourier inversion shows that the array spans the whole block,
so \eqref{eq:arrayaction} specifies the representation. The
last assertion follows by shifting \(Y(1,0)\) by \(R\).
\end{proof}

\section{Combining primes in cyclic sections}\label{sec:hall}

For averaging on a central Hall subgroup of squarefree order
see \cite[Theorem 5.1]{PalcouxHexagon}. Here we combine the
entire local blocks, allowing repeated prime factors. An issue in doing so is that commuting
unitary matrices can have overlapping blocks. We will exclude extra
overlap by applying the rank argument again, after a change of
coordinates.

For a prime set \(\pi\), take \(s\in G_{\pi'}\) and \(H=C_G(s)\).
Let \(A\) be a cyclic Hall \(\pi\)-subgroup of \(H\) of order \(n\).
Write \(A=\prod_{\nu\mid n} A_\nu\), \(R_\nu=|A_\nu|\), and
choose faithful linear characters \(\lambda_\nu\) of the factors.

\begin{theorem}\label{thm:hall}
Suppose no two elements of \(A\) are conjugate in \(H\).
The \(S_\pi\)-block containing \(X_s\) has \(n^2\) labels.
The canonical ones are exactly \(X_{st}\), \(t\in A\).
The \(\pi\)-part of \(D/d_i\) is \(n\) throughout the block,
and all twists there have order supported on the primes of \(n\).
Up to signs on the noncanonical coordinates, the restricted
local modular representation is the tensor product of the
representations in Corollary~\ref{cor:phase}, one for each
\(\nu\mid n\). Under this identification the canonical basis
vector at \(st\) corresponds to the tensor product of the
coordinates at \(t_\nu\) in the respective sets \(J_0\).

In particular every entry of \(n S_\pi\) on the block is a
root of unity. For each \(\gamma\in\Irr(A)\) precisely \(n\)
labels satisfy
\begin{equation}\label{eq:hallentry}
    (S_\pi)_{i,X_{st}}=\frac{\varepsilon_i}{n}\gamma(t)
        \quad(t\in A),\qquad \varepsilon_i\in\{1,-1\}.
\end{equation}
For \(\gamma=1\) these are the canonical labels, with
\(\varepsilon_i=1\).
\end{theorem}

\begin{proof}
For \(\nu\mid n\), the normalizer of \(A_\nu\) in \(H\)
centralizes it, so Burnside's normal complement theorem applies.
The intersection of the resulting normal complements is a
normal \(\pi'\)-subgroup \(K\) with \(H=KA\) and \(K\cap A=1\).
Indeed the index of the intersection divides \(n\) and is a
multiple of each \(R_\nu\). Schur--Zassenhaus in the inverse
image of each cyclic subgroup of \(H/K\) now shows that \(A\)
represents all \(\pi\)-element classes. In fact for a
\(\pi\)-element \(t\), both \(\langle t\rangle\) and
\(A\cap K\langle t\rangle\) complement \(K\) in \(K\langle t\rangle\),
whose quotient by \(K\) is cyclic.

Primes in \(\pi\) not dividing \(n\) can be dropped. Their
local groups fix the canonical coordinates in question by
Lemma~\ref{lem:local}(2), and hence the space generated from
them by all other local groups. The assertion for \(n=1\)
follows at once. We induct on the number of prime divisors of
\(n\), using Theorem~\ref{thm:cyclic} and
Corollary~\ref{cor:phase} for a single prime.

\medskip
\noindent\textit{Two systems of blocks.}
When at least two primes occur, choose an odd one \(\ell\).
Write \(A=P\times B\), with \(|P|=R=R_\ell\),
\(|B|=m=n/R\), and put \(\sigma=\{\nu:\nu\mid m\}\),
\(W=S_\ell\), \(U=S_\sigma\). Use
\[
              e_{x,y}=e_{X_{sxy}}\qquad(x\in P,\ y\in B).
\]
For fixed \(y\), \(C_G(sy)=C_H(y)\) has Sylow \(\ell\)-subgroup
\(P\), with no fusion of its elements. We obtain a \(W\)-block
\(B_y\) of size \(R^2\). For fixed \(x\), \(C_G(sx)=C_H(x)\)
has Hall \(\sigma\)-subgroup \(B\) with the same conjugacy
property. By induction we obtain a \(U\)-block \(C_x\) of size
\(m^2\). The \(B_y\) are pairwise disjoint, and so are the
\(C_x\), by the description of their canonical coordinates.
In particular the canonical entries satisfy
\[
 \langle W e_{x,y},e_{x',y'}\rangle=\frac{\delta_{y,y'}}{R},
 \qquad
 \langle U e_{x,y},e_{x',y'}\rangle=\frac{\delta_{x,x'}}{m}.
\]

\medskip
\noindent\textit{Identifying the copies of the complementary action.}
The phase for each \(\nu\mid m\) on \(C_x\) is independent of
\(x\). Indeed put
\[
            h_x=U^{-1}\sum_y\lambda_\nu(y_\nu)e_{x,y}.
\]
By induction and Corollary~\ref{cor:phase}, \(h_x\) is an
eigenvector for \(\mathsf T_\nu^{-R_\nu}\) with this phase as
eigenvalue. All other factors of this tensor have the
invariant axis sum. Since \(W\) commutes with the complementary action,
\[
                  \langle W h_x,h_{x'}\rangle=m/R\ne0 .
\]
Consequently the eigenvalues agree. We may now use the same
signed indexing in every copy. Write the signed coordinate
vectors of \(C_x\) as \(f_{x,j}\) with the same index set \(J\)
for all \(x\), and \(f_{x,j(y)}=e_{x,y}\) for the canonical
indices. In this basis the \(\sigma\)-action has identical
matrices for every \(x\).

We record a fact about denominators in this identification.
There are operators \(L_{jy}\), each a linear combination of
elements of the \(\sigma\)-action, independent of \(x\), with
\begin{equation}\label{eq:transport}
                    f_{x,j}=\sum_y L_{jy} e_{x,y}.
\end{equation}
Their coefficients and matrix entries lie in a cyclotomic
field of \(\sigma\)-power conductor and are integral at \(\ell\).
For a single factor, take the Fourier coefficient at \(\omega\)
of \(Y(a,b)\) in Lemma~\ref{lem:signed}. This recovers exactly
the signed coordinate. Each term of the Fourier sum is a
local group operator applied to a sum of canonical coordinates
with coefficients of \(\nu\)-power order. The averaging
denominator is a power of \(\nu\), and the formula is the
same in all copies by the equality of the phases. Taking
products of these formulas proves \eqref{eq:transport}.
This also proves the assertion about entries, using
Lemma~\ref{lem:local} and the local Galois action.

\medskip
\noindent\textit{Transporting integrality.}
For a fixed \(j\), use \(f_{x,j}\) in place of \(e_{\xi_x}\)
in Lemma~\ref{lem:signed}, with \(\lambda=\lambda_\ell\).
All the hypotheses except possibly the third are automatic,
as we now verify. The sum over \(x\) is fixed by the \(\ell\)-action
by \eqref{eq:transport} and the corresponding statement for
each \(y\). Each vector \(f_{x,j}\) is fixed by \(\mathsf T_\ell\).
The array with these inputs can be defined by
\[
          Y_j(a,b)=\sum_y L_{jy}Y^y(a,b),
\]
where \(Y^y\) is the array at \(sy\) for the \(\ell\)-action.
Since each \(L_{jy}\) commutes with this action, the axes and
covariance identities hold, and the usual formula at a nonzero
pair uses the signed input \(\sum_x\lambda(x)^g f_{x,j}\).
Consequently its entries involve only roots of \(\ell\)-power
order and denominators at \(\ell\). The expansion in \(b\) has
\(\ell\)-power frequencies by the transport formula. Taking Fourier
coefficients directly gives elements of a cyclotomic field of
\(\ell\)-power conductor integral away from \(\ell\). By transport
they are also combinations of rational integers with coefficients
in a field of conductor prime to \(\ell\), integral at \(\ell\).
They are therefore rational integers. The shift identity gives
the frequency support condition.

\medskip
\noindent\textit{The intersections.}
Suppose a noncanonical coordinate of \(C_x\), indexed by \(j\),
lies in \(B_y\). Its \(\ell\)-part of \(D/d_i\) is \(R\).
Lemma~\ref{lem:signed} then shows that all \(R\) signed
coordinates \(f_{x',j}\) lie in this \(B_y\). None is canonical.
Their sum is fixed by \(W\), and has coefficient zero at
\(e_{1,y}\). Yet its image under \(W\) has coefficient at
\(e_{1,y}\) a sum of \(R\) signs divided by \(R\), by
Theorem~\ref{thm:cyclic} evaluated at \(1\in P\). This is
impossible because \(R\) is odd. Hence \(B_y\cap C_x\)
consists of just the coordinate
at \(sxy\).

\medskip
\noindent\textit{Completing the product.}
Let \(E\) be the coordinate projection onto the union of the
\(C_x\). It commutes with the \(\sigma\)-action. The intersections
just proved give
\[
 E W e_{x,y}=R^{-1}\sum_{x'}e_{x',y},\qquad
 E W f_{x,j}=R^{-1}\sum_{x'}f_{x',j},
\]
where the second identity follows from \eqref{eq:transport}.
The \(W\)-column of every \(f_{x,j}\) thus has an entry of
valuation \(-v_\ell(R)\), and the same holds for \(W^{-1}\) by
symmetry. Conversely \(R W^{-1}f_{x,j}\) is integral at \(\ell\)
by the identity
\[
    R W^{-1} f_{x,j}=\sum_{a=0}^{R-1}\lambda(x)^{-a}Y_j(a,0).
\]
Equation~\eqref{eq:mincol} verifies the third hypothesis of
Lemma~\ref{lem:signed} for
every \(j\). We obtain blocks of size \(R^2\) indexed by \(j\),
which are pairwise disjoint by the projection formula and the
nonvanishing of every entry within each such block.

These copies of the \(\ell\)-action have the same phase. In the
earlier eigenvalue comparison replace \(h_x\) by
\(k_j=W^{-1}\sum_x\lambda(x)f_{x,j}\). Now
\[
     \langle U k_j,k_{j'}\rangle
       =\sum_x\langle U f_{x,j}, f_{x,j'}\rangle\ne0,
\]
since the signed matrices are identical and all their entries
are nonzero. The same reasoning applies to \(\mathsf T_\ell^{-R}\).
In the signed indexing of Corollary~\ref{cor:phase} we thus
have identical \(\ell\)-actions in these blocks. The complementary
action on the \(f_{x,j}\) already acts on the \(j\)-index alone.
It commutes with the \(\ell\)-action. In fact each signed
basis vector with \(\ell\)-index \(i\) and complementary
index \(j\) is \(\sum_x M_{ix}f_{x,j}\) with \(M_{ix}\)
in the span of the \(\ell\)-action, independent of \(j\),
by the same Fourier recovery as in \eqref{eq:transport}.
Commuting the complementary action across each \(M_{ix}\)
gives exactly its original matrix on the second index.
Hence the two actions on the union give the stated tensor
product. In particular \(WU\)
has every entry nonzero on this union, which is an entire
block of size \(R^2m^2\).

The \(\pi\)-section sum at any other section is fixed by the
local groups and is orthogonal to the generating canonical
vectors, so no further canonical coordinate occurs. Complementary
twists are trivial by commutation. For each \(\nu\mid n\),
the tensor description and \eqref{eq:mincol} give
\((D/d_i)_\nu=R_\nu\), and the omitted primes have trivial
local action. Finally \eqref{eq:hallentry} follows by multiplying
the formulas in Theorem~\ref{thm:cyclic}.
\end{proof}

\section{Cyclic Sylow subgroups with conjugacy}\label{sec:fusion}

We now allow conjugacy between different elements of \(P\).
For the case of a Sylow subgroup of \(G\) of odd prime order
compare \cite[Theorem 4.1]{PalcouxHexagon}.
We separate the determination of one row from the rest of the
argument. The order of \(P\) can be an arbitrary prime power,
and \(P\) need only be Sylow in \(C_G(s)\).
We first compare Fourier coefficients for faithful linear
characters, then descend through the smaller character orders.

Return to the notation of Section~\ref{sec:rotation}, with
\(s\) an \(\ell'\)-element and \(P\) a cyclic Sylow subgroup
of \(H=C_G(s)\). Write \(R=|P|>1\) and
\(\Gamma=N_H(P)/C_H(P)\), of order \(r\). By the Sylow theorem
in the centralizer of an element of \(P\), its \(H\)-conjugates
in \(P\) form just its \(\Gamma\)-orbit. As \(P\) is abelian,
\(r\) is prime to \(\ell\), so \(r\mid \ell-1\), and \(\Gamma\)
acts freely off the identity on \(P\) and its dual. Continue
to write \(\xi_t=X_{st}\). Use \(t\) to index representatives
of the nonidentity orbits and \(a\) for representatives of the
nonzero orbits in \(\ZZ/R\). Put
\[
 k=(R-1)/r,\quad \alpha_a=\gcd(a,R),\quad
 \rho_a(t)=\sum_{u\in\Gamma}\lambda(t)^{ua},
 \qquad w=R W^{-1}e_{\xi_1},
\]
where \(\lambda\) is a faithful linear character of \(P\).
The column \(w\) is fixed under local Galois symmetry since
the diagonal actions fix \(e_{\xi_1}\). Hence it
is rational, and its integrality follows from \eqref{eq:mincol}
and local integrality away from \(\ell\). Use \(\tau_i=(\mathsf T_0)_{ii}\).

Use the single array \(Y\) of Section~\ref{sec:cyclic} with
\(\varphi=\rho_1\), and put
\[
 x=x_s,\qquad v_a=v_{\rho_a},\qquad
 n_a=Y(a,0)=W^{-1}v_a,\qquad b_a=n_a-r x .
\]
We also use integral indices, with \(v_0=r x\). For a nonzero
residue \(a\), orthogonality on \(P\) gives
\begin{align}
 \langle n_a,x\rangle&=r-1,&
 \langle n_a,n_c\rangle &= R\,1_{a\Gamma=c\Gamma}+r(r-1),
       \label{eq:ngram}\\
 \langle b_a,b_c\rangle&=R\,1_{a\Gamma=c\Gamma}+Rr,&
 w&=R x+\sum_{a\bmod\Gamma} b_a .             \label{eq:bgram}
\end{align}
Here \(c\) also has nonzero residue and the last sum uses just
the \(k\) representatives. Indeed on nonidentity orbit
representatives the matrix \(\mathsf P=(\rho_a(t))_{t,a}\) has row and
column sums \(-1\) and \(\mathsf P^*\mathsf P=RI-rJ\), with \(J\) the all-ones
matrix.

\begin{proposition}\label{prop:excess}
For \(R\nmid a\), at least \(R\) frequencies occur in the
expansion \eqref{eq:array}. The number of nonzero coefficients
in excess of \(R\), plus the sum of
\(\|z_{a,\omega}\|^2-1\) over the nonzero coefficients, is
\(r(r-1)\). In particular the integer
\[
                    h=r-z_{a,1}(\xi_1)
\]
satisfies \(1\le h\le 2r-1\). If \(\ell\nmid a\), then
\(h=-b_a(\xi_1)\).
\end{proposition}
\begin{proof}
Now \(\sum_{b\bmod R}Y(b,0)=r w\), with a unit entry at \(\ell\)
by \eqref{eq:mincol}. Lemma~\ref{lem:hankel} applies. The
squared norm is \(R+r(r-1)\) at every pair \((a,b)\) with
\(R\nmid a\). Parseval gives the excess identity. Thus
\(\|z_{a,1}\|^2\le 1+r(r-1)\). Its sum over the section is
\(r-1\) by \eqref{eq:ngram} and invariance of \(x\).
On the remaining coordinates in this section the squared norm
is at least the absolute value of their sum. Consequently
\[
               (r-h)^2+|h-1|\le 1+r(r-1).
\]
This implies the claimed bounds for integers \(h\).
When \(a\) is a unit, the only possible frequency on the
canonical coordinates is one.
\end{proof}

\begin{theorem}\label{thm:orb}
Suppose \(s=1\), \(r\ge3\) is odd, and \((\ell-1)/r\ge2\).
Then
\begin{equation}\label{eq:onecolumn}
                   w_{\xi_t}=1\qquad(t\ne 1).
\end{equation}

The vector \(n_a\) on the section is \((r-1)e_{\xi_1}\) for every
nonzero residue \(a\). For any \(\ell\)-power root \(t'\ne1\)
and nonzero residues \(a,c\) one has
\begin{equation}\label{eq:twistgram}
   \langle b_a(t'),b_c(t')\rangle
     =1_{a\Gamma=c\Gamma}\alpha_a\,1_{(t')^{R/\alpha_a}=1},
\end{equation}
where \(b_a(t')\) denotes projection onto \(\tau=t'\).
On these eigenspaces each nonzero row across the \(k\) columns
has a single nonzero entry, equal to \(1\) or \(-1\).

For \(\tau=1\) the coefficient vectors in \eqref{eq:array} at
\(\omega\in\mu_{\alpha_a}\setminus\{1\}\) are also signed
coordinate vectors, all disjoint as \(a\) runs over the
representatives and \(\omega\) varies. More generally, for
each such \(a\) the \(R\) frequencies are exactly \(\mu_R\),
and for \(\omega\ne1\) all \(z_{a,\omega}\) are signed
coordinate vectors with mutually disjoint supports across
the representatives and these frequencies. The remaining columns
\[
                  V_a=r e_{\xi_1}-z_{a,1}
\]
are supported at \(\tau=1\), are disjoint from all the signed
coordinates just identified, and satisfy
\[
        V_a(\xi_1)=1,\qquad
        \langle V_a,V_c\rangle=r+1_{a\Gamma=c\Gamma}.
\]
They vanish at every other canonical coordinate of the original
section and have sum zero on each different section.
\end{theorem}

\subsection{A height estimate}
For a cyclotomic integer \(y\), denote the mean square of
its conjugates by \(H(y)=\operatorname{Av}_\sigma|\sigma y|^2\).
Here is the elementary estimate we shall use.

\begin{lemma}\label{lem:height}
Suppose \(y\in\ZZ[\zeta_{\ell^d}]\), \(d\ge1\), is fixed
by a subgroup of order \(r\ge3\) prime to \(\ell\) in
the cyclotomic Galois group. If \(H(y)<r\), then
\(y\in\ZZ[\zeta_\ell]\). If moreover \(y\) is irrational
then \(H(y)\ge r(\ell-r)/(\ell-1)\), provided \(2r\le \ell-1\).
\end{lemma}

\begin{proof}
Group the coefficients of powers of \(\zeta_{\ell^d}\)
by exponent modulo \(\ell^{d-1}\). Within each block the
\(\ell\) integer coefficients \(c_j\) are unique up to a
common shift, by the cyclotomic polynomial. Averaging over
units gives zero cross terms between distinct blocks, and
contribution
\[
                 \frac{1}{\ell-1}\sum_{i<j}(c_i-c_j)^2
\]
within a block. Each nonzero contribution is at least one.
Nonzero block indices have free orbits under the subgroup,
so only the zero block can contribute. In this block, at
order \(\ell\), the coefficients at nonconstant powers are
constant on subgroup orbits. Indeed a common shift is
excluded by the coefficient at zero. For an irrational
value there are at least two different coefficients on
the nonconstant powers. The number of positions taking
one of these values, counting also the constant position
if appropriate, is between \(r\) and \(\ell-r\). Counting
unequal pairs gives the assertion.
\end{proof}

\subsection{A variance identity on the elements of order \texorpdfstring{\(\ell\)}{\unichar{8467}}}
\label{sec:variance}

We now give a way of proving the column condition itself.
Here \(P\) is Sylow in \(G\), \(s=1\), and \(\xi_1=0\).
Write
\[
              K=\frac{\ell-1}{r},\qquad n=\frac{RK}{\ell}.
\]
Thus \(K\) counts the classes of elements of order \(\ell\), and
\(n\) the orbits of faithful linear characters. We call
their indices \(a\) primitive. In this subsection a sum indexed
by \(a\) ranges over just these \(n\) representatives.

For a label with \(\tau_i\ne1\), called active here, let
\(H_i(t)=\lambda_i(X_t)\) for \(t\in P\). Indeed
\[
    H_i(t)=\frac{|t^G|}{d_i}\chi_i(t),\qquad
    \sigma_u H_i(t)=H_i(t^u)
\]
for \(u\) prime to \(\ord(t)\), with the Galois action on
\(\mathbb Q(\zeta_{\ord(t)})\). Thus these numbers lie in
that field and are algebraic integers by Verlinde integrality.
Define
\[
   J_i=-\sum_{[t]:\,\operatorname{ord}(t)=\ell} H_i(t),
   \qquad E(\xi)=\operatorname{Av}_{u}(1-\xi^u)
\]
where \(u\) ranges over the units modulo the order of the
\(\ell\)-power root \(\xi\). Hence \(E(1)=0\), \(E(\xi)=\ell/(\ell-1)\)
at order \(\ell\), and \(E(\xi)=1\) at higher orders.
Use \(A_i=E(\tau_i)|S_{i0}|^2\). Sums indexed by \(i\) below
run over the active labels.

\begin{lemma}\label{lem:variance}
There are integers \(j_i\) such that \(J_i=1+\ell j_i\).
For each \(i\) there is an integral vector \(m_i\) of length
\(K\) and coordinate sum \(J_i\) such that
\begin{align}
 \ell\sum_i A_i\left(\|m_i\|^2-\frac{J_i^2}{K}\right)
          &=K-1, \label{eq:var1}\\
 \sum_i A_i J_i^2 &\le \frac{\ell K}{\ell-1}.\label{eq:var2}
\end{align}
For \(K\ge2\), one has
\[
                        n_a(0)=r-1\quad(\ell\nmid a).
\]
\end{lemma}

\begin{proof}
Since \(S x=Vx\) and \(V\) commutes with \(\mathsf T_0\),
the active coordinates of \(Sx\) vanish. Dividing by
\(S_{i0}\) gives \(\sum_{[t]\subset P}H_i(t)=0\),
including \(H_i(1)=1\), with one representative per
\(G\)-class meeting \(P\). For elements of order \(\ell^j\),
the sum is a cyclotomic trace divided by \(r\), since powering
gives all the elements of that order. For \(j>1\) this sum is
a rational integer divisible by \(\ell\). Indeed the trace of
each power of a primitive \(\ell^j\)-th root is divisible by
\(\ell^{j-1}\), and \(\ell\nmid r\). This proves the congruence.

At order \(\ell\) the nonconstant powers of a primitive root
form an integral basis. Invariance under \(\Gamma\) groups
the coefficients into orbits, giving the vector \(m_i\).
The sum of each orbit character over the \(K\) positions
is \(-1\). By orthogonality the squared norm after subtracting
the mean is \(\ell(\|m_i\|^2-J_i^2/K)\), just as for the matrix
\(\mathsf P\) in \eqref{eq:ngram}.

To sum this norm, take the compression of
\(S^*\operatorname{diag}(E(\tau_i))S\) to these \(K\)
coordinates, allowing all labels in the diagonal with value
zero off the active part. On the space of coordinate sum zero
the compression is the identity. Indeed \(S^* \mathsf T_0^u S\)
equals \(W^{-1} \mathsf T_0^u W\). For a local unit \(u\),
\[
 W^{-1} \mathsf T_0^u W
    =\mathsf T_0^{-u^{-1}} W\,\mathcal R_\ell(\Delta(-u))\,
                                      \mathsf T_0^{-u^{-1}} .
\]
This is the factorization of \(L(-u)\). The two diagonal
twists are trivial on canonical rows and columns. Averaging
the power permutation on the input, over units at a common
level including the orders of the group elements, kills
the space of sum zero by transitivity. Taking the trace
on that space gives
\eqref{eq:var1}. Bounding the quadratic form on the all-ones
vector by \(\ell/(\ell-1)\) times its squared norm gives
\eqref{eq:var2}.

For any nonzero \(a\bmod R\), define
\begin{equation}\label{eq:hdef}
 h_a(l)=\frac1R\sum_i(1-\tau_i^l) w_i b_a(i)
        =r-Y(al,a)_0 .
\end{equation}
Indeed \(W^{-1}Y(al,a)=Y(a,-al)=\mathsf T_0^l n_a\),
\(W n_a=v_a\), and \(W_{0i}=w_i/R\) since \(w\) is real.
For the primitive indices,
\[
           \sum_a v_a=(R-R/\ell)e_0-\frac{R}{\ell}
                     \sum_{[t]:\,\operatorname{ord}(t)=\ell}e_{X_t}
\]
by the sum of the faithful linear characters of \(P\).
As \(V^{-1}\) is unitary and commutes with \(\mathsf T_0\), we can
apply it to both \(W^{-1}e_0\) and \(W^{-1}\sum_a v_a\)
in their pairing with the twist. This replaces \(W^{-1}\)
by \(S^{-1}\). In fact \(S^{-1}e_0\) has entries \(S_{i0}\),
and at an active \(i\) the other transformed input satisfies
\[
   \frac{1}{n}\left(S^{-1}\sum_a v_a\right)_i
      =\frac{\ell-1+J_i}{K} S_{i0}.
\]
Thus
\begin{equation}\label{eq:primmean}
 z(l):=\frac1n\sum_a h_a(l)=
 \frac{\ell}{K}\sum_i (1-\tau_i^l)|S_{i0}|^2(1+j_i).
\end{equation}
Since \(Y(a,a)=\mathsf T_0^{-1}n_a\), we have
\(h_a(1)=r-n_a(0)\), which is a common positive integer by the
diagonal torus and Proposition~\ref{prop:excess}. Averaging
\eqref{eq:primmean} over the Galois group yields
\[
             h_a(1)=\frac{\ell}{K}\sum_i A_i(1+j_i).
\]
When \(j_i=0\), the parenthesis in \eqref{eq:var1} is at least
\(1-1/K\). For \(K\ge2\) these indices contribute at most one
to \(h_a(1)\). The terms with \(j_i<0\) are nonpositive.
For \(j_i>0\), use
\((1+j_i)/J_i^2\le 2/(\ell+1)^2\) and \eqref{eq:var2}. Their
contribution is at most \(2\ell^2/((\ell-1)(\ell+1)^2)<1\).
Hence \(h_a(1)=1\).
\end{proof}

\subsection{From primitive indices to all lower translations}

\begin{proposition}\label{prop:translations}
Under the hypotheses of Theorem~\ref{thm:orb} one has
\[
               h_a(l)=1\qquad(\ell\nmid a,\ R\nmid l).
\]
\end{proposition}
\begin{proof}
In this proof \(\ell\ge7\). Put
\[
 B_2=\frac{\ell}{K}\sum_i A_i j_i^2
       \le\frac{\ell^2}{(\ell-1)^3}\le\frac14
\]
using \eqref{eq:var2} and \(|J_i|\ge(\ell-1)|j_i|\).
In the sum \((\ell/K)\sum_i A_i(1+j_i)=1\) the total absolute
weight of negative terms is at most \(B_2/4\), since
\(-1-j\le j^2/4\). Consequently, with \(\operatorname{Av}\)
denoting the Galois mean, \eqref{eq:primmean} gives
\begin{equation}\label{eq:meanrange}
 -\frac{\ell B_2}{4(\ell-1)}\le\operatorname{Av} z(l)
                 \le\frac{\ell}{\ell-1}(1+B_2/4).
\end{equation}
The two bounds lie strictly between \(-1\) and \(2\).

For a unit \(d\), the local action of \(\Delta(d)\) sends
\(n_a\) to \(n_{a/d}\) by the axes formula and the diagonal
action on \(v_a\). These permutations fix \(w\), act transitively
on the primitive inputs and power the twists by unit squares.
More precisely, since \(\tau_{\hat d i}=\tau_i^{d^2}\),
\[
                  h_{a/d}(l)=\sigma_{d^{-2}}h_a(l).
\]
One may work at any common \(\ell\)-power level containing
\(\mu_R\) and the twists in question. Thus the \(h_a(l)\)
are conjugates under squares. They are cyclotomic integers
by \eqref{eq:hdef} and
Lemma~\ref{lem:array}. The mean \(z(l)\) is also the mean
of \(h_a(l)\) under these squares. In \eqref{eq:primmean}
we may therefore replace each \(\tau_i^l\) by its average
\(L(\tau_i^l)\) under squares. This average vanishes at order
divisible by \(\ell^2\). At order \(\ell\) it equals
\[
      \frac{-1\pm\sqrt{\ell^*}}{\ell-1},\qquad
                 \ell^*=(-1)^{(\ell-1)/2}\ell,
\]
by the quadratic Gauss sum. Indeed, for the quadratic
character \(\eta\) and a primitive root \(\zeta\), the sum
\(g=\sum_{v\ne0}\eta(v)\zeta^v\) has
\(\bar g=\eta(-1)g\) and
\[
 |g|^2=\sum_{d\ne0}\eta(d)\sum_{v\ne0}\zeta^{(d-1)v}=\ell .
\]
The units congruent to one modulo \(\ell\) are squares,
which also proves the vanishing at higher order by averaging.
In particular
\begin{equation}\label{eq:primH}
 H(z(l))\le \frac{\ell(\ell+1)}{(\ell-1)^2}(1+B_2/2)^2.
\end{equation}
Indeed \(H(1-L(\xi))\le\ell(\ell+1)/(\ell-1)^2\)
at every order. The total absolute weight in
\eqref{eq:primmean} is at most \(1+B_2/2\), since
\(E(\tau_i)\ge1\) on the active labels. Apply the triangle
inequality to the square root of the height.

We show that \(h_a(l)\) is rational. It is fixed by the
lift of \(\Gamma^2=\Gamma\) of order \(L_0=r\) prime to
\(\ell\), by \eqref{eq:hdef} and the diagonal action.
If \(L_0=(\ell-1)/2\), we will still need to exclude conductors
larger than \(\ell\). For this and the other cases let \(B\)
consist of the \(n_a\) on the active labels for the primitive
indices. By \eqref{eq:ngram} and Lemma~\ref{lem:variance},
\[
              B^*B\le RI+(r-1)J
\]
because the removed unit row is constant \(r-1\).
Set \(A=RI+(r-1)J\). The operator \(A^{-1/2}B^*\) has
norm at most one since \(A^{-1/2}B^*B A^{-1/2}\le I\).
For the column \(t=((1-\tau_i^l)w_i)_i\) on active labels,
one has \(B^*t=R(h_a(l))_a\). Use
\[
 A^{-1}=R^{-1}\left(I-\frac{r-1}{R+(r-1)n}J\right)
\]
and divide the squared norm inequality by \(nR\).
Since \(V^{-1}w=R S^{-1}e_0\) and \(V\) preserves the
local twists, this gives
\[
  \frac1n\sum_a|h_a(l)|^2
       -\frac{(r-1)n}{R+(r-1)n}|z(l)|^2
    \le\frac{2\ell}{K}\sum_i(1-\operatorname{Re}\tau_i^l)|S_{i0}|^2.
\]
Subtract \(2\operatorname{Re}z(l)\), add one, and average.
All \(h_a(l)-1\) have the same height. By \eqref{eq:primmean}
the remaining sum on the right uses
\(-j_i\le j_i^2\) and
\(E(\tau_i^l)\le\ell E(\tau_i)/(\ell-1)\). Thus
\begin{equation}\label{eq:primheight}
 H(h_a(l)-1)\le 1+\frac{2\ell}{\ell-1} B_2
              +\frac{(r-1)K}{\ell+(r-1)K} H(z(l)).
\end{equation}

Here are the height comparisons in detail. The coefficient
of \(H(z(l))\) is less than \(1/2\). By \eqref{eq:primH}
the bound in \eqref{eq:primheight} is less than
\(1+7/12+\tfrac12(14/9)(9/8)^2<3\).
For \(\ell\ge13\), we have \(B_2\le1/10\), giving the stronger
bound
\[
 1+\frac{13}{60}+\frac12\frac{13\cdot14}{12^2}
                \left(\frac{21}{20}\right)^2<2.
\]

By Lemma~\ref{lem:height}, applied to \(h_a(l)-1\),
it remains only to handle conductor dividing \(\ell\).
If \(L_0<(\ell-1)/2\), then \(\ell-1\ge4L_0\) since \(L_0\)
is odd. Hence \(\ell\ge13\), and an irrational value would give
height at least \(L_0(\ell-L_0)/(\ell-1)>2\).

When \(L_0=(\ell-1)/2\), the action of squares fixes \(h_a(l)\),
so \(h_a(l)=z(l)\).
The coefficient of \(\sqrt{\ell^*}\) in this quadratic number
has absolute value at most \((1+B_2/2)/(\ell-1)<1/2\), by
\eqref{eq:primmean} and the square averages. Since a quadratic
integer in this field has half-integral coefficients, it must
be rational. This completes the rationality proof.

By \eqref{eq:meanrange}, \(h_a(l)\) is either zero or one.
It remains to exclude zero for \(R\nmid l\). It suffices
to take \(a=1\) and \(l=\ell^j\) by Galois conjugation and the
diagonal action. The case \(j=0\) was already proved.
If \(h_1(l)=0\), then \(Y(l,1)_0=r\).
Write \(u=r-z_{l,1}(0)\), so \(1\le u\le2r-1\) by
Proposition~\ref{prop:excess}. All the frequencies at the
unit coordinate divide \(l\). Write
\(c_m=z_{l,\zeta^m}(0)\) for a primitive \(l\)-th root
\(\zeta\). The polynomial \(\sum_{m=0}^{l-1}c_m X^m-r\)
is a multiple of
\(\Phi_l(X)=\sum_{v=0}^{\ell-1} X^{v l/\ell}\) with quotient
of degree less than \(l/\ell\), so \(c_{v l/\ell}=c_0-r=-u\)
for \(1\le v<\ell\). Each of these
vectors has sum zero on the section and hence squared norm
at least \(u^2+u\). Their excess, together with that at
frequency one, is at least
\[
 (r-u)^2-1+(\ell-1)(u^2+u-1).
\]
This increases for \(u\ge1\) since \(2r\le \ell-1\).
At \(u=1\) it already exceeds \(r(r-1)\). This contradicts
Proposition~\ref{prop:excess}.
\end{proof}

\subsection{Recovering the coefficients}

\begin{proof}[Proof of Theorem~\ref{thm:orb}, unit indices]
For the primitive indices write \(B\) for the matrix
of the \(b_a\) on the active rows. Removing the unit row
of value \(r-1\) in \eqref{eq:ngram} gives
\begin{equation}\label{eq:orbB}
              B^*B\le RI+(r-1)J .
\end{equation}
We use \(D_{t,a}=n_a(\xi_t)\) for \(t\ne1\), whose sums over
\(t\) are zero for these indices.
Fix \(\ell\nmid a\) and use, for \(\xi\ne1\),
\[
 U_\xi=\langle b_a(\xi),w\rangle,\qquad
 V_\xi=\|b_a(\xi)\|^2,\qquad
 U_1=R-\sum_{\xi\ne1}U_\xi .
\]
Work in a finite group of \(\ell\)-power roots containing
both the local twists and \(\mu_R\), assigning zero to
unoccupied nontrivial twists. By Proposition~\ref{prop:translations}
and \eqref{eq:hdef} the Fourier transform
\(\sum_\xi \xi^l U_\xi=R(1-h_a(l))\) vanishes off the
multiples of \(R\). Thus \(U\) is constant on cosets
of \(\mu_R\). The subgroup \(\Gamma^2\), lifted with order
\(r\) to this level, preserves \(U,V\)
away from one and acts freely on the nonidentity cosets.
If a nonidentity coset contributed, its orbit would cost at
least \(2R\) in \(\sum V_\xi\), whereas \eqref{eq:orbB}
permits at most \(R+r-1<2R\). Since \(\sum U_\xi=R\),
\(U\) is the indicator of \(\mu_R\). In particular
\(V_\xi-U_\xi\ge0\) away from one.

For primitive \(a,c\), the modular relation gives
\begin{equation}\label{eq:orbdiag}
 \sum_\xi(1-\xi)\langle b_a(\xi),b_c(\xi)\rangle
      = R\,1_{a\Gamma=c\Gamma}
         -\sum_t \rho_a(t) D_{t,-c}.
\end{equation}
To see this put \(u_a=v_a-r x\). The columns \(b_a\) are
real and \(W u_c=b_{-c}\). Therefore
\(b_a^{\mathsf t}\mathsf T_0 b_c=u_a^{\mathsf t}W u_c\) by
\(W^{-1}\mathsf T_0 W^{-1}=\mathsf T_0^{-1}W \mathsf T_0^{-1}\). Use the vanishing
column sums of \(D_{t,c}\) and \eqref{eq:bgram}. More
explicitly, summing only over the nonidentity representatives,
\[
 u_a^{\mathsf t}W u_c
 =\sum_t(\rho_a(t)-r)(D_{t,-c}-r)
 =Rr+\sum_t\rho_a(t)D_{t,-c}.
\]

At \(c=a\), subtract \(\sum_{\xi\ne1}(1-\xi)U_\xi=R\).
The total excess \(\sum_{\xi\ne1}(V_\xi-U_\xi)\) is at most
\(r\). If equal to \(r\), equality in \eqref{eq:orbB} on this
column forces \(D_{t,a}=0\), and also \(D_{t,-a}=0\) since
\(W^2\) permutes the section by inversion. This contradicts
strict positivity of the real part of the excess sum weighted
by \(1-\xi\). Since the excess is a multiple of the
odd orbit length \(r\), this proves \(V_\xi=U_\xi\)
for \(\xi\ne1\).

Every occupied coordinate there has entry \(1\) or \(-1\)
equal to its \(w\)-entry. Mixed inner products for unit indices
are consequently nonnegative. The last sum in
\eqref{eq:orbdiag} vanishes for all unit \(a,c\), by Galois
conjugation of the equality for \(a=c\) with \(c\) fixed.
Real parts prove disjointness for different unit orbits.
This proves \eqref{eq:twistgram} on the unit indices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:orb}, descent and the trivial twist]
We give the details of the descent, since an estimate at just
the unit indices would lose the characters of smaller order.
For each representative \(a\) put \(\alpha=\alpha_a\) and
consider \(Y(a,b)\) for \(0\le b<\alpha\). The shift by
\(\alpha\) acts by a fixed power of \(\mathsf T_0^{-1}\).
In fact writing \(a=\alpha u\), take an inverse of \(u\)
at a sufficiently high \(\ell\)-power level to include the
period in \(b\). Apply \eqref{eq:arrayswap} that many times.
At twist \(\xi\) the possible frequencies are precisely
the candidates \(\omega\) satisfying
\(\omega^\alpha=\xi^{-u^{-1}}\). They form a coset of
\(\mu_\alpha\).
We induct on \(\alpha\) to prove \eqref{eq:twistgram}.
Assume this identity for all smaller values and their mixed
pairings. Take \(a,c\) with \(\alpha_a,\alpha_c\le\alpha\).
For each of them with gcd equal to \(\alpha\), omit the
index \(b=0\) or \(d=0\), respectively. The projected
pairings at any twist \(\xi\) are
\begin{equation}\label{eq:pair}
 \langle Y(a,b)(\xi),Y(c,d)(\xi)\rangle
 =r(r-1)1_{\xi=1}
  +\alpha_a\,1_{a=c}\,1_{b=d}\,1_{\xi^{R/\alpha_a}=1}.
\end{equation}

In detail, replace \(b,d\) by \(b'=b+la,d'=d+jc\). After
any such translations they can be simultaneously translated
further, by adding \(v a,v c\) respectively, to ensure
\(v_\ell(b')\le v_\ell(a)\) and \(v_\ell(d')\le v_\ell(c)\), with both
gcds with \(R\) smaller than \(\alpha\). At most two residues
of \(v\bmod \ell\) are forbidden. For the new indices the
valuation is already strictly smaller by the omission of zero.
A common translation preserves the full pairing. Rename
the translated second parameters \(b',d'\). Then
\[
                 Y(a,b')=W \mathsf T_0^{a/b'} n_{b'}
\]
and similarly for \(c,d'\). To read the exponent,
put \(\delta=\gcd(R,b')\) and choose an integer \(m\) with
\[
       (b'/\delta)m\equiv a/\delta\pmod {R N_\ell}.
\]
This is possible because \(b'/\delta\) is a unit at \(\ell\).
Then \(b'm\equiv a\bmod\delta N_\ell\), so the period proved in
Lemma~\ref{lem:array} and \eqref{eq:arrayswap} give
\(Y(a,b')=W Y(b',-a)=W Y(b',-mb')=W\mathsf T_0^m n_{b'}\).
The modulus also fixes \(m\bmod R/\delta\), independently
of any relation between \(N_\ell\) and \(R\).
In the full pairing the Weyl factors cancel.
The axes \(n_{b'},n_{d'}\) depend only on their orbits.
At nontrivial twists they agree with
the projections of the corresponding columns \(b_{b'},b_{d'}\).
By the induction hypothesis and \eqref{eq:ngram} the full
pairing equals
\[
 r(r-1)+1_{b'\Gamma=d'\Gamma}\,
       \delta\sum_{\xi^{R/\delta}=1}\xi^{a/b'-c/d'}.
\]
The second term is understood to be zero for distinct orbits.
For equal orbits \(\gcd(R,d')=\delta\), so both exponents are
defined modulo \(R/\delta\). The term at twist \(1\) is obtained
by subtracting all other twists from the Gram matrix of the axes. The extra term is
\(R\) exactly when \(b',d'\) agree up to \(\Gamma\) modulo \(R\)
and \(a/b'\equiv c/d'\bmod R/\delta\), and zero otherwise.
The two congruences force \(a,c\)
to represent the same orbit. Thus \(a=c\), and the multiplier
in \(\Gamma\) is trivial since \(R\nmid a\). We then need
\(b=d\), since \(0\le b,d<\alpha_a\), and
\(l\equiv j\bmod R/\alpha_a\). The original pairing with
shifts \(l,j\) weights the contribution at \(\xi\) by
\(\xi^{j-l}\). Fourier inversion in \(l-j\) proves \eqref{eq:pair}.

Fix a new \(a\) and \(\xi\ne1\). If \(\xi^{R/\alpha}\ne1\),
all terms \(Y(a,b)(\xi)\) with \(0<b<\alpha\) vanish.
The integral Fourier coefficients in the allowed coset
therefore all equal \(b_a(\xi)/\alpha\), giving squared norm
zero or at least \(\alpha^2\) for \(b_a(\xi)\).
If \(\xi^{R/\alpha}=1\), the \(\alpha\) integral coefficient
vectors in the allowed coset have pairwise squared distance two.
This follows by subtracting the Fourier sums, so that the
term \(b=0\) cancels, and using \eqref{eq:pair}. For two
different candidates \(\eta,\omega\) the squared distance is
\[
 \alpha^{-2}\sum_{b=1}^{\alpha-1}\alpha
                         |\eta^{-b}-\omega^{-b}|^2=2 .
\]
They have the form
\[
               C+\epsilon_j e_{i_j}\qquad(1\le j\le\alpha)
\]
with \(C\) integral, \(\epsilon_j=\pm1\), and distinct
\(i_j\). In fact their differences from the first vector
have squared norm two and pairwise inner product one. Their
two-point supports are therefore distinct and meet pairwise.
Since \(\alpha\ge\ell\ge 2r+1\ge7\), there are more than three,
so they cannot form a triangle and must have a common point.
The sign there agrees in all the differences. This proves the
description. The sum \(b_a(\xi)\) of the coefficient vectors
has squared norm \(\alpha\) if \(C=0\), and at least
\(\alpha+\alpha(\alpha-2)\) otherwise, using
\(\sum |C_i|\le\|C\|^2\).

The lower bounds total \(R-\alpha\) over \(\xi\ne1\).
By \eqref{eq:ngram} this leaves at most
\(\alpha+r(r-1)<\alpha(\alpha-2)\) since
\(\alpha\ge \ell\ge7\) and \(2r\le \ell-1\).
This proves the diagonal assertion and gives
signed coordinates at all the required frequencies. For an
earlier \(c\), \eqref{eq:pair} shows that all \(\alpha\)
coefficient vectors at this twist have the same pairing
with \(b_c(\xi)\). The pairing of \(b_a(\xi)\) with
\(b_c(\xi)\) is thus divisible by \(\alpha\), and has
absolute value at most \(\sqrt{\alpha\alpha_c}<\alpha\).
Thus each individual pairing is zero, so the signed
coordinates are disjoint. For two distinct new
indices, all differences at one are orthogonal to all
differences at the other by \eqref{eq:pair}. The resulting
matrix of pairings of signed coordinates has at most one
nonzero entry per row and column and all its alternating
two-by-two sums vanish. It is zero, as is seen by choosing
a zero entry in the same row as a proposed nonzero entry
and another row zero in both columns. This completes the
induction. The same signed-coordinate description for
\(\alpha=1\) was proved in the preceding step.

We now have \eqref{eq:pair} with no omitted positions, by
the translation proof with \eqref{eq:twistgram} established
at every gcd. Moreover
\(\mathsf T_0^{R/\delta} n_{b'}=n_{b'}\) for
\(\delta=\gcd(R,b')<R\). This shows that \(Y(a,b)\) depends
only on the two residues modulo \(R\) if \(R\nmid a\).
Indeed choose \(v\) so \(b'=b+va\) has
\(v_\ell(b')\le v_\ell(a)\). Then
\[
         Y(a,b)=\mathsf T_0^{v} W \mathsf T_0^{a/b'} n_{b'}.
\]
The same \(v\) works for any lifts. The exponent \(a/b'\)
is unchanged modulo \(R/\delta\), and \(n_{b'}\) is unchanged.
The same formula proves invariance under simultaneous
multiplication by \(\Gamma\). Thus the descriptions at the
representatives extend to all nonzero first residues, with
a permutation of the frequencies.

For the canonical coordinates, take any
\(b\) and translate it by a multiple of \(a\) to ensure
\(v_\ell(b)\le v_\ell(a)\). Such translations leave the canonical
coordinates unchanged. Fourier inversion on \(P\) gives, at
a label \(i\) with \(\tau_i\ne1\),
\[
   R W_{\xi_t,i}=\sum_c \rho_c(t)b_c(i)\quad(t\ne1),
             \qquad w_i=\sum_c b_c(i).
\]
Indeed conjugate the equations \(n_c=W^{-1}v_c\), whose
left sides are real, multiply by \(\rho_c(t)\) and sum over
\(c\). Use \(\mathsf P\mathsf P^*=RI-rJ\) and \((Wx)_i=0\).
In \(W \mathsf T_0^{a/b} n_b\) the change from \(W n_b=v_b\)
on these canonical rows is therefore \(-\rho_b(t)\) at
\(t\ne1\) and \(-1\) at \(t=1\). Indeed
\[
 \sum_{\xi\ne1}(1-\xi^{a/b})\|b_b(\xi)\|^2=R
\]
by \eqref{eq:twistgram}, since \(R\nmid a\).
Here \(b_b\) denotes the column indexed by the orbit of \(b\).
Thus \(Y(a,b)\) on the section is exactly
\((r-1)e_{\xi_1}\). In particular in \eqref{eq:bgram}
we obtain \(w_{\xi_t}=R-kr=1\) for \(t\ne1\), proving
\eqref{eq:onecolumn}.
Every other section sum is invariant
and orthogonal to the initial inputs.

Finally apply Fourier inversion at \(\xi=1\) to \eqref{eq:pair}.
After removing \((r-1)e_{\xi_1}\) from \(z_{a,1}\), the Gram
matrix of the remaining vectors indexed by
\((a,\omega)\), \(\omega\in\mu_{\alpha_a}\), has entries
\[
           1_{a=c}1_{\omega=\omega'}
                +(r-1)1_{\omega=\omega'=1}.
\]
This gives the remaining signed coordinates and the asserted
inner products for \(V_a\). The full frequency set is
\(\mu_R\), since the \(\alpha_a\) candidates at each
\(\xi^{R/\alpha_a}=1\) together exhaust this set and all
are occupied. Orthogonality to other section
sums excludes canonical coordinates from the signed vectors.
It gives the assertion about section sums for \(V_a\).
\end{proof}

\section{The principal block and the signed positions}
\label{sec:principal}

We work under the hypotheses of Theorem~\ref{thm:orb}.
Thus \(P\) is cyclic Sylow in \(G\), \(R=|P|=\ell^e\),
and the normalizer index \(r\ge3\) is odd, with
\(2r\le\ell-1\). Write \(B\) for the principal geometric
\(\ell\)-block or its coordinate space. By
Lemma~\ref{lem:principal} this block is the support of
\(w=R W^{-1}e_0\), with \(w_i/d_i\) a unit at \(\ell\)
there. It contains the labels \(X_t\) for \(t\in P\)
and the whole local subrepresentation they generate.

\subsection{The part generated by the \texorpdfstring{\(\ell\)}{\unichar{8467}}-elements}

Use the following notation for the array of Section~\ref{sec:fusion}.
For \(a\ne0\bmod R\) and \(t\ne1\), put
\(f_{a,t}=z_{a,\lambda(t)}\).
Set \(f_{0,t}=e_{X_t}\), \(V_0=0\).
Then, for every integer pair,
\begin{equation}\label{eq:texp}
        Y(a,b)=r e_0-V_a+
               \sum_{1\ne t\in P}\lambda(t)^b f_{a,t}.
\end{equation}
Indeed for \(R\nmid a\), Theorem~\ref{thm:orb} and the
translation formula in its proof give this expansion with
both indices modulo \(R\). For \(R\mid a\), first use the
axes at \(a=0\). Periodicity in the second variable for
\(R\nmid a\) and the swap formula give periodicity in the
first variable when \(R\nmid b\).
When both indices are multiples of \(R\), the input is \(r x\),
fixed by the local action. This proves \eqref{eq:texp} with
indices modulo \(R\).

For \(\gamma\in\Gamma\), simultaneous multiplication of
the two inputs by \(\gamma\) has no effect, since it preserves
the initial orbit character. Consequently
\(f_{\gamma a,t}=f_{a,t^\gamma}\), and \(V_{\gamma a}=V_a\).
Taking \(t\) over representatives and \(a\) over all residues,
the \(f_{a,t}\) are distinct signed coordinate vectors by
Theorem~\ref{thm:orb}. Denote the set of these coordinates
by \(\mathcal L\). The local subrepresentation \(D_0\)
generated by the \(e_{X_t}\), \(t\ne1\), is exactly
\[
 D_0=\operatorname{span}\{f_{a,t}\}\ \oplus\
                        \operatorname{span}\{V_a\}.
\]
In fact the vectors \(Y(a,b)-r x\) belong to the generated
space by their construction from the axes.
The coefficients at nontrivial frequencies give \(f_{a,t}\).
The constant coefficient is
\(-V_a-r\sum_{[t]}e_{X_t}\), with one \(t\) from each
nonidentity orbit, so \(V_a\) belongs as well. Conversely
the span of all \(Y(a,b)-r x\) is invariant by covariance
and contains the generators by Fourier inversion at \(a=0\).
This proves the equality and shows \(V_a\) is supported on \(B\).

Write \(\sum_{[t]}\) and \(\sum_{[a]}\) for sums over nonidentity
or nonzero representatives. Substituting \eqref{eq:texp} into
\eqref{eq:bgram} gives
\begin{equation}\label{eq:tw}
     w=R e_0+\sum_{[t]}\sum_{b\bmod R} f_{b,t}
                      -\sum_{[a]}V_a .
\end{equation}
Averaging \(W^{-1}Y(a,b)=Y(b,-a)\) over \(b\bmod R\) and
using \eqref{eq:tw} now gives
\begin{equation}\label{eq:twva}
           R W V_a=\sum_{[t]}(r-\rho_a(t))
                         \sum_{b\bmod R} f_{b,t}.
\end{equation}
Here the average first yields the formula for \(W^{-1}V_a\)
with \(-a\) in place of \(a\). Indeed summing over \(b\)
and then over the orbit of \(t\) in \(Y(b,-a)\) gives
\(\rho_{-a}(t)\sum_b f_{b,t}\) by the simultaneous
\(\Gamma\)-invariance. Now \(W^2 V_a=V_{-a}\).
Also, for \(u\ne1\),
\begin{equation}\label{eq:twrow}
             R (W f_{a,t})_{X_u}=\rho_a(u).
\end{equation}
For example, take \(W^{-1}\) on \(v_c-r x\), pair with the
signed coordinate \(f_{a,t}\) and invert the orbit sums.
The resulting equations for \(c\ne0\) are
\[
 \sum_{[u]}(\rho_c(u)-r)\overline{(W f_{a,t})_{X_u}}
      =\begin{cases}
          1_{[a]=[c]} & (a\ne0),\\
          -r & (a=0).
        \end{cases}
\]
These are precisely the pairings given by \eqref{eq:twrow},
using \(\mathsf P^*\mathsf P=R I-rJ\) and the row and
column sums \(-1\). They determine the entries, since
\(\mathsf P-rJ\) acts by \(-R\) on constants and is
invertible on the orthogonal complement.

\subsection{The shape of the columns}

\begin{lemma}\label{lem:shape}
There are an integral vector \(C\), distinct nonunit
positions \(i_a\) for nonzero orbit indices, and
\(\sigma_a=\pm1\) such that
\begin{equation}\label{eq:shape}
       V_a=C+\sigma_a e_{i_a},\qquad
       \sigma_a C(i_a)=b,\qquad k b^2+2b\le r-1
\end{equation}
with \(b\) independent of \(a\). If \(e\ge2\) then \(b=0\).
The local diagonals permute the indicated positions by
the same permutation as the columns, preserving the signs.
For \(e=1\) the signs are all equal. The complementary
diagonals fix each \(V_a\) and each \(f_{a,t}\) individually.
\end{lemma}
\begin{proof}
The local diagonal with parameter \(u\) takes \(Y(a,b')\)
to \(Y(a/u,ub')\) by covariance, so takes \(V_a\)
to \(V_{a/u}\). The complementary diagonals fix the
generators of \(D_0\) and commute with the local action.

By Theorem~\ref{thm:orb}, differences of distinct columns
have squared norm two and hence two signed unit entries.
The differences from a fixed column have mutual inner
product one. Their supports therefore meet in one position
with matching signs. A family of at least four such pairs
has a common point. Indeed after choosing \(\{x,y\}\) and
\(\{x,z\}\), the only possible pair missing \(x\) is
\(\{y,z\}\), which excludes any fourth pair. Subtracting
the common signed entry from the differences gives the
stated form, by assigning the opposite signed entry at
that point to the initial column.

Here \(k\) is even. When \(k=4\), necessarily \(e=1\)
and the cyclic diagonal action is transitive on the four
columns. A triangle cannot occur, since a permutation of
three varying rows cannot induce a four-cycle. When \(k=2\),
again \(e=1\), the two varying rows are exchanged, as
their entries must change under the transposition of the
columns. Thus their entries have the form
\((c,c+\sigma),(c+\sigma,c)\), \(\sigma=\pm1\),
which gives the assertion. For \(k\ge4\) the exceptional
entry in each varying row is unique, giving the claimed
equivariance. The unit row is constant. Comparing norms
gives \(\sigma_a C(i_a)=b\) independent of \(a\), and
\(r=\|C\|^2+2b\ge1+k b^2+2b\). If \(e\ge2\) then
\(k\ge 2(\ell+1)\), hence \(b=0\). Transitivity at
\(e=1\) gives the last sign assertion.
\end{proof}

\begin{theorem}\label{thm:heightzero}
Every label in \(B\) has degree prime to \(\ell\) and
trivial complementary twist. The \(\ell\)-part of the
level is \(R\). In \(B\) every position of nontrivial
local twist is a signed position \(f_{a,t}\).
The only canonical labels in \(B\) are the labels of
the \(\ell\)-elements. In particular every \(V_a\)
vanishes at all nonunit canonical labels.
\end{theorem}
\begin{proof}
The complementary twist commutes with \(W\), proving
the first twist statement. By \eqref{eq:tw}, every
nonzero entry of \(w\) on a nontrivial local twist comes
from a single signed position, and its twist is
\(\lambda(t)^{-a}\). All of \(\mu_R\) occur.
Moreover \(V^{-1}w=R S^{-1}e_0\) has no zero entries.
Since \(V\) preserves the local twists, this proves the
level assertion. On the orthogonal complement of \(D_0\)
in \(B\) the local group acts trivially. Indeed the upper
translations do, and their conjugates generate the group.
Here both \(B\) and \(D_0\) are invariant and the action is
unitary, so the indicated orthogonal complement is invariant.

The signed positions have \(w\)-entries of absolute value one.
The unit entry of \(w\) is \(R-k\). For any other label
in the block we have \(w_i=-\sum_{[a]} V_a(i)\).
On a varying row \(i_a\) this is
\(-\sigma_a(kb+1)\), and on a nonzero constant row of
value \(c\) it is \(-kc\), where \(0<|c|\le\sqrt r\).
For \(e\ge2\), these are all prime to \(\ell\).
For \(e=1\), divisibility of \(d_i\) by \(\ell\)
would imply \(W e_i=e_i\) by Lemma~\ref{lem:local},
contradicting \(w_i\ne0\) for a nonunit. This proves
the degree assertion.

We record an observation which will also yield a congruence.
If \(V_a(i)=c\ne0\) for every \(a\ne0\), then
\begin{equation}\label{eq:fixedvector}
                e_i-c e_0 \text{ is fixed by the local group}.
\end{equation}
Indeed it belongs to \(B\) and is perpendicular to \(D_0\).
In particular local diagonals fix \(i\) individually.

A canonical label in the block has class size prime to
\(\ell\), so has a representative in \(C_G(P)=P\times L\)
for a group \(L\) of order prime to \(\ell\). This splitting
follows from Schur--Zassenhaus and centrality of \(P\).
Fix a generator \(t\) of \(P\). The classes with \(\ell\)-part
conjugate to \(t\) are represented by \(ty\), one \(y\)
per class of \(L\), since \(C_G(t)=C_G(P)\). Their
canonical sum is fixed by \(V\) by Lemma~\ref{lem:local}(1)
for the complementary set. Its pairing with \(w\) is thus
the pairing with \(R S^{-1}e_0\), giving
\[
 \sum_{[y]_L} w_{X_{ty}}
       =\sum_{[y]_L}\frac{R}{|C_G(ty)|}
       =\sum_{[y]_L}\frac{1}{|C_L(y)|}=1 .
\]
As \(w_{X_t}=1\), the sum over all nonidentity \(y\)
vanishes. Any additional canonical section in \(B\)
would supply such a \(y\) with \(X_{ty}\in B\).
Indeed if \(X_{t'y}\in B\) for \(t'\in P\) and \(1\ne y\in L\),
then \(X_{t'y},X_y,X_{ty}\) all belong to the same geometric
block by Lemma~\ref{lem:principal}.

Such a position belongs to no signed \(f_{a,u}\) by
Theorem~\ref{thm:orb}. It moves in a local diagonal
orbit of length at least \(\varphi(R)/r\ge2\) already
on taking \(\ell\)-parts, where \(\varphi\) is Euler's
totient. By \eqref{eq:fixedvector} it is a varying row.
By Lemma~\ref{lem:shape} the orbit of \(i_a\) has length
\(\varphi(R/\alpha_a)/r\). Only primitive indices have
the required length and they form a single orbit. Hence
all nonzero terms of the extra sum have the same value
of \(w\), since the diagonals fix \(w\). They cannot
sum to zero. This proves the assertion.
\end{proof}

\begin{corollary}\label{cor:congr}
On any nonzero constant row \(V_a(i)=c\) one has
\[
     d_i\equiv c\pmod R,\qquad
     \lambda_i(J)\equiv d_J\pmod{R\OO}
             \quad\text{for every simple } J .
\]
If the local twist of \(J\) is nontrivial then
\(\lambda_J(i)=c\).
\end{corollary}
\begin{proof}
On \(e_i-c e_0\) the matrix \(S\) acts as \(V\),
integral at all places over \(\ell\). Multiplication by
\(D\) gives \(d_i\lambda_i(J)\equiv c d_J\bmod R\),
with both sides algebraic integers. Take \(J=0\) and
then use \(\ell\nmid d_i\). For a nontrivial local twist,
\(V(e_i-c e_0)\) is zero in that coordinate. This proves
the equality by symmetry.
\end{proof}

\section{Cyclic centralizers}\label{sec:torus}

Here is a consequence allowing both a nontrivial action of
the normalizer and a complementary cyclic factor of arbitrary
order. We work with the following hypotheses on just one prime
\(\ell\) of \(G\).
\begin{enumerate}
\item \(P\) is cyclic Sylow of order \(R\) and the normalizer
index \(r\) is odd with \(3\le r\le(\ell-1)/2\).
\item For all \(1\ne t\in P\) the centralizer \(C_G(t)\) is
one and the same cyclic group \(T=P\times L\).
\end{enumerate}
There is no regularity hypothesis on the nonidentity elements
of \(L\). Write \(m=|L|\), \(d=D/(Rm)\). As before,
\(W=S_\ell\), \(V=S_{\ell'}\) and \(B\) is the principal \(\ell\)-block.
We take \(s=1\) in Section~\ref{sec:fusion}. The characters
\(\lambda^a\) of \(P\) are extended trivially across \(L\).

\begin{theorem}\label{thm:torus}
Under these hypotheses the following statements hold.
\begin{enumerate}
\item For \(1\ne t\in P\) the \(V\)-block \(J_t\) of \(X_t\)
has \(m^2\) labels, all of degree \(d\), and
\[
           J_t\cap B=\{X_t\},\qquad
           m V e_{X_t}=\sum_{i\in J_t}e_i.
\]
The blocks are disjoint for nonconjugate \(t\).
\item There are \(Rk\) distinct labels \(Z_{a,t}\) in \(B\),
indexed by \(a\bmod R\) and one \(t\) per nonidentity orbit.
They have degree \(d\) and local twist \(\lambda(t)^{-a}\),
with \(Z_{0,t}=X_t\). They include all labels of \(B\)
of nontrivial local twist. For every \(a,t\) one has
\[
             \chi_{Z_{a,t}}=\operatorname{Ind}_T^G\lambda^a .
\]
\item For all nonzero \(a,b\bmod R\), the integral columns
\(V_a\) of Theorem~\ref{thm:orb} satisfy
\begin{equation}\label{eq:torusind}
  F(V_a)=\operatorname{Ind}_T^G(1-\lambda^a),\qquad
  (V_a)_0=1,\qquad \langle V_a,V_b\rangle=r+1_{[a]=[b]} .
\end{equation}
Every such column
gives a signed degree relation with the unit and at most
\(r\) nonunit terms, all of degree prime to \(\ell\).
\end{enumerate}
\end{theorem}

We first allow signs on the labels in part (2), then
determine them using the complementary action. The argument
allows repeated prime factors in both \(R\) and \(m\).

\subsection{The intersections of the two kinds of block}

Theorem~\ref{thm:hall} applies to the complementary prime set
in \(C_G(t)\). It gives \(J_t\) of size \(m^2\), the
disjointness assertion, and integers \(h_i\ge0\) such that
\[
      d_i=d \ell^{h_i}\quad(i\in J_t),\qquad
      m V_{i,X_{ts}}=\epsilon_i\gamma_i(s)\quad(s\in L),
\]
where \(\epsilon_i=\pm1\) and \(\gamma_i\in\Irr L\).
Only the canonical positions have trivial \(\gamma_i\).
In this section \(t\) is fixed, and \(s\) ranges over \(L\).
The only canonical position in \(J_t\cap B\) is \(X_t\),
by Theorem~\ref{thm:heightzero}.

In fact \(h_i<e\) for every \(i\in J_t\), where \(R=\ell^e\).
Otherwise the \(\ell\)-action would fix \(i\), giving
\(S_{i0}=V_{i0}=0\) as \(0\notin J_t\). This already proves
the assertion on degrees when \(R=\ell\). Assume \(R>\ell\) for now.

Split the positions in \(J_t\cap B\) other than \(X_t\)
into two sets according as \(|w_i|>1\) or \(|w_i|=1\).
In the first set \(k\mid w_i\) by Lemma~\ref{lem:shape} and \eqref{eq:tw}. The second set
consists of signed positions from \eqref{eq:texp} and
positions of nonconstant rows across the \(V_a\).
These are fixed individually by all complementary diagonals.
Indeed the diagonals commute with the \(\ell\)-action and fix
the canonical inputs, so they fix every vector \(f_{a,t}\)
and \(V_a\). A nonconstant row across the \(V_a\) occurs
only once by the shape argument.

There are at most two noncanonical positions in \(J_t\)
fixed even by complementary inversion \(V^2\).
Here are the details, allowing arbitrary phases.
In one prime-power factor of Theorem~\ref{thm:hall},
of order \(n\), inversion sends \(Y(a,b)\) to \(Y(-a,-b)\)
in the notation of Corollary~\ref{cor:phase}.
A fixed position thus has \(2a=0\bmod n\). Writing \(2a=c n\),
we have \(Y(-a,-b)=\beta^{-cb}Y(a,-b)\). Therefore its
frequency must satisfy \(\omega=\beta^{-c}\omega^{-1}\).
There is just one fixed position in an odd factor, necessarily
canonical. In an even factor the only possible noncanonical
first index is \(n/2\), with at most two frequencies.
The tensor product gives the claim.

For \(i\in J_t\), decompose the degree identity into
contributions from \(X_t\) and the two sets above,
\[
      \epsilon_i \ell^{h_i}=\epsilon_i m (V^{-1}w)_i
                            =1+k C_i+\delta_i .
\]
Here \(C_i,\delta_i\) are rational integers and
\(|\delta_i|\le2\). Indeed the two parts of \(w\) are fixed
by the complementary diagonals, since \(w\) is and these
permutations preserve \(J_t\). Divide the first part by \(k\),
which leaves integral entries. Applying \(\epsilon_i m V^{-1}\)
to each part and taking coordinate \(i\) gives \(C_i,\delta_i\),
respectively. These are algebraic integers since \(m V^{-1}\)
has root-of-unity entries on this block. Local Galois symmetry
permutes the columns by complementary diagonals, so both
numbers are rational. The second part has at most two
entries of absolute value one. Here the \(\epsilon_i\) are
the signs on the \(X_t\)-column
of \(mV\), so that its own contribution is one.

Since \(2r\le \ell-1\), we have
\(k\ge2(1+\ell+\cdots+\ell^{e-1})\). In particular
\[
           k>\ell^{e-1}+3\ge |\epsilon_i \ell^{h_i}-1-\delta_i|.
\]
Thus \(C_i=0\) for every \(i\), and \(\ell^{h_i}\le3<\ell\).
We have proved \(h_i=0\) in all cases.

It follows that \(m(V^{-1} w)_i=1\) throughout \(J_t\).
Comparing squared norms gives \(\|w|_{J_t}\|^2=1\).
Since \(w_{X_t}=1\), this gives \(w|_{J_t}=e_{X_t}\).
Its support is \(B\cap J_t\). The \(X_t\)-column of \(m V^{-1}\)
is consequently all ones, and so is the corresponding column
of \(mV\) by symmetry and unitarity. This proves part (1)
of Theorem~\ref{thm:torus}.

\subsection{Forgetting the signed columns}

Write \(P_B\) for the coordinate projection onto \(B\).
The compression \(P_B V P_B\) commutes with the \(\ell\)-action
and takes \(e_{X_t}\) to \(e_{X_t}/m\) by part (1).
It acts by \(1/m\) throughout \(D_0\).
For each \(f_{a,t}\), comparison of the unit entries in
\(S f_{a,t}=V W f_{a,t}\) gives
\[
         (S f_{a,t})_0=\frac1m(W f_{a,t})_0
              =\frac1{Rm}
\]
by symmetry and \eqref{eq:tw}. The unit column of \(S\)
is positive, so all these signed coordinates are positive
and the degrees are \(d\). Denote their labels by \(Z_{a,t}\).

At \(X_{us}\) with \(u\ne1\), \(s\in L\), only \(X_u\)
in \(B\) contributes to the \(V\)-row. Equations
\eqref{eq:twrow} and \eqref{eq:twva}, followed by
\eqref{eq:can}, give respectively \(\rho_a(u)\) and
\(r-\rho_a(u)\) as the ordinary character values of
\(Z_{a,t}\) and \(V_a\). The first value is that of
\(\operatorname{Ind}_T^G\lambda^a\). Indeed an element
conjugating \(us\) into \(T\) must normalize \(T\), by
the centralizer hypothesis applied to the \(\ell\)-part.
Since \(P\) is characteristic in \(T=C_G(P)\), we have
\(N_G(T)=N_G(P)\), with quotient \(\Gamma\) by \(T\).
Every \(\ell\)-singular element is conjugate to
one of this form, since the centralizer of its nonidentity
\(\ell\)-part is conjugate to \(T\).

To determine the remaining values, let \(y\) be any
\(\ell'\)-element. Write \(x_y\) for the sum of the canonical
coordinates in its \(\ell\)-section and put \(m_y=|y^G\cap L|\).
Then \(V x_y\) is invariant under the \(\ell\)-local group.
Moreover, for every \(1\ne t\in P\),
\[
                        (V x_y)_{X_t}=m_y/m
\]
by part (1), since \(J_t\) has precisely the canonical
labels \(X_{ts}\), \(s\in L\).
Use the ordinary bilinear pairing denoted by transpose.
For a nonzero residue \(a\) the scalar
\[
              (V x_y)^{\mathsf t}(Y(a,b)-r x)
\]
is independent of \(b\). Indeed this column is a local
translate of \(v_g-r x\) for \(g=\gcd(a,b)\), and the
transpose of every local matrix fixes \(V x_y\), by symmetry
of the generators. The pairing is therefore \(-R m_y/m\),
using \(\sum_{[t]}\rho_g(t)=-1\).
Taking nonconstant frequencies in \eqref{eq:texp} proves
\[
          (V x_y)_{Z_{a,t}}=0\qquad(a\ne0,\ t\ne1).
\]
This also treats the positions with \(\lambda(t)^a=1\),
which cannot be removed by looking at twists alone.

Let \(\mathcal S_y\) be the set of all elements in this
section. By \(S x_y=V x_y\) and \eqref{eq:can},
\[
   \frac1D\sum_{g\in\mathcal S_y}\chi_{Z_{a,t}}(g)
     =\frac{m_y}{m}\,1_{a=0}
     =\frac1{|T|}\sum_{g\in T\cap\mathcal S_y}\lambda^a(g).
\]
Indeed \(T\cap\mathcal S_y=P\times(y^G\cap L)\). The right
side gives the section sum divided by \(D\) for
\(\operatorname{Ind}_T^G\lambda^a\) by Frobenius reciprocity.
The class of \(y\) is the unique regular class for \(\ell\)
in this section. The \(\ell\)-singular
values already agree, so this recovers the value at \(y\)
and proves part (2).

For part (3) notice that
\[
             V_{X_y,Z_{a,t}}=0\qquad\text{for all }a,t .
\]
For \(a=0\) this follows from part (1). Otherwise use the
last vanishing for \(V x_y\) and the fact that every other
canonical position in \(x_y\) is \(\ell\)-singular, whose
\(V\)-row on \(B\) meets only its canonical \(\ell\)-part.
Consequently \eqref{eq:twva} shows that \((S V_a)_{X_y}=0\).
Since \(\operatorname{Ind}_T^G(1-\lambda^a)\) vanishes on
\(\ell'\)-elements, this proves \eqref{eq:torusind}.

Finally each \(V_a\) belongs to the principal block and
has squared norm \(r+1\) including the unit term.
The asserted degree relations now follow from
Theorem~\ref{thm:heightzero}. This completes the proof
of Theorem~\ref{thm:torus}.

\section{Inversion and dimension two}
\label{sec:inversion}

Here we prove the main theorem in dimension two.
The local argument uses a cyclic centralizer of index
two in the normalizer.

\begin{theorem}\label{thm:inversion}
Let \(G\) be as in the main theorem. Suppose that
for some prime \(\ell\) a Sylow subgroup \(P\) is cyclic, of
order \(R=\ell^e>1\), and
\begin{enumerate}
\item \(C_G(t)\) is the same cyclic group \(T\) for every
\(t\in P\setminus\{1\}\).
\item \([N_G(P):T]=2\).
\end{enumerate}
If a complex fusion category \(\mathcal C\) has the ordinary
based character ring of \(G\), then
\(\mathcal C\simeq_\otimes\Rep_{\CC}G\).
\end{theorem}

Write \(T=P\times L\), \(m=|L|\), \(d=[G:T]\).
The prime \(\ell\) is odd and the action on \(P\) is by inversion.
We use the array in Section~\ref{sec:fusion} at \(s=1\) and
\(r=2\). In particular \(k=(R-1)/2\), \(x=\sum_{[t]\subset P}
e_{X_t}\), and the label \(X_1\) has index \(0\), the tensor unit.
Suppose the center is simple. It is non-pointed since its
canonical labels include a degree greater than one. By
Lemma~\ref{lem:strict} and its proof, no nonunit label has
prime-power degree or degree one.

\subsection{The coefficient at one uses the entire excess}

First,
\begin{equation}\label{eq:cd}
                       d\ge Rm,\qquad d\ge8 .
\end{equation}
For the first bound put \(f(H)=|H||C_G(H)|\). We have
\(f(H)f(K)\le f(\langle H,K\rangle)f(H\cap K)\).
Indeed use \(HK\subset\langle H,K\rangle\),
\(C_G(H)C_G(K)\subset C_G(H\cap K)\), and the intersection
formula for centralizers. Thus the subgroup generated by
all maximizers is itself a maximizer. It is characteristic,
so simplicity gives \(\max f=|G|\) (also if the generated
subgroup is trivial). Apply this to \(T\). For the second
inequality the number of Sylow subgroups is \(d/2>1\)
and is one modulo \(\ell\).

For \(t\ne1\) in \(P\), denote by \(J_t\) the complementary
\(V\)-block at \(X_t\). Theorem~\ref{thm:hall} applies with
the complementary prime set in \(C_G(t)=T\).
Its canonical coordinates are precisely \(X_{ts}\),
\(s\in L\), with the \(X_t\)-row equal to \(1/m\) there.
The blocks for distinct \(\ell\)-classes are disjoint. In
particular
\[
        (Sx)_{X_t}=(Vx)_{X_t}=1/m\qquad(1\ne t\in P).
\]
Here \(W x=x\), and \(Vx\) is fixed by the local group at \(\ell\).

For any integer \(a\) with \(R\nmid a\) put
\[
                        V_a=2e_0-z_{a,1},
\]
where \(z_{a,1}\) is the constant Fourier coefficient of
\(Y(a,b)\) in \(b\). Then
\begin{equation}\label{eq:vinv}
               (Sx)^{\mathsf t}V_a=1/m,\qquad
                          d\mid\deg V_a .
\end{equation}
Indeed pairing \(Sx\) with \(Y(a,b)\) gives its pairing
with \(v_{\gcd(a,b)}\), by invariance under the symmetric
generators of the local group. The orbit sum over nonidentity
representatives equals \(-1\) for that index. Taking the
constant coefficient gives the first identity. Multiplying
it by \(D=Rm d\) gives
\[
            \deg V_a+d\sum_{[t]\ne[1]}\chi_{V_a}(t)=Rd.
\]
The sum is a rational algebraic integer by power conjugacy,
proving the second assertion.

By Proposition~\ref{prop:excess}, \(\|z_{a,1}\|^2\le3\),
and its sum on the original section is one. If it were
supported there, \(\deg V_a\) would be congruent modulo
\(d\) to one of \(1,2,3\), which is impossible. Its part
on this section is therefore a single positive coordinate.
If it had only one other entry, say \(\delta=\pm1\) at
\(i\), then
\[
                \delta d_i\equiv b\pmod d,\qquad b=1
                                    \ \text{or}\ 2 .
\]
This label has \(R\nmid d_i\), since otherwise the local
group would fix it and all translates of the axis would
vanish there. Since \(d_i\mid D=Rmd\), we have
\(d_i/(d_i,d)\mid Rm\). Its \(\ell\)-part is smaller than
\(R\), so \(d_i/(d_i,d)\mid Rm/\ell\).
Now \((d_i,d)\mid b\) gives
\(d_i\le bRm/\ell\le 2d/3<d-2\) since \(d\ge8\).
The signed congruence forces \(d_i=b\), excluded above.

Thus \(z_{a,1}\) has squared norm three, with one positive
entry on the section and two further signed entries. This
uses all the excess in Proposition~\ref{prop:excess}.
The other frequencies number precisely \(R-1\) and have
signed coordinate vectors. Each has sum zero on the original
section by invariance of \(x\), hence is supported outside it.
In particular the restriction of \(Y(a,b)\) to this section
is a single positive coordinate independent of \(b\). It
depends only on \(a\bmod R\) by taking \(b=0\).

\subsection{The primitive indices and descent}

For \(\ell\nmid a\) each frequency in \(Y(a,b)\) is determined
by its twist. Consider
\[
   \sum_\xi \xi^l\|n_a(\xi)\|^2
       = n_a^* \mathsf T_\ell^l n_a
       = v_a^* Y(al,a)
\]
by \eqref{eq:arrayswap}, where as before the argument
\(\xi\) means projection to that twist. When \(R\nmid l\)
the last expression depends only on \(l\bmod R\), by the
preceding paragraph. Fourier inversion shows that the weights
on the left are constant on each coset of \(\mu_R\) other
than \(\mu_R\) itself. Indeed average the function in \(l\)
over translations by multiples of \(R\) in a common period
divisible by \(R\). The difference is supported on multiples
of \(R\), so its Fourier coefficients are constant on
cosets, and on the other cosets they are the original ones.

An occupied other coset would cost at least \(R\) units of
squared norm in addition to the three already at \(\xi=1\).
The total is \(R+2\). Thus the \(R-1\) nontrivial twists
are exactly \(\mu_R\setminus\{1\}\), each with weight one.
The displayed sum equals two for \(R\nmid l\). At \(a=1\)
the only entry of \(v_1\) equal to two is at the unit, by
faithfulness. It follows that the single canonical entry on
the original section is at the unit for every nonzero index.

For distinct primitive orbits \(a,c\) the same pairing gives
\(n_c^*\mathsf T_\ell^l n_a=v_c^*Y(al,a)=2\) for
\(R\nmid l\), and also for \(R\mid l\) by the now established
twist support and \eqref{eq:ngram}. Fourier inversion and the
single signed coordinate at each nontrivial twist prove
disjointness between primitive orbits.
This gives \eqref{eq:twistgram} for the primitive indices.

We detail how to apply the descent of Theorem~\ref{thm:orb}
here, including \(\ell=3\). The proof of \eqref{eq:pair} up
to and including Fourier inversion in \(l-j\) uses only
the induction hypothesis on smaller gcds, the Gram matrix,
and the choice of a residue avoiding at most two forbidden
ones. Hence it applies for every odd \(\ell\). At a new
\(\alpha=\gcd(a,R)>1\) and \(\xi\ne1\), all the allowed
Fourier coefficient vectors are zero or signed coordinates,
as proved above. If \(\xi^{R/\alpha}\ne1\), these vectors
are all equal by the vanishing at \(0<b<\alpha\) in
\eqref{eq:pair}. If \(\xi^{R/\alpha}=1\), their pairwise
squared distances are two by the same formula, so all
\(\alpha\) are nonzero and disjoint. At \(\xi=1\) the same
distance calculation applies to any two of the nonconstant
frequencies. Indeed the term from \(b=0\) cancels, and the constant
Gram term \(r(r-1)\) cancels because both frequencies are
nontrivial and hence both sums over \(1\le b<\alpha\)
are \(-1\). Two vectors that are zero or signed coordinates
can have squared distance two only if both are nonzero with
different supports. This gives \(\alpha-1\) further signed coordinates
when \(\alpha\ge3\). In total this accounts for
\((R/\alpha-1)\alpha+\alpha-1=R-1\) nonconstant frequencies,
so all the disallowed twists have zero vectors.
The mixed-pairing argument following \eqref{eq:pair} applies
without change. The earlier support has size less than
\(\alpha\), and the matrix of pairings at two new indices
has zero alternating sums and at most one nonzero entry
in any row or column, forcing zero since \(\alpha\ge3\).
This proves \eqref{eq:twistgram} at every gcd.

Consequently \eqref{eq:pair} holds with no omissions, and its
final Fourier inversion at \(\xi=1\) gives
\[
     V_a(0)=1,\qquad
     \langle V_a,V_c\rangle=2+1_{a\Gamma=c\Gamma}.
\]
These columns are disjoint from all the signed positions at
nonconstant frequencies. We also have \(w_{X_t}=1\) for
\(1\ne t\in P\) by \eqref{eq:bgram}. Each \(V_a\) lies in
the principal block since the original section does and
the local group preserves that block.

\subsection{A relation on three simple objects}

Take \(a=R/\ell\). We evaluate \(S V_a\) at just two positions.
Use the signed coordinates \(f_{b,t}\) of \eqref{eq:texp}
in Section~\ref{sec:principal}. The proofs of \eqref{eq:texp} and
\eqref{eq:twva} use only the conclusions just proved about
the array, so they apply here too. Thus
\[
         R W V_a=\sum_{[t]\ne[1]}(2-\rho_a(t))
                                 \sum_{b\bmod R} f_{b,t}.
\]
Only generators \(t\) contribute. Among the \(f_{b,t}\)
for such a \(t\) only \(f_{0,t}=e_{X_t}\) has trivial
local twist. Since \(V\) preserves this twist and \(0\notin
J_t\), we have \((S V_a)_0=0\), that is, \(\deg V_a=0\).

We need a second position of \(V_a\) outside all the generator
blocks \(J_t\). If \(R=\ell\), in each \(J_t\) the degrees are
\(d \ell^{h_i}\) by Theorem~\ref{thm:hall}. A positive exponent
would mean \(W e_i=e_i\), contradicting \(S_{i0}=V_{i0}=0\)
since \(0\notin J_t\). Thus all the degrees there are \(d\).
The restriction of \(V^{-1}w=R S^{-1}e_0\) to the \(m^2\)
positions of \(J_t\) has all entries \(1/m\). Since
\(w_{X_t}=1\), comparison of norms proves that this is
the only position of the principal block there, by
Lemma~\ref{lem:principal}. This treats also \(k=1\).

Off the unit the columns \(V_c\) have two signed positions
apiece and mutual inner product one. Thus their two-element
supports meet pairwise in one position, with signs agreeing
there. For \(k\ge2\) they have one common position. Indeed
the only alternative is a triangle for \(k=3\). In that
case \(R=\ell\), so \(\deg V_c=0\) for every \(c\ne0\) by the
generator argument. The two signs on each edge would then
be opposite, impossible on a triangle with consistent signs
at the vertices. All local diagonals fix the common position,
since at \(\ell\) they permute the columns by covariance of
the array and taking the constant coefficient, and away from
\(\ell\) they fix the columns individually. If \(R>\ell\), then
\(k\ge4\) and the generator blocks move in an orbit of
length \(\varphi(R)/2>1\). Indeed local diagonals commute
with \(V\) and act transitively on the generator classes,
and the corresponding blocks are disjoint. Thus the
common position belongs to none of them. When \(k=1\),
either nonunit position
is fixed by all diagonals, as the two signs are opposite.

Choose \(X\) to be this fixed nonunit position outside all
generator blocks. We may write
\[
                 V_a=e_0+\delta e_X-\delta e_Y,\qquad
                 d_Y=d_X+\delta,\qquad \delta\in\{1,-1\},
\]
since the degree is zero and both nonunit degrees exceed one.
We have \((S V_a)_X=0\) by the same generator argument.
Consequently by symmetry of \(S\)
\[
        d_X+\delta d_X\lambda_X(X)-\delta d_Y\lambda_Y(X)=0,
       \qquad
        \delta d_X\big(\lambda_X(X)-\lambda_Y(X)\big)
                        =\lambda_Y(X)-d_X .
\]
The first eigenvalue \(\lambda_X(X)\) is rational by Galois
symmetry and the fixed position. So is \(\lambda_Y(X)\) by
the first equation. Their difference is an integer divisible
by \(\ell\), since both positions belong to the principal block.
The second equation and \(|\lambda_Y(X)|\le d_X\) bound its
absolute value by two. As \(\ell\) is odd, the difference is
zero and \(\lambda_X(X)=d_X\).

This contradicts Lemma~\ref{lem:strict}. Proposition~\ref{prop:braidend}
now proves Theorem~\ref{thm:inversion}.

\begin{corollary}\label{cor:Aone}
The main theorem holds for \(G=A_1(q)\).
\end{corollary}
\begin{proof}
Here \(q\ge4\). There is an odd prime \(\ell\) dividing
\(q-1\) or \(q+1\). Indeed in odd characteristic the two
even numbers could both be powers of two only for \(q=3\).
An odd prime divides only one of them. The corresponding
torus in \(\SL_2(q)\) is either the determinant-one diagonal
group or the norm-one group of \(\mathbb F_{q^2}\) acting
on the two-dimensional space. Its image \(T\) is cyclic
of order \((q\mp1)/(2,q-1)\) with the appropriate sign,
so contains a Sylow \(\ell\)-subgroup \(P\) by the order
formula \(D=q(q^2-1)/(2,q-1)\).

Each nonidentity element of \(P\) lifts uniquely to an
element of \(\ell\)-power order in this torus. Projective
commutation with it implies actual commutation with this
lift, since multiplying by a nonidentity central scalar
changes its order. The two eigenvalues are distinct,
giving centralizer \(T\) in the quotient. A normalizer
can only preserve or exchange the two eigenlines. Exchange
is realized by a determinant-one antidiagonal matrix in the
split case, and by the field involution corrected by a
multiplication with prescribed norm in the other case.
It acts by inversion. Apply Theorem~\ref{thm:inversion}.
\end{proof}

\section{Divisibility and the first nonzero digit}
\label{sec:digits}

Return to the hypotheses of Theorem~\ref{thm:heightzero},
and assume that all \(1\ne t\in P\) have the same centralizer
\(T\). It need not be abelian. Write
\[
       P=\langle g\rangle,\quad R=\ell^e,\quad
       \zeta=\lambda(g),\quad M=D/R,\quad
       d=[G:T],\quad m=|T|/R .
\]
In particular \(M=m d\) and \((R,d)=1\).
We write \(\deg z=\sum_i z_i d_i\) for a signed dimension
and \(\chi_z=\sum_i z_i\chi_i\) for a forgetful image.

\begin{proposition}\label{thm:sylowLeviwhole}
For \(Z=V_a\) or \(Z=f_{a,t}\) and every test \(H\)
in the fusion ring of \(\mathcal Z\) with algebraic integer
coefficients,
\begin{equation}\label{eq:sylowLeviwhole}
      d\ \Bigm|\ \sum_i Z_i d_i\lambda_i(H)
                      \qquad\text{in }\OO .
\end{equation}
In particular \(d\mid\deg Z\).
\end{proposition}
\begin{proof}
By symmetry it suffices that \(D S Z\) be divisible by
\(d\) at every place over a prime dividing \(d\).
This is true of \(Z=e_{X_t}\), \(1\ne t\in P\), since
its \(i\)-th transformed entry is \(d\lambda_{X_t}(i)\).
It remains true under every local modular operation at
\(\ell\). Indeed \(S=WV\) normalizes the local image,
and that image is generated by \(W,\mathsf T_\ell\),
which are integral at these places by Lemma~\ref{lem:local}.
The vectors \(Y(a,b)-r x\) are local translates of
combinations of the \(e_{X_t}\), \(t\ne1\), with cyclotomic
integer coefficients, by \eqref{eq:arrayaxes} and
\eqref{eq:arrayaction}. The Fourier inversions in
\eqref{eq:texp} use only the denominator \(R\), a unit
at every such place. At frequency one also use
\(r e_0-r x=-r\sum_{[t]}e_{X_t}\).
This proves the proposition.
\end{proof}

\subsection{A partition at each nontrivial twist}

Set \(u_\beta=g^{\ell^{e-\beta-1}}\) for \(0\le\beta<e\).
We call a label active if its local twist is nontrivial.

On the active part of the principal block we have the signed
coordinate vectors \(f_J=f_{c,g^v}\) of \eqref{eq:texp}.
They are indexed by pairs \(J=(c,v)\) modulo
\((c,v)\mapsto(\gamma c,\gamma^{-1}v)\), \(\gamma\in\Gamma\),
with \(cv\ne0\bmod R\). In particular \(c,v\ne0\). The
local twist there is \(\zeta^{-cv}\). A \emph{preserved} set is one whose coordinate
projection commutes with the Weyl matrices at all primes
other than \(\ell\).

\begin{theorem}\label{thm:digits}
Fix a nontrivial local twist \(\xi=\zeta^{-\kappa}\).
There is a preserved partition of its labels into sets
\(U_{\beta,x}\), with
\[
     0\le\beta\le v_\ell(\kappa),\qquad
     x\in\mathbb F_\ell^\times/\Gamma .
\]
The principal positions in this set are exactly the pairs
satisfying
\[
      cv=\kappa,\qquad v_\ell(c)=\beta,\qquad
                         (c/\ell^\beta)\bmod \ell\in x .
\]
There are \(R/\ell\) such positions. For \(i\in U_{\beta,x}\),
\(s_i=d_i/d\) is a positive integer and
\[
 \lambda_i(X_{u_\beta})=\sum_{a\in x}\zeta_\ell^a,\qquad
 \sum_{i\in U_{\beta,x}}s_i^2=\frac{R}{\ell}\,m^2,
 \qquad \zeta_\ell=\zeta^{R/\ell}.
\]
In particular obtaining the first nonzero digit requires
neither a bound on \(m\) nor knowledge of the nonprincipal
blocks.
\end{theorem}

\begin{proof}
For \(i,J\) at the specified twist define
\[
 z_{iJ}=\frac M{d_i}(V f_J)_i,\qquad
 \mu_i=d_i^2/M^2,\qquad \mathcal P_a(v)=\sum_{\gamma\in\Gamma}
                                                  \zeta^{a\gamma v}.
\]
Then \(z_{iJ}\in\ZZ[1/\ell]\). Indeed \(V f_J\) is rational
because the complementary diagonals fix \(f_J\) and Galois
acts on \(V\) by these column permutations. Also
\begin{equation}\label{eq:digitres}
  z_{iJ}=\frac1R\sum_j(W^{-1}f_J)_j\lambda_i(j)
\end{equation}
by \(V=SW^{-1}\), and \(W^{-1}\) is integral away from \(\ell\).
Since \(W^2e_0=e_0\), one has \(Vw=R S e_0\).
This and \eqref{eq:tw} give
\begin{equation}\label{eq:dgmom}
 \sum_J z_{iJ}=1,\qquad
 \sum_i\mu_i z_{iJ}z_{iJ'}=1_{J=J'},\qquad
 \sum_i\mu_i z_{iJ}=1 .
\end{equation}
Indeed \(w\) on this twist is the sum of the signed positions.
Use unitarity for the second identity and sum it for the third.
With \(J=(c_J,v_J)\), the signed formulas
\eqref{eq:twrow} and \eqref{eq:twva} give
\begin{equation}\label{eq:dgtest}
 \lambda_i(X_{g^a})=\sum_J z_{iJ} \mathcal P_a(c_J),\qquad
 r-\lambda_i(V_a)=\sum_J z_{iJ} \mathcal P_a(v_J)
                  \quad(a\ne0\bmod R).
\end{equation}
Indeed \((W e_{X_{g^a}})^{\mathsf t} f_J=\mathcal P_a(c_J)/R\).
Also \((W V_a)^{\mathsf t} f_J=(r-\mathcal P_a(v_J))/R\).
Both transformed columns lie in the principal block.
Use the signed basis at this twist and apply \(V\). If
we extend the first right hand side to \(a=0\) we assign
the orbit sum \(r\) there, distinct from \(\lambda_i(X_1)=1\).

We record how to recognize the positions in a partition
without knowing the compression of \(V\) to the principal
block. Suppose a group \(\mathcal J\) of the columns has
\(\sum_{J\in\mathcal J}z_{iJ}=1_{\mathcal U}(i)\) with
\(\mathcal U\) preserved. Then
\[
       V\sum_{J\in\mathcal J} f_J
             =\sum_{i\in\mathcal U}(d_i/M)e_i .
\]
Apply \(V^{-1}\). All positions of \(\mathcal J\) belong
to \(\mathcal U\). For a partition of all columns the
corresponding sets thus have exactly the required principal
positions. Moreover the individual columns of \(V\) do
not cross the partition.

Start at \(\beta=0\), and suppose the valuations below
\(\beta\) have already been separated and removed.
On the remaining preserved set only columns with
\(\ell^\beta\mid c_J\) can contribute. Put \(n=R/\ell^\beta\)
and use \(\eta=\zeta^{\ell^\beta}\). The sums
\[
                H_i(a)=\sum_J z_{iJ}
                 \sum_{\gamma\in\Gamma}
                            \eta^{a\gamma(c_J/\ell^\beta)}
\]
are now on \(\ZZ/n\), with only remaining columns in the sum.
They are integral at all places by \eqref{eq:dgtest}
and \(H_i(0)=r\). Each nonzero \(c_J/\ell^\beta\) modulo
\(n\) gives a nontrivial additive character, so
\(\sum_{a\ne0\bmod n\,/\,\Gamma} H_i(a)=-1\).
For each \(\ell^j\mid n\), \(j>1\), the contribution from
the indices of additive order \(\ell^j\) is a rational
integer divisible by \(\ell\). Indeed it is the cyclotomic
trace of an algebraic integer in the \(\ell^j\)-th cyclotomic
field divided by \(r\), and is itself integral. Now use
\(\ell\nmid r\) and the traces of powers of a primitive root.

Let \(l_{ix}\) be the sum of the \(z_{iJ}\) at valuation
exactly \(\beta\) and first digit in \(x\), and let
\(L_i=\sum_x l_{ix}\). By summing the contributions from
indices of order \(\ell\) we obtain
\[
   -\sum_{b\in\mathbb F_\ell^\times/\Gamma} H_i(b n/\ell)
                  =\ell L_i-(\ell-1)\equiv 1\pmod \ell .
\]
Here the congruence holds in the rational integers by the
preceding trace argument. It proves \(L_i\in\ZZ\).
The integral basis of nonconstant powers of \(\zeta_\ell\)
in the formula for \(H_i(n/\ell)\) then gives
\(l_{ix}\in\ZZ\) for every \(x\). In detail, the coefficient
at any power indexed by \(x\) is \(l_{ix}-r(1-L_i)\).

Extend by zero on the removed sets. Indeed by the
inductive matching of positions the current columns have
\(z_{iJ}=0\) there, so their moments are unchanged.
The two column moments in \eqref{eq:dgmom} imply
\(\sum_i\mu_i l_{ix}(l_{ix}-1)=0\), so these integers are
zero or one. The mixed moment for distinct \(x\)'s is zero.
The supports are preserved. Indeed at any other prime
\(\nu\), formula \eqref{eq:digitres} expresses the
zero-one functions as combinations of \(\lambda_i(j)\)
with coefficients integral at \(\nu\). Hence their values
at any two remaining labels in the same geometric
\(\nu\)-block are congruent at a place over \(\nu\), and
therefore equal. The projections onto the intersections
of the remaining set with these blocks commute with
\(S_\nu\) by induction and Lemma~\ref{lem:principal}.
The original
twist set is preserved since all the other primes commute
with \(\mathsf T_\ell\). The complementary set for the higher valuations
also has row sum one on its own group of columns.
The observation about \(V^{-1}\) now proves the inductive
claim, including the matching of positions.

Normalize each \(c\) by fixing a representative of \(x\).
There are \(\ell^{e-\beta-1}\) choices, with \(\ell^\beta\)
solutions for \(v\) each. None gives \(v=0\).
This proves the count, and \eqref{eq:dgtest} gives the
value at \(u_\beta\). By \eqref{eq:can},
\[
        \chi_i(u_\beta)=(d_i/d)\sum_{a\in x}\zeta_\ell^a .
\]
The cyclotomic integral basis proves \(d\mid d_i\).
Finally sum the first moments of the columns in this set
to obtain the degree-square formula.
\end{proof}

\subsection{A difference with restricted spectrum}

Use the periodic array
\[
          F_{x,y}=
          \begin{cases}
           f_{x,g^y}&y\ne0\bmod R,\\
           r e_0-V_x&y=0\bmod R .
          \end{cases}
\]
The notation \(F_{x,y}\) is local to this calculation.
From \(Y(x,l)=\sum_y\zeta^{ly}F_{x,y}\) and
\(W Y(x,l)=Y(-l,x)\), taking Fourier coefficients gives
\begin{equation}\label{eq:AF}
        R W F_{a,v}=\sum_{x,y\bmod R}\zeta^{ay+vx}F_{x,y}.
\end{equation}

\begin{proposition}\label{thm:layerdifference}
Take \(a\ne0\bmod R\), put \(\beta=v_\ell(a)\), and
let \(t=g^v\) have order \(\ell^h\) with
\(1\le h\le\beta+1\). Then
\[
        E_{a,t}=f_{a,t}-e_{X_t}+V_a
\]
has \(\lambda_i(E_{a,t})=0\) if the local twist of \(i\)
has order at most \(\ell^{\beta+1-h}\). In particular,
\begin{equation}\label{eq:layerforget}
          \chi_{f_{a,t}}=\chi_{X_t}-\chi_{V_a}.
\end{equation}
There are nonzero signed integers \(A_\beta\) satisfying
\begin{equation}\label{eq:layerdeg}
       \deg f_{a,t}=d A_\beta,\qquad
       \deg V_a=d(1-A_\beta),\qquad
                       A_\beta\equiv1\pmod\ell .
\end{equation}
If \(a\) has additive order \(\ell\) and \(t\) has
order \(\ell\), then
\begin{equation}\label{eq:sylowLeviRh}
    |\lambda_i(E_{a,t})|\le4r,\qquad
    \lambda_i(E_{a,t})\ne0\ \Longrightarrow\
                    \ord((\theta_i)_\ell)=R,\quad d\mid d_i .
\end{equation}
\end{proposition}
\begin{proof}
Apply \eqref{eq:AF} to the rectangular difference
\(F_{a,v}-F_{0,v}-F_{a,0}+F_{0,0}\), obtaining
\[
 R(S E_{a,t})_i
       =\sum_{x,y\bmod R} (V F_{x,y})_i
                    (\zeta^{a y}-1)(\zeta^{v x}-1).
\]
A term requires \(v_\ell(y)\le e-\beta-1\) and
\(v_\ell(x)\le h-1\). Thus its local twist
\(\zeta^{-xy}\) has order at least
\(\ell^{\beta+2-h}\), and \(V\) preserves the twist.
Every canonical label is inactive, proving
\eqref{eq:layerforget} by \eqref{eq:can}.

The local diagonals preserve degree and are transitive
on the indices \(a\) at a fixed valuation. By the first
proposition in this section \(d\) divides \(\deg V_a\).
To see the congruence needed here, put \(b=M V e_0\),
integral by Lemma~\ref{lem:local}. We have
\[
 \deg V_a=b^{\mathsf t} R W V_a
    =\sum_{[u]}(r-\rho_a(u))
                 b^{\mathsf t}\sum_{c\bmod R} f_{c,u}
\]
by \eqref{eq:twva}. At a place over \(\ell\) each
\(r-\rho_a(u)\) reduces to zero. The degree is a rational
integer, so \(\ell\mid\deg V_a\). Since \(\ell\nmid d\),
\eqref{eq:layerforget} gives \eqref{eq:layerdeg}.
The dimension of a signed position is nonzero.

In the last assertion both \(x,y\) in a contributing term
are units. At a full-order local twist, combine the terms
in each orbit into a single signed position \(J\), obtaining
\[
 \lambda_i(E_{a,t})=\sum_J z_{iJ}
       \sum_{\gamma\in\Gamma}
        (\zeta^{a v_J\gamma}-1)(\zeta^{v c_J/\gamma}-1).
\]
For a fixed \(i\) the inner sum is constant on the contributing
\(J\)'s. Indeed \(c_J\bmod\ell\) is prescribed up to \(\Gamma\)
by Theorem~\ref{thm:digits}, \(c_Jv_J\) is fixed by the
twist, and only those residues matter. The row sum in
\eqref{eq:dgmom} is one. The bound follows, as does
\(d\mid d_i\) by Theorem~\ref{thm:digits}.
\end{proof}

\section{Combining primes with the same centralizer}
\label{sec:sylowLevi}

In the rest of the proof \(G\) is nonabelian simple.
We reserve \(p\) for a prime dividing \(D\), later the
characteristic of the finite field. Take a nonempty set
\(\pi\) of prime divisors of \(D\) other than \(p\).
Assume we have cyclic Sylow subgroups \(P_\ell\)
of orders \(R_\ell>1\), and a common
subgroup \(T\), such that
\begin{equation}\label{eq:sylowLeviT}
  C_G(t)=T\quad(1\ne t\in P_\ell),\qquad
        [N_G(P_\ell):T]=s\ge3\quad\text{with \(s\) odd}
                          \qquad(\ell\in\pi).
\end{equation}
Here \(s\) denotes the previous normalizer index \(r\).
In particular \(\ell\ge2s+1\). We write
\[
 R=\prod_{\ell\in\pi}R_\ell,\qquad
 d=[G:T],\qquad Q_0=d_p>1,\qquad B=d/Q_0 .
\]
The inequality \(Q_0>1\) is a hypothesis. Each \(P_\ell\)
is central in \(T\), so \(T=P_\ell\times K_\ell\)
with \(K_\ell\) of order prime to \(\ell\).
Write \(\xi_\ell\) for a faithful linear character of \(P_\ell\)
inflated across \(K_\ell\), and \(\Gamma_\ell\) for the
normalizer action. At \(\ell\) take \(\lambda=\xi_\ell|_{P_\ell}\)
in the preceding constructions. For the combined list \(V_\alpha=V^\ell_a\)
use indices \(\alpha=(\ell,a)\), one \(a\) per nonzero
orbit modulo \(R_\ell\). At each prime the number of columns
is \(k_\ell=(R_\ell-1)/s\ge2\). A constant row is one
with a common nonzero value \(c_i\) across this list.
A varying row has at least two different entries.

\subsection{The Gram matrix}

\begin{proposition}\label{prop:sylowLeviGram}
The columns satisfy
\[
            \langle V_\alpha,V_\delta\rangle
                         =s+1_{\alpha=\delta}.
\]
For a constant row and every simple \(J\) one has
\begin{equation}\label{eq:sylowLevicong}
      d_i\equiv c_i\pmod R,\qquad
           \lambda_i(J)\equiv d_J\pmod{R\OO}.
\end{equation}
\end{proposition}
\begin{proof}
The congruences follow prime by prime from
Corollary~\ref{cor:congr}. The one-prime Gram matrix is
given by Theorem~\ref{thm:orb}. For \(\ell\ne\nu\) let
\(E_\ell\) be the principal geometric block at \(\ell\)
or its coordinate projection. We claim
\begin{equation}\label{eq:bridgecompression}
 E_\ell S_\nu e_{X_t}=R_\nu^{-1}e_{X_t}
                          \qquad (1\ne t\in P_\ell).
\end{equation}
Apply Theorem~\ref{thm:cyclic} at \(\nu\) to the
centralizer \(T\) of \(t\), where \(P_\nu\) is central.
Of the canonical labels \(X_{tu}\), \(u\in P_\nu\),
only \(X_t\) belongs to \(E_\ell\), by
Theorem~\ref{thm:heightzero}. A noncanonical position
in this \(\nu\)-block has orbit of size at least
\(\nu-1\) under the \(\nu\)-diagonals. Indeed the index
of its nontrivial character of \(P_\nu\) is multiplied
by units, as follows from the axes in \eqref{eq:arrayaxes}
or the column formula of Theorem~\ref{thm:cyclic}.
The \(\nu\)-diagonals preserve \(E_\ell\), since they
fix \(w\) at \(\ell\). In \(E_\ell\) all signed positions
and all varying positions at \(\ell\) are individually fixed
by these diagonals, by Lemma~\ref{lem:shape} and the
distinctness of the varying rows.
The other nonunit positions are nonzero constant rows
at \(\ell\), by \eqref{eq:tw}. There are at most \(s\)
of them and \(\nu-1>s\). This proves the claim.
Since both operators commute with the \(\ell\)-action,
the same formula holds on \(V^\ell_a\) by generation of
\(D_0\) in Section~\ref{sec:principal}.

Now \(V^\ell_a\) misses all the signed positions
\(f^\nu_{b,u}\) for \(u\ne1\). For \(b=0\) use
Theorem~\ref{thm:heightzero}. Otherwise the \(\nu\)-diagonals
with parameter \(v\) send
\(f^\nu_{b,u}\) to \(f^\nu_{b/v,u^{1/v}}\)
by \eqref{eq:texp} and covariance. The identification
of pairs is \((b,u)\sim(\gamma b,u^{1/\gamma})\).
Thus a stabilizing unit reduces modulo \(\nu\) both to
\(\gamma\) and to \(\gamma^{-1}\) for some
\(\gamma\in\Gamma_\nu\). Since \(s\) is odd the unit
reduces to one. An orbit of size at least \(\nu-1>s\)
cannot occur in the support of the invariant column
\(V^\ell_a\) of squared norm \(s\) off the unit.
Taking the unit entry of \eqref{eq:bridgecompression}
on \(V^\ell_a\) and using \eqref{eq:tw} at \(\nu\)
therefore gives
\[
          \sum_{[c]}\langle V^\ell_a,V^\nu_c\rangle
                           =R_\nu-1=s k_\nu .
\]
For \(R_\nu=\nu\), transitivity on the columns gives
the result. Otherwise \(k_\nu\ge2(\nu+1)\) and the
columns at \(\nu\) have the form \(C+\sigma_c e_{i_c}\)
with \(C\) disjoint from all the exceptional positions.
In this sum the total absolute contribution from them
is at most \(s\), by integrality and the squared norm
of \(V^\ell_a\) off the unit. Thus
\(\langle V^\ell_a,C\rangle=s\), and the signed
contributions sum to zero. For \(c\) of additive order
at least \(\nu^2\), the orbit of \(i_c\) has length
at least \(\nu(\nu-1)/s>s\), so its contribution
vanishes. The remaining indices form a single orbit,
hence their contributions vanish separately as well.
\end{proof}

\subsection{Pairing with an induced character}

Put \(D_{\ell,a}=\Ind_T^G(1-\xi_\ell^a)\).
Let \(O_\ell\) be the union of the supports of
the \(V^\ell_a\).

\begin{lemma}\label{lem:sylowLevipair}
For \(i\in O_\ell\) one has
\[
                 \langle\chi_i,D_{\ell,a}\rangle_G
                                      =V^\ell_a(i).
\]
\end{lemma}
\begin{proof}
Write \(W=S_\ell\), \(V=S_{\ell'}\), \(K=K_\ell\).
For \(1\ne t\in P_\ell\) the classes with \(\ell\)-part
conjugate to \(t\) are represented by \(tz\), one \(z\)
per class in \(K\), with \(f_{tz}=R_\ell |C_K(z)|\).
Their canonical sum is fixed by \(V\), and only \(X_t\)
is in \(E_\ell\). As \(i\in E_\ell\), symmetry gives
\begin{align*}
 \frac{1}{|K|}\sum_{z\in K}\chi_i(tz)
   &=R_\ell\sum_{[z]_K} S_{X_{tz},i}
     =R_\ell W_{X_t,i}\\
   &=-\sum_{[b]}V^\ell_b(i)\rho_b(t),\qquad
          \rho_b(t)=\sum_{\gamma\in\Gamma_\ell}\xi_\ell(t)^{b\gamma}.
\end{align*}
For the last equality compare the coefficients of
\(\xi_\ell(t)^b\) as functions of \(b\) in
\(W Y(0,b)=Y(-b,0)\). On the right the row \(i\) misses
every signed position, leaving only \(s e_0-V^\ell_{-b}\).
The constant term \(s e_0\) contributes zero since \(t\ne1\).
The remaining coefficient, multiplied by \(R_\ell\), is
\[
   -\sum_{b\bmod R_\ell}\xi_\ell(t)^{-b} V^\ell_{-b}(i)
   =-\sum_{[c]}\rho_c(t)V^\ell_c(i).
\]
Multiply the
result by \(1-\overline{\xi_\ell(t)^a}\), sum over
\(P_\ell\) and divide by \(R_\ell\). The absent term
at \(t=1\) has zero multiplier. Orthogonality and
Frobenius reciprocity prove the equality.
\end{proof}

\subsection{Degrees of the varying positions}

\begin{lemma}\label{lem:combinedshape}
If all the columns have degree zero, there are distinct
nonunit positions \(j_\alpha\), a sign \(\sigma\) and
one integer \(b\) with
\begin{equation}\label{eq:combinedshape}
 V_\alpha=C+\sigma\left(e_{j_\alpha}
                  +b\sum_\delta e_{j_\delta}\right),\qquad
 C=\sum_{i\in I}c_i e_i,\qquad
              \|C\|^2=s-N b^2-2b\le s .
\end{equation}
Here \(N\) is the total number of columns and \(I\)
is the set of constant rows. The varying positions all
have one degree \(d_*\), and \(1+Nb\ne0\).
\end{lemma}
\begin{proof}
Differences have squared norm two and degree zero, so each
is an oriented difference of two positions of equal degree.
The differences from one column have pairwise inner product
one. Their two-element supports meet in one vertex, and
the signs agree there. A triangle is impossible, as it
would assign opposite signs at the ends of each edge.
Thus they have a common vertex and a common sign there.
This gives \(V_\alpha=C'+\sigma e_{j_\alpha}\),
also for two columns by choosing an orientation.
Equality of norms forces all the \(C'(j_\alpha)\) to be
equal. Write their common value as \(\sigma b\).
This gives the formula and the norm assertion since
\(N\ge2\).
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:degreezero}
Suppose \(p\mid d_i\) for every nonunit constant row.
If \(T\) is cyclic, or if
\begin{equation}\label{eq:largeq0}
               Q_0>2s(1+\sqrt\ell)
                             \qquad(\ell\in\pi),
\end{equation}
then all the columns have degree zero, and all varying
positions have degree dividing \(B\).
\end{lemma}
\begin{proof}
First all varying degrees are prime to \(p\).
Indeed every column has degree divisible by \(d\)
by Proposition~\ref{thm:sylowLeviwhole}. Thus some
varying position has degree prime to \(p\) to cancel
the unit term modulo \(p\). The difference of two
columns which differ there has two signed entries
and degree divisible by \(p\). Both positions therefore
have degree prime to \(p\). All differences from the
first of these columns have inner product one with
that difference, except the difference itself and zero,
so meet its support in one position. Reduction modulo
\(p\) then forces the degree at the other position to
be prime to \(p\) too. Every varying row occurs in such
a difference from the fixed column. This proves the claim.

Work at a single prime, dropping \(\ell\) from the indices.
Let \(R_\ell=\ell^e\), \(k=k_\ell\). Write \(I'\) for the
nonzero constant rows at this prime, with values \(c_i'\).
Use the local shape of Lemma~\ref{lem:shape} with shift
\(b'\), signs \(\sigma_a\) and positions \(i_a\).
For an index \(a\) of valuation \(\beta\), take a signed
position \(f_{a,t}\) with \(t\) of order \(\ell^{\beta+1}\).
Write \(J\) for its unsigned label and
\(g_\beta=d A_\beta\) for its signed degree as in
\eqref{eq:layerdeg}. Its local twist has order \(\ell\).
We claim
\begin{equation}\label{eq:localdiv}
       d_i\mid c_i' g_\beta\quad(i\in I'),\qquad
                  d_{i_a}\mid g_\beta .
\end{equation}
The first follows from \(\lambda_J(i)=c_i'\)
by Corollary~\ref{cor:congr} and symmetry. In fact
\[
    \frac{g_\beta}{d_i}\lambda_J(i)
      =\frac{g_\beta}{d_J}\lambda_i(J)
\]
is an algebraic integer since \(g_\beta=\pm d_J\).
If \(e\ge2\), then \(b'=0\) and \(\sum_{I'}(c_i')^2=s\).
Thus by \eqref{eq:dgtest}
\[
   -\sigma_a\lambda_J(i_a)
       =s-\lambda_J(V_a)
       =\sum_L z_{JL}\mathcal P_a(v_L).
\]
Only positions of the same twist and the same set
\(U_{\beta,x}\) as \(J\) contribute. The \(v_L\)'s
therefore have valuation \(e-1-\beta\) and their first
nonzero digits form one orbit, since \(c_L v_L\) is
fixed and the first nonzero digit of \(c_L\) is prescribed
up to \(\Gamma_\ell\). The right side is one nontrivial
orbit sum of \(\ell\)-th roots by \eqref{eq:dgmom}.
It is primitive in the integral basis of nonconstant
powers of \(\zeta_\ell\). Thus the integrality of
\(g_\beta\lambda_J(i_a)/d_{i_a}\) gives the divisibility.
When \(e=1\), take \(a'\) in a different orbit. All
varying degrees at this prime agree by diagonal
transitivity. Apply the same argument to
\(\lambda_J(V_a-V_{a'})\). It is the difference of two
distinct orbit sums by \eqref{eq:dgtest}, again primitive,
and the common denominator is \(d_{i_a}\). This proves
\eqref{eq:localdiv}.

For cyclic \(T\), the degree-zero assertion already
follows from Theorem~\ref{thm:torus}. Otherwise assume
\eqref{eq:largeq0}. The action of \(P_\ell\) on the
class of \(t\) gives \(d\equiv s\bmod\ell\). Indeed the
fixed points lie in \(C_G(P_\ell)=T\) and are
\(\ell\)-elements, hence lie in its central Sylow group.
These are exactly the \(s\) elements of the normalizer orbit.
By \eqref{eq:layerdeg} and Corollary~\ref{cor:congr}
each integer \(c_i'g_\beta/d_i\) is congruent to
\(s\bmod\ell\), hence has absolute value at least \(s\).
The local shape gives
\(\sum_{I'}(c_i')^2=s-k(b')^2-2b'\le s\), including
the unit. Since \(|g_\beta|\ge d\), the constant part
of \(\deg V_a/g_\beta\) consequently has absolute value
at most
\[
       \frac1{|g_\beta|}+
         \sum_{i\in I'\setminus\{0\}}\frac{(c_i')^2}{s}
             \le \frac1{Q_0}+\frac{s-1}{s}.
\]
For every varying local position the degree is prime to
\(p\), since local variation implies variation on the
combined list. By \eqref{eq:localdiv} the integer
\(g_\beta/d_{i_a}\) is thus divisible by \(Q_0\).
The varying part has absolute value at most \(1/Q_0\)
if \(e\ge2\). For \(e=1\), the signs and varying degrees
agree by transitivity, so
it is at most \(|1+kb'|/Q_0\), with
\[
          (1+kb')^2\le1+k(s-1)<\ell .
\]
Thus, using \(g_\beta=d A_\beta\) and \eqref{eq:largeq0},
\[
    |1/A_\beta-1|
    \le 1-\frac{1}{s}+\frac{1+\sqrt\ell}{Q_0}
    <1-\frac{1}{2s}.
\]
Any integer \(A_\beta\equiv1\bmod\ell\) different from one
would give at least \(1-1/(\ell+1)\), a contradiction.

Thus \(A_\beta=1\) in all cases. By
Lemma~\ref{lem:combinedshape}, each varying row varies
also at its own prime, since \(k_\ell\ge2\).
Its degree divides \(d\) by \eqref{eq:localdiv}, and
therefore divides \(B\).
\end{proof}

\subsection{Individual lifts}

\begin{theorem}\label{thm:sylowLevilifts}
Assume the hypotheses of Lemma~\ref{lem:degreezero} and
suppose that in \(R(G)\)
\begin{equation}\label{eq:sylowLeviDL}
   D_{\ell,a}=R^0-\varrho_{\ell,a},\qquad
   \langle R^0,\varrho_{\ell,a}\rangle_G=0
\end{equation}
with \(R^0\) virtual and the \(\varrho_{\ell,a}\)
distinct irreducibles of degree \(B\).
There are distinct simple positions \(Y_\alpha\) of
twist one, outside \(I\), such that
\begin{equation}\label{eq:sylowLevilift}
 \begin{gathered}
 V_\alpha=\sum_{i\in I}c_i e_i-e_{Y_\alpha},\qquad
       \chi_{Y_\alpha}=\varrho_\alpha,\\
 c_0=1,\qquad \sum_{i\in I}c_i^2=s,\qquad
     \sum_{i\in I}c_i d_i=B,\qquad d_i\mid d c_i .
 \end{gathered}
\end{equation}
If \(T\) is cyclic, then \(\sum_{i\in I}c_i\chi_i=R^0\).
\end{theorem}
\begin{proof}
Use \eqref{eq:combinedshape}. For another index
\(\delta=(\ell,a')\) at the same prime as \(\alpha\),
the position \(j_\alpha\) belongs to \(O_\ell\), since
its entries in \(V_\alpha,V_\delta\) differ by \(\sigma\).
By Lemma~\ref{lem:sylowLevipair},
\[
 [\chi_{j_\alpha}:\varrho_{\alpha}]
       -[\chi_{j_\alpha}:\varrho_{\delta}]=-\sigma .
\]
One of the indicated irreducibles occurs and exhausts the
degree by Lemma~\ref{lem:degreezero}. If \(\sigma=-1\)
this identifies the desired lift. If \(\sigma=1\)
there can be only two indices at this prime, and their
two images are interchanged. In either case reindexing
by the image gives \(\chi_{Y_\alpha}=\varrho_\alpha\).
The same lemma on single columns gives
\(V_\delta(Y_\alpha)=-1_{\alpha=\delta}\)
for indices at the same prime.

If there is just one auxiliary prime this proves the
column formula. With several primes at least one has
\(k_\ell>2\), since \(k_\ell=2\) would mean
\(R_\ell=2s+1\). At that prime the formula forces
\(\sigma=-1\) and \(b=0\). These are global parameters,
so the formula holds throughout the list. The varying
positions have trivial local and complementary twists.
The norm and degree follow, and \eqref{eq:localdiv}
with \(A_\beta=1\) gives \(d_i\mid d c_i\).
The final equality follows by Theorem~\ref{thm:torus}
and \eqref{eq:sylowLeviDL}.
\end{proof}

\section{Bounds from one prime in a cyclic centralizer}
\label{sec:long}

Assume \eqref{eq:sylowLeviT} with \(T\) cyclic.
We will use all the primes in \(\pi\) for the modulus
\(R\), but only one of them in the following estimate.
Neither a hypothesis on the constant degrees nor
\eqref{eq:sylowLeviDL} is needed in this section.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:positive}
Fix \(\ell\in\pi\) and an index \(a\) of additive
order \(\ell\) modulo \(R_\ell\). Put \(Z=V^\ell_a\).
For every central simple \(j\), either \(\lambda_j(Z)=0\),
or
\[
      d\mid d_j,\qquad
      \operatorname{Re}\lambda_j(Z)>0,\qquad
                      |\lambda_j(Z)|\le 2s .
\]
\end{proposition}
\begin{proof}
At a nontrivial local twist \(\zeta^{-\kappa}\) use
\eqref{eq:dgtest}. The contributing \(J\)'s all have
\(c_Jv_J=\kappa\) and the same valuation \(\beta\) of
\(c_J\), with the same orbit for its first nonzero digit,
by Theorem~\ref{thm:digits}. Thus \(v_J\bmod\ell\) is
either always zero or in one specified nonzero orbit.
Because \(a\) has additive order \(\ell\), the second
formula of \eqref{eq:dgtest} and the row sum one give
\(\lambda_j(Z)=s-\rho_a(t)\) for some \(t\in P_\ell\).
Here if \(v_J\) has positive valuation the sum is \(s\),
while in the other case the prescribed orbit of residues
determines the entire sum of \(\ell\)-th roots.
Unless this vanishes it has strictly positive real part
and absolute value at most \(2s\). The degree divisibility
is part of Theorem~\ref{thm:digits}.

At local twist one use \eqref{eq:twva}. Only generators
\(t\) of \(P_\ell\) contribute, and in their inner sum
only \(f_{0,t}=e_{X_t}\) has trivial local twist.
Applying \(S_{\ell'}\) to these vectors gives disjoint
sets of labels, with entries \(1/m\) and degrees \(d\)
by Theorem~\ref{thm:torus}, where \(m=|T|/R_\ell\).
Since \(D=R_\ell m d\), each eigenvalue on these sets
is again \(s-\rho_a(t)\).
\end{proof}

\subsection{A signed sum and its moments}

For this \(Z\) write
\[
 \mathfrak m_Z(H)=\sum_i Z_i d_i\lambda_i(H)
                =\sum_j H_j d_j\lambda_j(Z),
                         \qquad H=\sum_j H_j e_j .
\]
The equality is symmetry of \(S\). By
Proposition~\ref{thm:sylowLeviwhole} this is divisible by
\(d\) for integral coefficients. For any object \(H\)
with nonnegative multiplicities,
\begin{equation}\label{eq:positive}
  |\mathfrak m_Z(H)|\le2s\deg H,\qquad
  \mathfrak m_Z(H)=0\ \Longrightarrow\
             \lambda_j(Z)=0\quad\text{if }H_j>0 .
\end{equation}
Indeed the real parts cannot cancel. The absolute bound
holds for every Galois conjugate, since the characters
\(\lambda_j\) are permuted and \(Z\) is integral.

Theorem~\ref{thm:torus} implies degree zero, so we can
use Lemma~\ref{lem:combinedshape}. Write
\[
        W_i=c_i d_i\quad(i\in I),\qquad
        W_*=\sigma(1+Nb)d_*,\qquad \sum_i W_i+W_*=0 .
\]
Here and in the next lemma a sum without \(*\) is over
the constant rows. If \(b\ne0\), then
\(N\le s+1\) by \eqref{eq:combinedshape}, since \(c_0=1\).
Consequently
\[
              (1+Nb)^2\le1+N(s-1)\le s^2
\]
in this case, and \(|1+Nb|\le s\) always.
The degree \(d_*\) is prime to \(R\), since for each
prime it is the degree of a row varying at that prime,
in the corresponding principal block. Thus
\((W_*,R)=1\), since \(1+Nb\ne0\) and each prime divisor
of \(R\) exceeds \(s\).

\begin{lemma}\label{lem:collapsed}
Let \(H\) be a central simple with
\(\lambda_H(V_\alpha)=0\) for every column. This holds
in particular for \(H=X_u\) with \(u\) of order prime to \(R\).
Then \(\lambda_{j_\alpha}(H)\) is independent of
\(\alpha\), with common value \(\lambda_*(H)\), and
\[
             \lambda_*(H)\equiv d_H\pmod{R\OO}.
\]
\end{lemma}
\begin{proof}
For \(H=X_u\) use \(\lambda_{X_u}(V_\alpha)
=\chi_{V_\alpha}(u)=D_{\ell,a}(u)=0\)
by \eqref{eq:torusind}. In general subtract two equations
\(\mathfrak m_{V_\alpha}(H)=0\) using
\eqref{eq:combinedshape}. The two varying degrees are
equal, proving independence. Now
\(\sum W_i\lambda_i(H)+W_*\lambda_*(H)=0\)
and \eqref{eq:sylowLevicong} give the congruence.
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:longmom}
Let \(X=X_u\) with \(u\) of order prime to \(R\), and
let \(b_0\ge0\) be an integer such that \(R\mid d_X+b_0\).
Put \(y_i=(\lambda_i(X)+b_0)/R\) on \(I\cup\{*\}\)
and \(a_0=(d_X+b_0)/R\).
Then \(y_i\in\OO\), and for \(j\ge0\)
\begin{equation}\label{eq:longmom}
 M_j=\sum_{i\in I\cup\{*\}}W_i y_i^j
            \in d\OO,\qquad |\sigma'(M_j)|\le2s a_0^j
\end{equation}
for every Galois conjugation \(\sigma'\). In particular
\(2s a_0^j<d\) implies \(M_j=0\).
When \(M_j=0\), \(\lambda_L(Z)=0\) on every summand
\(L\) of \(X^j\).
\end{proposition}
\begin{proof}
Integrality follows from \eqref{eq:sylowLevicong} and
Lemma~\ref{lem:collapsed}. Since
\(R^j M_j=\mathfrak m_Z((X+b_0\mathbf1)^j)\),
use \((R,d)=1\), \eqref{eq:positive}, and the norm of
an algebraic integer. The last assertion follows from
the same identity and nonnegative multiplicities.
\end{proof}

\begin{corollary}\label{cor:individual}
Suppose the center is simple, \eqref{eq:combinedshape}
holds with \(b=0\), and \(2s\le d\) with \(R(d/(2s))^{1/s}\le d\).
Then every nonunit simple \(H\) of the center satisfies
\[
                      d_H\ge R(d/(2s))^{1/s}.
\]
\end{corollary}
\begin{proof}
Suppose \(d_H\) is smaller. Then \(\lambda_H(Z)=0\)
by Proposition~\ref{prop:positive}. In this one column
there is just one varying position \(j_\alpha\).
The same congruence calculation as in
Lemma~\ref{lem:collapsed}, applied to this column alone,
gives \(\lambda_{j_\alpha}(H)\equiv d_H\bmod R\OO\).
All constant positions have the same congruence.
Write \(m_j=\mathfrak m_Z(H^j)\). We have \(m_0=m_1=0\).
Inductively, if all lower moments vanish, then
\[
 m_j=\mathfrak m_Z((H-d_H\mathbf1)^j)\in R^j\OO
\]
by these congruences, and \(m_j\in d\OO\).
The elements \(m_j/(d R^j)\) for \(2\le j\le s\)
have every conjugate of modulus at most
\(2s(d_H/R)^j/d<1\). Indeed
\(d_H/R<(d/(2s))^{1/s}\) and the right hand side
of this last inequality is at least one, with \(j\le s\).
Thus the moments vanish through \(s\). The column has
at most \(s+1\) nonzero entries. Vandermonde inversion
gives zero total weight at each distinct eigenvalue,
whereas \(d_H\) is attained only at the unit by
Lemma~\ref{lem:strict}. Its weight is one.
\end{proof}

\section{The ordinary characters and the two cycle lengths}
\label{sec:ordinary}

From now on \(G=A_{n-1}(q)=\PSL_n(q)\), \(n\ge3\),
\(q=p^f\). Put
\[
       H=(n,q-1),\qquad T_j=\frac{q^j-1}{q-1},\qquad
       t=T_n,\qquad A=q^{n-1},\qquad Q=D_p=q^{\binom n2}.
\]
We use \(T_0=0\). Write \(u\) for a transvection, \(X=X_u\),
and \(U\) for the unipotent radical of a line stabilizer.
Thus \(U\) consists of the transformations acting trivially
on the line and its quotient, and has order \(A\).
Its \(A-1\) nonidentity elements are conjugate to \(u\)
and \(d_X=t(A-1)\) by the count in Section~\ref{sec:completion}.
For every ordinary character \(\chi\) of positive degree set
\(f_U(\chi)=\dim(\chi^U)/\chi(1)\), where we also use a
character to denote its representation. Averaging over \(U\)
gives
\begin{equation}\label{eq:sylowAprimebound}
 \kappa_\chi=d_X\frac{\chi(u)}{\chi(1)}
       =t\big(A f_U(\chi)-1\big),\qquad
                  \lambda_i(X)=\kappa_{\chi_i}.
\end{equation}
In particular the latter eigenvalues are rational by averaging,
and are algebraic integers by fusion integrality. They are
therefore integers.

\subsection{The ordinary input from general linear groups}

Write \(G_j=\GL_j(q)\), \(G_0=1\), and \(h_j\) for its
trivial character. For characters of \(G_a,G_b\), the product
\(*\) means induction from the stabilizer of an \(a\)-space
with those characters on the space and its quotient.
We recall the facts we need from Green's character theory
\cite{Green}, using the characteristic map as in
\cite[Chapters I and IV]{Mac}.

\begin{enumerate}
\item An irreducible of \(G_n\) is specified by partitions
\(\lambda_\alpha\) on cuspidal data \(\alpha\) of degrees
\(d_\alpha\), with \(\sum_\alpha d_\alpha|\lambda_\alpha|=n\).
A datum of degree \(j\) corresponds to a Frobenius orbit
of length \(j\) of characters of \(\mathbb F_{q^j}^\times\).
The factors at distinct data multiply by \(*\), and on each
datum the product is multiplication of Schur functions.
Our convention takes the one-row partition of size \(j\)
on the trivial datum to \(h_j\). We use the same convention
on the other linear data by determinant twists. Twisting
by \(\theta\circ\det\) multiplies each datum by the
pullback of \(\theta\) under the norm to \(\mathbb F_q^\times\).

\item For \(P_j=\prod_{a=1}^j(q^a-1)\) the degree is
\begin{equation}\label{eq:green}
 P_n\prod_\alpha
 \frac{q^{d_\alpha\sum_i(i-1)\lambda_{\alpha i}}}
      {\prod_{\square\in\lambda_\alpha}
                           (q^{d_\alpha h(\square)}-1)},
\end{equation}
where \(h(\square)\) is the hook length. The degree divided
by \(P_n\) is multiplicative under \(*\), also by counting
subspaces. Denote the character on the trivial datum by
\(s_\lambda\). These unipotent characters are precisely
the constituents of the permutation representations on
flags, since the latter are products of the \(h_j\), and
Pieri's rule applies. By \eqref{eq:green}, each nontrivial
one has degree divisible by \(q\). The column partition
\((1^n)\) gives \(\St\) of degree \(Q\).

\item For the multiplication torus \(\mathbb F_{q^j}^\times\)
write \(P'_j(\xi)=R_{\mathbb F_{q^j}^\times}^{G_j}(\xi)\)
for ordinary Deligne--Lusztig induction. Its value at
the identity is \((-1)^{j-1}P_{j-1}\) by
\cite[Proposition 2.5]{GeckGuide}. If \(\xi\) has
orbit length \(j\), then \((-1)^{j-1}P'_j(\xi)\)
is the corresponding cuspidal irreducible
\cite[Chapter 7]{Carter}. Indeed its \(j\) character
coordinates are distinct, so it is in general position
and nonsingular. The multiplication torus preserves no
nonzero proper rational subspace. Apply
\cite[Proposition 7.4 and Theorem 8.3]{DL}.
The character \(P'_j(1)\) is the power sum of index \(j\)
in the ring of unipotent characters. We justify this
normalization below. The semisimple character formula for
torus induction \cite[Theorem 4.2]{DL} (see also
\cite[(7.1)]{LiShotton}) implies that \(P'_j(\xi)\)
agrees with \(P'_j(1)\) on elements of order prime to
the order of \(\xi\), and on a regular element \(z\)
of the torus it takes the value
\(\sum_{a=0}^{j-1}\xi(z^{q^a})\).
\end{enumerate}

To check the power sum assertion, for a partition
\(\mu=(1^{a_1}2^{a_2}\cdots)\) put
\(z_\mu=\prod_j j^{a_j}a_j!\).
A torus of cycle type \(\mu\) is the product of its
field tori, one per cycle. Its trivial character induces,
in the Deligne--Lusztig sense, to the product of the
\(P'_j(1)\) with multiplicities \(a_j\) under \(*\),
by induction through the rational block parabolic
\cite[Proposition 8.2]{DL}. The rational Weyl group of
this torus has order \(z_\mu\), the order of the
centralizer of the permutation. Thus
\cite[(7.14.1)]{DL}, summed in all dimensions, says
\[
 \sum_{b\ge0} h_b z^b
    =\sum_\mu \frac{z^{|\mu|}}{z_\mu}
                  \prod\nolimits^{*}_{j\ge1} P'_j(1)^{*a_j}
    =\exp_*\left(\sum_{j\ge1}P'_j(1)\frac{z^j}{j}\right),
\]
where \(\exp_*\) uses this product and \(h_0\) is its unit.
Taking formal logarithms and using the complete symmetric
functions on the left identifies the power sums. In
particular every such torus character with trivial input
is a virtual sum of unipotent characters.

We take restrictions to \(\SL_n(q)\) and descend to
\(G\) when the scalar kernel acts trivially. By Frobenius
reciprocity the inner product of two restrictions equals
the sum of the inner products with all determinant twists
of the second character. In particular the unipotents
remain distinct and irreducible. Every irreducible of
\(G\) is a constituent of such a restriction from some
general linear irreducible with the scalar kernel acting
trivially. Indeed induce the inflated irreducible from
\(\SL_n(q)\) and use reciprocity. The kernel is central in
\(G_n\). Clifford theory and the single special linear
transvection class give the same transvection ratio on
all constituents of that restriction. Averaging over \(U\)
therefore gives the same fixed-space proportion, using
the natural lift of \(U\) to \(\SL_n(q)\).

\subsection{Contents and transvection scalars}

\begin{lemma}\label{lem:contentratio}
For a general linear irreducible \(\rho\), and also
for every constituent on restriction, one has
\begin{equation}\label{eq:contsum}
      t f_U(\rho)=
        \sum_{\alpha:\ d_\alpha=1}
                      \ \sum_{(i,j)\in\lambda_\alpha}q^{j-i}.
\end{equation}
On \(G\) the only irreducible with \(\kappa_\rho=0\)
is \(\St\). Every nontrivial irreducible satisfies
\begin{equation}\label{eq:linearratios}
  -\frac{1}{A-1}\le\frac{\rho(u)}{\rho(1)}
            \le\frac{A-1}{q A-1},\qquad
                 f_U(\rho)\le\frac{A+q-2}{qA-1}
                                 <\frac1{q-1}.
\end{equation}
\end{lemma}
\begin{proof}
For each character \(\theta\) of the line group
\(\mathbb F_q^\times\), the \(\theta\)-isotypic piece
of \(\rho^U\), viewed on the quotient, is given by the
operator adjoint to multiplication by \(\theta\) at rank
one, by Frobenius reciprocity. By Pieri this removes
one corner from \(\lambda_\theta\) in all possible ways.
For \(\lambda=\lambda_\theta\), principal specialization
of the Schur function of the transpose at
\(z,z^2,\ldots\), \(z=q^{-1}\), gives exactly the
corresponding factor in \eqref{eq:green} after removing
\(P_n\). Indeed the specialization is
\(z^{|\lambda|+\sum_i(i-1)\lambda'_i}/
 \prod_{\square\in\lambda}(1-z^{h(\square)})\).
Use
\[
 \sum_{\square\in\lambda}h(\square)
 =|\lambda|+\sum_i(i-1)(\lambda_i+\lambda'_i).
\]
Thus the ratio of the dimension of this piece to
\(\rho(1)\), multiplied by \(P_n/P_{n-1}=q^n-1\), is
\[
       \frac{\sum_{\mu\nearrow\lambda}s_{\mu'}(z,z^2,\ldots)}
            {s_{\lambda'}(z,z^2,\ldots)}.
\]
Here primes mean transpose and the numerator is zero for
the empty partition. To evaluate, specialize the power
sums at \(p_j=z^j(1-Y^j)/(1-z^j)\). The hook-content
formula, first at \(Y=z^a\) for all positive integers \(a\)
and then polynomially, gives
\[
        s_{\lambda'}(z,z^2,\ldots)
              \prod_{(i,j)\in\lambda}(1-Yz^{i-j}).
\]
The linear coefficient from the power sums is
\(-1/(q-1)\) times the specialization of the derivative
in \(p_1\). This derivative is the sum over removals
of one box by adjointness and Pieri. The displayed
ratio of specializations is thus
\((q-1)\sum_{(i,j)\in\lambda} q^{j-i}\).
Dividing by \(q^n-1\) and summing over \(\theta\) proves
\eqref{eq:contsum}.

If \(\kappa_\rho=0\) then \(t f_U(\rho)=t/A\), whose
denominator in lowest terms is \(q^{n-1}\). Thus a box
of content \(1-n\) is required. It uses the full column
partition on a linear datum, giving \(\St\) on restriction.
Conversely its contents give \(t/A\).

For a nontrivial restriction, no linear row has length
\(n\). The sum of the contents evaluated at \(q\) is at
most \(T_{n-1}+1\). Indeed moving each row to height
one can only increase the sum, and concentrating the
lengths subject to the cap \(n-1\) maximizes the sum of
the resulting geometric series. More explicitly, moving
one box from a row of length \(b>0\) to a row of length
\(a\) with \(b\le a<n-1\) increases the resulting sum by
\(q^a-q^{b-1}\). Thus
\(f_U(\rho)\le(T_{n-1}+1)/t=(A+q-2)/(qA-1)\).
Using \eqref{eq:sylowAprimebound} gives \eqref{eq:linearratios},
where the strict inequality uses \(A\ge q^2\).
\end{proof}

\subsection{A field block of odd length}

Let
\[
                 n=s+l,\qquad s\ge3\text{ odd},\qquad 0\le l<s .
\]
We call \(s\) the cycle length. The letter \(l\) denotes
the dimension of the complementary space, and \(\ell\)
denotes a prime. Use the set
\(\pi=\{\ell:\ord_\ell(q)=s\}\), nonempty by the
primitive divisor theorem \cite{Zsig}, since \(s\) is
odd and greater than one. We use only the case of exponents
greater than two, as stated in \cite[Lemma 2.3]{Garge}. For \(\ell\in\pi\), let
\(P_\ell\) be the image of the Sylow \(\ell\)-subgroup
of \(\mathbb F_{q^s}^\times\) acting by multiplication
on the \(s\)-space and trivially on the complement.
Its determinant is one and it has order
\(R_\ell=(q^s-1)_\ell\). It is Sylow in \(G\), since
\(s\) is the only multiple of \(s\) among \(1,\ldots,n\).
We use the notation
\begin{equation}\label{eq:cycles}
\begin{gathered}
 R=\prod_{\ell\in\pi}R_\ell,\qquad
 J=\{l+1,\ldots,n\}\setminus\{s\},\qquad
 c=s+2l-1,\qquad C_0=q^c,\\
 L=\prod_{j\in J}(1-q^{-j}),\quad
 Q_0=q^{cs/2},\qquad B=\prod_{j\in J}(q^j-1),\qquad
                       d=Q_0 B=C_0^s L .
\end{gathered}
\end{equation}
In fact \(\sum_{j\in J}j=cs/2\).
We have \(L>1/4\), strengthened to \(L>1/2\) for \(l\ge1\)
and \(L>3/4\) for \(l\ge2\), by keeping the first factor
if present and using \(\prod(1-x_j)\ge1-\sum x_j\)
on the remaining factors, with \(q\ge2\).

\begin{lemma}\label{lem:cycle}
The hypotheses of \eqref{eq:sylowLeviT} hold, with
\[
 T=\big((\mathbb F_{q^s}^\times\times G_l)\cap
                    \SL_n(q)\big)/Z(\SL_n(q)),\qquad
 |T|=T_s |G_l|/H .
\]
Its index and the two parts of the index are precisely
\(d,Q_0,B\) in \eqref{eq:cycles}. It is cyclic for
\(l=0,1\). If \(s\) is prime, put \(h=(s,q-1)\).
Then
\begin{equation}\label{eq:primeR}
          R=T_s/h,\qquad B\equiv s,\quad
                     Q_0\equiv1,\quad d\equiv s\pmod R .
\end{equation}
\end{lemma}
\begin{proof}
Any nonidentity element of \(P_\ell\) acts irreducibly
with distinct eigenvalues on the field block, by the
order condition on \(q\). Projective commutation implies
actual commutation for its unique lift of \(\ell\)-power
order, since the scalar order is prime to \(\ell\).
The centralizer follows, since the commuting algebra on the
irreducible field block is \(\mathbb F_{q^s}\). Before taking
the scalar quotient, the determinant-one preimage is
\[
   \widehat T=\{(x,B')\in\mathbb F_{q^s}^\times\times G_l:
                    N_{\mathbb F_{q^s}/\mathbb F_q}(x)\det B'=1\}.
\]
For \(l>0\) its projection onto \(G_l\) is surjective by
the norm map. The image in \(T\) of the subgroup
\(\{1\}\times\SL_l(q)\) is injectively parametrized by
\(\SL_l(q)\). Conjugation on this subgroup by \(T\)
realizes the full \(G_l\)-conjugation action, since scalars
act trivially. This assertion about conjugation will be
used in Section~\ref{sec:sylowLeviValues}.
A normalizer preserves the two blocks when \(l>0\).
It normalizes the algebra generated by the Sylow subgroup
on the field block, so induces a field automorphism there.
All field automorphisms occur since the determinant can
be corrected using the surjectivity of the norm. The
actions are the powers of \(q\), so the normalizer
quotient has order \(s\). Counting gives \(|T|\)
and \eqref{eq:cycles}. For \(l=0\) use the norm-one
group, and for \(l=1\) the field group with the determinant
corrected on the line, before taking scalars.

When \(s\) is prime, the only factor of \(T_s\) from a
prime dividing \(q-1\) is \(h\), by the geometric series
and the lifting-the-exponent formula at the odd prime \(s\).
Every other prime has order \(s\) on \(q\), which proves
the formula for \(R\). The exponents in \(J\) give all
nonzero residues modulo \(s\), and \(c\) is even.
Modulo each \(R_\ell\) the element \(q\) has order \(s\)
and its first \(s\) powers are distinct modulo \(\ell\).
Thus their pairwise differences are units modulo \(R_\ell\).
One may factor \(1+x+\cdots+x^{s-1}\) into the linear
factors for the \(s-1\) nontrivial powers also over this
ring, by successive division. Evaluation at one gives
\(\prod_{j\in J}(1-q^j)=s\) modulo \(R_\ell\). The sign
change for \(B\) is even, and \(s\mid cs/2\).
This proves the congruences.
\end{proof}

\subsection{An ordinary difference and its signed expansion}

Extend each \(\xi_\ell\) on \(P_\ell\) to the field group
by making it trivial on the complementary factor. It is
trivial on \(\mathbb F_q^\times\) and gives the character of
\(T\) used in Section~\ref{sec:sylowLevi}. We use the following
characters, restricted to \(\SL_n(q)\) and descended to \(G\),
\begin{equation}\label{eq:longAordinary}
 R^0=P'_s(1)*h_l,\qquad
     \varrho_{\ell,a}=P'_s(\xi_\ell^a)*h_l
                                \quad(0\ne a\bmod R_\ell).
\end{equation}

\begin{proposition}\label{prop:ordinarydifference}
With one \(a\) per nonzero orbit at each prime,
\(\varrho_{\ell,a}\) are distinct irreducibles of degree
\(B\), orthogonal to \(R^0\). In \(R(G)\) one has
\[
                D_{\ell,a}=R^0-\varrho_{\ell,a}.
\]
Write
\begin{equation}\label{eq:centerb}
            b=A T_l-t,\qquad
            d_X-b=T_s C_0 .
\end{equation}
The scalar \(\kappa_{\varrho_{\ell,a}}\) equals \(b\).
The expansion of \(R^0\) has \(s\) distinct unipotents
\(\rho_j\), \(j\in\{0\}\cup J\), with signs
\(\varepsilon_j\) and \(\rho_0=1,\ \varepsilon_0=1\).
Their scalars satisfy
\begin{equation}\label{eq:longAroots}
       \frac{\kappa_{\rho_j}-b}{T_s}=q^{c-j}.
\end{equation}
For \(l=0,1\), \(\rho_c=\St\).
\end{proposition}
\begin{proof}
Every nontrivial \(\xi_\ell^a\) has orbit length \(s\)
by the order of \(q\) modulo \(\ell\), even if \(s\)
is composite. Since \(s\) is odd the corresponding
cuspidal has positive sign. Its product with \(h_l\) is
irreducible by the distinct data, and has degree \(B\)
by \eqref{eq:green}. A nonidentity determinant twist
multiplies the parameter by a nontrivial norm pullback
of order dividing \(q-1\). This cannot connect two
of the specified parameters, as their orders involve
only primes of \(\pi\). Restriction therefore preserves
irreducibility and distinctness. The scalar kernel acts
trivially, since \(\xi_\ell^a\) is trivial on scalars
and the value formula for a central semisimple element
multiplies the degree by that character value. The unipotent
terms of \(R^0\) are orthogonal to these irreducibles by
the cuspidal data, also after
determinant twists.

On elements of order prime to \(\ell\) the two characters
of \eqref{eq:longAordinary} agree. Use the semisimple
formula on each invariant \(s\)-space, observing that
any lift to \(\SL_n(q)\) still has order prime to \(\ell\).
Otherwise write a conjugate as \(xz\) with
\(1\ne x\in P_\ell,\ z\in K_\ell\). An invariant
\(s\)-space is invariant under the \(\ell\)-part, a
power of the operator. Its only nontrivial irreducible
summand on the whole space is the field block, which
occurs once. Since \(l<s\), that block is the only choice.
Its operator is regular in the field torus, because already its
\(\ell\)-part is irreducible. The difference of the two
values is precisely
\[
                s-\sum_{\gamma\in\Gamma_\ell}
                                \xi_\ell(x)^{a\gamma}.
\]
Any conjugation of \(xz\) into \(T\) must carry \(x\)
to the unique Sylow \(\ell\)-subgroup there. Since
\(C_G(x)=T\) this conjugation normalizes \(T\), and
hence \(P_\ell\). This gives the same value for the
induced difference \(D_{\ell,a}\). It vanishes on
\(\ell\)-regular elements. This proves the identity.

By \eqref{eq:contsum} the only linear contribution to
\(t f_U(\varrho_{\ell,a})\) is \(T_l\). For \(R^0\)
the Murnaghan--Nakayama rule for the power sum times
\(h_l\) gives the partitions obtained by adjoining an
\(s\)-rim hook to \((l)\), with sign \((-1)^{\rm leg}\)
where the leg is the number of rows of the strip minus one.
For clarity, encode a partition \(\lambda\) by the strictly
decreasing integers \(\lambda_i-i\), appending zero parts.
Adding a rim hook moves one occupied integer \(z\) to an
unoccupied \(z+s\), crossing as many occupied integers
as the leg length, and adding contents \(z+1,\ldots,z+s\).
This follows by reordering the row ends after the move.
Here the initial integers are \(l-1,-2,-3,\ldots\).
The choices are \(z=l-1-j\) with
\(j=0\) or \(j\in J\). In particular for \(l\ge1\)
the nontrivial shapes are
\begin{equation}\label{eq:rimshapes}
 \begin{array}{ll}
  (n-j,l+1,1^{j-l-1})& l+1\le j<s,\\
  (l,n+1-j,1^{j-l-1})&s<j\le n .
 \end{array}
\end{equation}
For \(l=0\) they are the hooks \((n-j,1^j)\).
The added contents contribute \(q^{l-j}T_s\) to
\eqref{eq:contsum}. Since \(Aq^l=C_0\), this proves
the scalar assertions.
\end{proof}

\begin{corollary}\label{cor:ordinarymoments}
Write \(K_u=\sum_{z\in u^G}z\in Z(\CC G)\) for the class
sum. For \(0\le m<s\) the ordinary virtual trace of
\((K_u-b)^m\) at \(R^0-\varrho_{\ell,a}\) is zero.
Equivalently the \(s\) nodes \(q^{c-j}\) of
\eqref{eq:longAroots}, with weights
\(\varepsilon_j\rho_j(1)\), together with zero of
weight \(-B\), have vanishing moments of orders
\(0,\ldots,s-1\).
\end{corollary}
\begin{proof}
A product of fewer than \(s\) transvections lifts to
a product in \(\SL_n(q)\) with fixed space of codimension
less than \(s\), by intersecting fixed hyperplanes.
A lift of an \(\ell\)-singular element has no fixed vector
on its field block, already by the \(\ell\)-part, which
is a power of the lift. Its fixed space has dimension at
most \(l=n-s\). Thus all terms in the expansion through
degree \(s-1\) are \(\ell\)-regular. The trace assertion
follows from the induced difference.
On ordinary irreducibles the scalar of \(K_u\) is
\(\kappa_\rho\). Division by \(T_s^m\) gives the
moment statement, using \(0^0=1\).
\end{proof}

\section{Detecting nontrivial ordinary parameters}
\label{sec:parameters}

The purpose of this section is to turn the congruences of
a constant row into a lower bound on the \(p\)-part of
its degree. We give the integral class-sum argument in
the general linear group. This avoids any assumption of
connectedness for centralizers in the projective group.

\subsection{A central element from one orbit}

Put \(\mathbf G=\GL_n(\overline{\mathbb F}_p)\) with
Frobenius \(F\) for \(\mathbb F_q\), and write
\(\widetilde G=G_n=\mathbf G^F\). Its order is
\(Q M\) with \(M\) prime to \(p\). In this section put
\(\mathcal W=\mathfrak S_n\), \(Y=\ZZ^n\), the permutation
group and the cocharacter lattice of the diagonal torus
\(\mathbf T\). Fix compatible identifications of
\(\overline{\mathbb F}_p^\times\) with the prime-to-\(p\)
roots of unity in \(\CC\) and with \((\mathbb Q/\ZZ)_{p'}\).
The semisimple parameter of a general linear irreducible
\(\rho\) can be read as a multiset of \(n\) complex roots
\(z_\rho=(z_1,\ldots,z_n)\), up to permutation.
Use any torus and character pair for which \(\rho\)
has nonzero multiplicity in torus induction. Such a pair
exists by \cite[Proposition 2.8]{GeckGuide}. On a cycle
of length \(j\), evaluate the character of the field factor
at the generator corresponding to \(1/(q^j-1)\), and use
the \(j\) successive Frobenius powers of the value for this
cycle, repeated if necessary. The generators are compatible
under the field norms. We verify the independence of the
pair, and the effect of determinant twists, below.

For a permutation orbit \(\Omega\subset Y\), put
\[
  f_\Omega(z)=\sum_{\lambda\in\Omega} z^\lambda,\qquad
  Z_\Omega=\sum_{\rho\in\Irr\widetilde G}
                       f_\Omega(z_\rho)e_\rho
             \ \in Z(\CC\widetilde G),
\]
where \(e_\rho\) now denotes the primitive central
idempotent for the ordinary irreducible \(\rho\).
For related work on integral endomorphism algebras of
Gelfand--Graev representations see \cite[\S6]{EteveTrace}
and \cite[\S\S6--8]{LiShotton}. We give the argument for
the precise denominator needed here.

\begin{theorem}\label{thm:sylowdual}
One has \(Q Z_\Omega\in Z(\OO\widetilde G)\).
\end{theorem}
\begin{proof}
We recall explicitly how the Weyl group denominator
will be removed. For \(w\in\mathcal W\), use the twisted
rational structure \(F_w=\operatorname{Ad}(\dot w)F\)
on \(\mathbf G\), with permutation matrix \(\dot w\),
and transport it by Lang's theorem to the standard
one. Write \(T_w\) for the corresponding finite torus.
In the twisted coordinates, set
\[
           t_{\lambda,w}=(q w-1)^{-1}\lambda\bmod Y
                       \in \mathbf T^{F_w}.
\]
In fact these finite points are the kernel of \(qw-1\)
on \(Y\otimes(\mathbb Q/\ZZ)_{p'}\). The determinant of
\(qw-1\) is prime to \(p\) since the matrix reduces to
\(-1\) modulo \(p\). Its inverse therefore has entries
with denominators prime to \(p\), and the displayed formula
identifies the kernel with \(Y/(qw-1)Y\).
In the dual torus convention, a character \(\theta\)
of the finite torus corresponds to the homomorphism
on \(Y\) annihilating \((qw-1)Y\) given by
\(\lambda\mapsto\theta(t_{\lambda,w})\).
Here we take \(w e_i=e_{w(i)}\) and order the tuple by
\(z_{\theta,i}=\theta(t_{e_i,w})\). Then
\(\theta(t_{\lambda,w})=z_\theta^\lambda\), and
\(z_{\theta,w(i)}^q=z_{\theta,i}\) since \(qwe_i-e_i\)
is zero in \(Y/(qw-1)Y\). Thus the ordered evaluations
run through inverse Frobenius powers, giving the same
multiset as successive forward powers.
On a cycle of length \(j\) beginning at coordinate
\(i\), the inverse applied to \(e_i\) is
\((1+qw+\cdots+(qw)^{j-1})e_i/(q^j-1)\).
The point thus has consecutive coordinates obtained from a
generator by successive Frobenius powers. Evaluating the torus
character on the points for all coordinate vectors of the
cycle recovers its Frobenius orbit, with repetitions if
needed. By \cite[(5.2.3), Proposition 5.4 and Corollary 6.3]{DL},
two pairs whose virtual characters share a constituent
must carry the same character of the cocharacter lattice
up to geometric conjugacy. After identification of the tori
with the diagonal torus this is a permutation of coordinates.
Thus the multiset \(z_\rho\) is well defined and
\[
 f_\Omega(z_\theta)=f_\Omega(z_\rho)
 \quad\text{if}\quad
 \langle \rho,R_{T_w}^{\mathbf G}(\theta)\rangle\ne0 .
\]

By the semisimple character formula a determinant twist
of \(R_{T_w}^{\mathbf G}(\theta)\) amounts to multiplying
\(\theta\) by the restriction of the twisting character. Each \(t_{e_i,w}\) has the same determinant, the
norm of the chosen field generator, corresponding to
\(1/(q-1)\). Thus twisting multiplies every coordinate by
the same \((q-1)\)-st root, and every such factor occurs.
If the coordinates are all equal, their common value is
fixed by the \(q\)-power map. A determinant twist makes
them all one, making the torus character trivial since the
points \(t_{e_i,w}\) generate. The character after twisting
is then unipotent by Section~\ref{sec:ordinary}. Conversely
the trivial character has parameter \((1,\ldots,1)\), as
seen on the split torus.

For any character \(\chi\) of \(\widetilde G\) put
\[
 P_{w,\chi}(t)=\sum_{\theta\in\Irr T_w}
       \langle\chi,R_{T_w}^{\mathbf G}(\theta)\rangle
                    \theta(t),\qquad
        \eta_w=\epsilon_{\mathbf G}\epsilon_{\mathbf T_w},
\]
where \(\epsilon\) denotes the sign \((-1)^{\text{rational rank}}\).
For an irreducible \(\rho\) the regular character identity
and torus degree formula
\cite[Propositions 2.5 and 2.8]{GeckGuide} give
\[
 \frac{\rho(1)}{M}
   =\frac1{|\mathcal W|}\sum_w
        \frac{\eta_w}{|T_w|}\sum_{\theta\in\Irr T_w}
                   \langle\rho,R_{T_w}^{\mathbf G}(\theta)\rangle .
\]
Here \(\eta_w\) is the sign of \(w\), and the multiplicities
are integers, so the order of the two characters in the
inner product is immaterial. Multiply by \(f_\Omega(z_\rho)\).
In each nonzero summand this equals
\(\sum_{\lambda\in\Omega}\theta(t_{\lambda,w})\).
Extending additively to \(\chi\) gives
\begin{equation}\label{eq:dualaverage}
 \frac{\operatorname{Tr}_{\chi}(Z_\Omega)}{M}
   =\frac1{|\mathcal W|}\sum_{w\in\mathcal W}
         \sum_{\lambda\in\Omega}
           \eta_w\,\frac{P_{w,\chi}(t_{\lambda,w})}{|T_w|}.
\end{equation}

For a finite torus \(T_w\) and \(t\in T_w\), let
\(\mathbf H=C_{\mathbf G}(t)\), connected in the
general linear group, and write \(H_t\) for its finite
points. With \(Q_{T_w}^{\mathbf H}\) the Green function,
the semisimple character formula
\cite[Theorem 4.2]{DL}, also stated in
\cite[(7.1)]{LiShotton}, yields
\begin{equation}\label{eq:torusrestrlift}
 \frac{P_{w,\chi}(t)}{|T_w|}
      =\frac{1}{|H_t|}\sum_{u\in(H_t)_{\rm uni}}
                   \chi(tu)\,\overline{Q_{T_w}^{\mathbf H}(u)} .
\end{equation}
Indeed expand the scalar product over Jordan decompositions
\(xv\). In the semisimple formula sum over conjugators \(a\)
with \(a^{-1}xa\in T_w\), with denominator
\(|C_{\widetilde G}(x)|\). Orthogonality in \(\theta\)
forces \(a^{-1}xa=t\) and contributes \(|T_w|\).
For each \(a\), \(a^{-1}va\) runs over the unipotents
of \(H_t\). The sum over \(a\) cancels the group order
in the scalar product. This proves \eqref{eq:torusrestrlift}.

Group the pairs \((w,\lambda)\) in \eqref{eq:dualaverage}
by the simultaneous permutation orbit of the indexed
sequence \((w^j\lambda)_{j\in\ZZ}\). A simultaneous
permutation conjugates \(w\) and permutes \(\lambda\).
It intertwines the two twisted rational structures and
sends the indicated torus point to its counterpart. After
transport to the split group, this identification is
conjugation by a rational element, so it leaves the term
unchanged. For a fixed sequence let \(\mathbf S\) be the
connected subtorus with cocharacter lattice
\(Y\cap\operatorname{span}_{\mathbb Q}\{w^j\lambda:j\in\ZZ\}\)
and put \(\mathbf L=C_{\mathbf G}(\mathbf S)\).
The span is \(w\)-stable, so \(\mathbf L\) is an
\(F_w\)-stable Levi subgroup.
Its Weyl group \(\mathcal W_L\) is the pointwise stabilizer
of the sequence. In matrix terms the blocks are precisely
the coordinate sets on which all vectors of the sequence
have equal entries. The pairs with this exact sequence
are \((a w,\lambda)\), \(a\in\mathcal W_L\), since the
two operators must agree on the span. There are
\(|\mathcal W|/|\mathcal W_L|\) different sequences in the
orbit. Thus after division by \(|\mathcal W|\) the orbit
contribution is exactly the average over \(a\in\mathcal W_L\)
of the terms for \((aw,\lambda)\).

The point \(t=t_{\lambda,w}\) lies in \(\mathbf S\), since
the inverse of \(qw-1\) preserves the span, and it does
not change on replacing \(w\) by \(aw\). Thus
\(\mathbf L\subset\mathbf H=C_{\mathbf G}(t)\), with
\(\mathbf L=C_{\mathbf H}(\mathbf S)\). For each
\(a\in\mathcal W_L\) choose \(b_a\in\mathbf L\) with
\(b_a^{-1}F_w(b_a)=\dot a\), using Lang's theorem in the
connected group \(\mathbf L\). Conjugation by \(b_a\) takes
the \(F_{aw}\)-structure to the \(F_w\)-structure and fixes
\(t\). Thus the group \(H_t\) and the values \(\chi(tu)\)
in \eqref{eq:torusrestrlift} can be taken in one common
rational structure, with tori
\(\mathbf T_a'={}^{b_a}\mathbf T\subset\mathbf L\).

Apply \eqref{eq:torusrestrlift}. The signed average over
\(\mathcal W_L\) of the Green functions in \(\mathbf H\)
is the restriction to unipotents of
\[
       \epsilon_{\mathbf G}\epsilon_{\mathbf L}
         R_{\mathbf L}^{\mathbf H}(\St_{\mathbf L}).
\]
We give details to account for the signs and the possible
nonsplit Levi. Put \(R_a=R_{\mathbf T_a'}^{\mathbf L}(1)\)
and \(e_a=\epsilon_{\mathbf L}\epsilon_{\mathbf T_a'}\),
in the common \(F_w\)-structure. First
\[
       \frac1{|\mathcal W_L|}\sum_{a\in\mathcal W_L}e_a R_a
                 =\St_{\mathbf L}.
\]
This is also \cite[(7.14.2)]{DL}. To see the normalization
directly, the scalar product of \(R_a\) with \(\St_{\mathbf L}\)
is \(e_a\) by the Steinberg product formula
\(R_a\St_{\mathbf L}=e_a
 \Ind_{(\mathbf T_a')^{F_w}}^{\mathbf L^{F_w}}1\)
\cite[Proposition 7.3]{DL}. The average has norm one by
torus orthogonality \cite[Theorem 6.8]{DL}, in the form of
\cite[Proposition 2.6 and its proof]{GeckGuide}.
Explicitly \(\langle R_a,R_{a'}\rangle\) counts the
\(x\in\mathcal W_L\) with \(x a F_w(x)^{-1}=a'\).
Indeed the corresponding rational conjugators are
\(b_{a'}\dot x b_a^{-1}\) up to the rational torus.
For each \(a,x\) there is one \(a'\), with \(e_a=e_{a'}\).
Thus the squared norm of the average is one, as is its
pairing with the Steinberg character.

Now fix a parabolic \(\mathbf P\) of \(\mathbf H\) with Levi
\(\mathbf L\). This parabolic need not be \(F_w\)-stable.
For each \(a\), take a Borel \(\mathbf B_a\) of \(\mathbf L\)
containing \(\mathbf T_a'\). By transitivity of Lusztig
induction \cite[Proposition 11.5]{DM} for stable Levi
factors, applied to the nested parabolics
\(\mathbf B_a R_u(\mathbf P)\subseteq\mathbf P\) of \(\mathbf H\),
inducing \(R_a\) through this fixed \(\mathbf P\) gives
\(R_{\mathbf T_a'}^{\mathbf H}(1)\). Here \(R_u\) denotes
the unipotent radical.

For clarity, we verify the transitivity needed here directly.
Write \(F=F_w\) in this paragraph, \(U=R_u(\mathbf P)\),
\(V=R_u(\mathbf B_a)\) and \(\mathcal L(x)=x^{-1}F(x)\).
For a unipotent radical \(D_0\) in \(\mathbf J\), set
\[
  Y_{\mathbf J}(D_0)=
      \{x\in\mathbf J:\mathcal L(x)\in F(D_0)\}.
\]
Denote its alternating compactly supported cohomology over
\(\overline{\mathbb Q}_\nu\), for a prime \(\nu\ne p\), by
\(E_{\mathbf J}(D_0)\). This virtual bimodule has the left
action of \(\mathbf J^F\) and the right action of the fixed points
of the chosen stable Levi. For \(V\) in \(\mathbf L\) and \(UV\)
in \(\mathbf H\), taking invariants on the right under
\((\mathbf T_a')^F\) gives the respective torus inductions of
\(1\), by \cite[Definition 1.17 and \S1.20]{DL}.
Indeed the quotient by \(D_0\cap F(D_0)\) in that definition
has affine-space fibres. The intersection is a product as a variety
of the common root subgroups of the two unipotent radicals.
Passing to the quotient leaves the alternating character unchanged,
since the only fibre cohomology is the invariant top class in
even degree, with a Tate twist that does not affect the finite
group action.

Multiplication gives a finite \'etale \(\mathbf L^F\)-torsor
\[
 Y_{\mathbf H}(U)\times Y_{\mathbf L}(V)
       \longrightarrow Y_{\mathbf H}(UV),\qquad (x,y)\longmapsto xy.
\]
In fact \(\mathbf L\) normalizes \(F(U)\). Under
\((x,y)\mapsto(z,y)=(xy,y)\) the source is the pullback of the
Lang map of the connected group \(\mathbf L\) along
\(z\mapsto\operatorname{pr}_{F(V)}(\mathcal L(z))\),
where \(\operatorname{pr}_{F(V)}\) is the projection
\(F(U)F(V)\to F(V)\). This follows from
\(\mathcal L(xy)=y^{-1}\mathcal L(x)y\,\mathcal L(y)\),
and the inverse takes \(x=zy^{-1}\).
The group acts by \((x,y)\mapsto(xl^{-1},ly)\) for
\(l\in\mathbf L^F\). Taking invariants and using the K\"unneth
formula gives
\[
 E_{\mathbf H}(UV)=E_{\mathbf H}(U)
  \otimes_{\overline{\mathbb Q}_\nu[\mathbf L^F]} E_{\mathbf L}(V)
\]
in the group of virtual bimodules. Taking torus invariants
proves the required identity. In particular the first factor,
which acts on the signed average, is the same for every \(a\).

Torus induction is independent of the Borel by
\cite[Corollary 4.3]{DL}, and its unipotent
values are the required Green function. This proves the asserted
average, since \(\eta_{aw}=\epsilon_{\mathbf G}\epsilon_{\mathbf L}e_a\).
It is the restriction of a virtual character, so its values
and their complex conjugates are algebraic integers.
Grouping by \(H_t\)-classes now leaves only denominators
\[
     |C_{H_t}(u)|=|C_{\widetilde G}(tu)|
\]
multiplying values \(\chi(tu)\), by uniqueness of Jordan
decomposition.
Multiplication by \(MQ=|\widetilde G|\) in
\eqref{eq:dualaverage} expresses the trace of
\(Q Z_\Omega\) as the trace of an algebraic integer
combination of ordinary class sums, independent of \(\chi\).
Indeed the factor
\(|\widetilde G|/|C_{\widetilde G}(tu)|\) is the size of
the class of \(tu\), and the remaining coefficient is the
conjugate of the averaged Green function. The irreducible
traces separate central elements.
\end{proof}

\Needspace{6\baselineskip}
\stage{Relation to the extended pairing of Li and Shotton}
In fact \(QZ_\Omega\in Z(\ZZ\widetilde G)\).
Indeed each Green function here comes from a torus and is
integer-valued by \cite[p.~123]{DL} or
\cite[Remark 2.9]{GeckGuide}. Each signed
average in the proof is rational and an algebraic integer.
Alternatively, expanding the central idempotents and using
the regular character identity above gives the coefficient
of \(h\in\widetilde G\) in \(QZ_\Omega\) as
\[
 \frac{1}{|\mathcal W|}
 \sum_w\frac{\eta_w}{|T_w|}
 \sum_{\theta\in\Irr T_w} R_{T_w}^{\mathbf G}(\theta)(h^{-1})
           \sum_{\lambda\in\Omega}\theta(t_{\lambda,w}).
\]
This is the extended pairing
\(\widetilde\tau_{\mathbf G}(h^{-1},\pi_\Omega)\)
of \cite[(6.2)]{LiShotton}. Here \(\pi_\Omega\) is the
restriction to the finite dual group of the virtual algebraic
representation over \(\overline{\mathbb F}_p\) with formal
character \(f_\Omega\). This character lies in the integral
span of Schur characters after a determinant shift.
Indeed \cite[(7.5)]{LiShotton} sends this orbit sum on the
dual side to \(\sum_{\lambda\in\Omega}t_{\lambda,w}\)
on each torus, using \cite[(5.2.3)--(5.2.4)]{DL}
with our choice of duality. The assertion immediately before
\cite[(8.5)]{LiShotton} gives integrality because there are
no bad primes for type \(A\).

\subsection{Passing to the simple quotient}

We need two kinds of orbits. For all \(q,n\) take
the roots \(\Omega=\{e_i-e_j:i\ne j\}\) in the
standard coordinate basis of \(Y\). The function
\(f_\Omega\) is unchanged by a common scalar on
\(z_1,\ldots,z_n\), in particular by determinant twists.
Thus \(Z_\Omega\) is supported on \(\SL_n(q)\).
Indeed the group algebra action multiplying each
group element by its value under a determinant character
permutes the idempotents by those twists, so fixes this
element. The coefficient of any element of nontrivial
determinant must be zero by character separation.
The same integral class-sum conclusion therefore holds
on \(\SL_n(q)\), and on taking its image in \(G\).
Its scalar on an ordinary irreducible is read on any
general linear irreducible above it.

If \(H=1\), we can also take
\(\Omega=\{e_i:1\le i\le n\}\) or any nonzero integer
multiple of this orbit, using
\(G=\PGL_n(q)=\GL_n(q)/Z(\GL_n(q))\). Here the image
of \(Q Z_\Omega\) is integral directly. Read its
parameters on the inflation to \(\GL_n(q)\).
In both constructions the parameter of the trivial
character can be taken to be \((1,\ldots,1)\).

\begin{proposition}\label{thm:syloworbit}
Suppose a label \(i\) satisfies
\(\lambda_i(X_g)\equiv d_{X_g}\bmod R\OO\) for
every \(g\in G\), and \(p\nmid R\).
For \(u_i=(d_i)_p\), let
\(m_{i\rho}=[\chi_i:\rho]\rho(1)/d_i\).
For either allowed orbit above, the number
\[
 \Delta_\Omega=|\Omega|-\sum_\rho m_{i\rho} f_\Omega(z_\rho)
\quad\text{satisfies}\quad
                   u_i\Delta_\Omega/R\in\OO .
\]
Every constituent of \(\chi_i\) is unipotent if either
of the following holds.
\begin{enumerate}
\item \(R>n^2 u_i\).
\item \(H=1\) and \(R>2n u_i\).
\end{enumerate}
When \(H=1\), \(q\) is even and \(p\nmid d_i\),
it suffices to have \(R>3n/2\).
\end{proposition}
\begin{proof}
The ordinary scalar of a class sum on \(\rho\) has
weighted mean \(\lambda_i(X_g)\), by \eqref{eq:can}.
Thus Theorem~\ref{thm:sylowdual} on the quotient gives
\(Q\Delta_\Omega/R\in\OO\). Also \(d_i\Delta_\Omega\in\OO\).
Since \(d_i\mid D\) and \(D_p=Q\), the greatest common
divisor of \(Q\) and \(R d_i\) is \(u_i\). A B\'ezout
combination of the two integral quantities gives the
asserted divisibility.

For roots the contribution to the difference at one
parameter is \(n^2-|\sum_j z_j|^2\), between zero and
\(n^2\) at every embedding, and strictly positive if the
roots are not all equal. In case (1) any such contribution
would make every conjugate of the algebraic integer
\(1-u_i\Delta_\Omega/R\) strictly between zero and one.
The norm excludes this. Equal roots give unipotence
on restriction. For the natural orbit in case (2) the
conjugates of \(u_i\Delta_\Omega/R\) have absolute value
less than one. Thus the difference vanishes, forcing
each root in the average to be one.

For the sharper assertion use the natural orbit multiplied
by each positive integer \(j\). Denote the difference by
\(\Delta_j\), and let \(a\) be the least common multiple
of the orders of the roots occurring in these parameters.
For \(a\nmid j\) the algebraic integer \(1-\Delta_j/R\)
is a convex combination of roots of unity with positive
weight \(1-n/R\) at one and some weight at a different
root. All conjugates have modulus less than one, so
\(\Delta_j=R\). For \(a\mid j\) we have \(\Delta_j=0\). Averaging
the sums \(n-\Delta_j\) for \(1\le j\le a\) gives the
nonnegative mass at one, namely \(n-R+R/a\).
Thus \(a\le R/(R-n)<3\). The order is odd because
\(q\) is even. This forces \(a=1\).
\end{proof}

\section{Interpolation for prime lengths}
\label{sec:sylowendmoments}

First we give an elementary way of forcing one last
vanishing moment. We use the convention \(0^0=1\).

\begin{lemma}\label{lem:sylowendmoments}
Let \(r\ge3\) and \(d>0\) be integers.
Suppose \(y_0=a>0\), \(0\le y_i<a\) for \(1\le i<r\),
and \(y_*=0\) are integers, with integer weights
\(W_0=1,W_1,\ldots,W_{r-1},W_*\) satisfying
\((-1)^r W_*>0\). Write
\[
       M_j=\sum_{i=0}^{r-1} W_i y_i^j+W_* y_*^j ,
\]
using the constant function one at \(j=0\).
Assume \(M_0=\cdots=M_{r-2}=0\),
\(M_{r-1}\in d\ZZ_{\ge0}\) and \(a^{r-1}<d\).
Then \(M_{r-1}=0\), all \(r+1\) coordinates are
distinct and
\begin{equation}\label{eq:sylowendmoments}
    M_r=a\prod_{i=1}^{r-1}(a-y_i)
          =(-1)^r W_*\,a\prod_{i=1}^{r-1}y_i.
\end{equation}
\end{lemma}
\begin{proof}
The polynomial
\[
   P(T)=T\prod_{i=0}^{r-1}(T-y_i)
         \left(\frac{W_*}{T}
               +\sum_{i=0}^{r-1}\frac{W_i}{T-y_i}\right)
\]
has degree at most one and coefficient \(M_{r-1}\)
at \(T\). Indeed the expression in parentheses expands as
\(\sum_{j\ge0} M_j T^{-j-1}\) at infinity and the
prefactor is monic of degree \(r+1\). This computation
and the following evaluations allow repeated coordinates.
We have \(P(a)=a\prod_{i=1}^{r-1}(a-y_i)>0\) and
\(P(0)=(-1)^r W_* \prod_{i=0}^{r-1} y_i\ge0\).
Consequently
\[
      0\le M_{r-1}=\frac{P(a)-P(0)}a
                        \le a^{r-1}<d .
\]
Thus \(P\) is a nonzero constant, necessarily \(M_r\)
by the same expansion. A repeated coordinate would
be a zero of this constant polynomial. This proves
the lemma.
\end{proof}

\subsection{The arithmetic of the coordinates}

In the next lemma take any odd prime \(s\), any \(0\le l<s\)
and the notation of \eqref{eq:cycles} and \eqref{eq:primeR},
including \(h=(s,q-1)\) and \(R=T_s/h\).

\begin{lemma}\label{lem:sylowscale}
Take integer nodes \(y_*=0,\ y_0=a=h C_0\) and
\(s-1\) further integer nodes
\[
                 -a/q^s< y_i<a\qquad(1\le i<s).
\]
Give these nodes integral weights \(W_*=-B,\ W_0=1\),
\(W_i\equiv1\bmod R\) for \(1\le i<s\).
If \(h=s\) suppose also
\[
                s\nmid W_i\ \Longrightarrow\ s\mid y_i
                                      \quad(1\le i<s).
\]
If the moments \(M_0,\ldots,M_{s-1}\) vanish and
\(d\mid M_s\), then
\begin{equation}\label{eq:sylowscalenodes}
      \{y_i/h:0\le i<s\}
                     =\{C_0\}\cup\{q^{c-j}:j\in J\}.
\end{equation}
The weights are precisely the signed ordinary degrees
\(\varepsilon_j\rho_j(1)\) at these nodes, with the indexing
of Proposition~\ref{prop:ordinarydifference}.
\end{lemma}
\begin{proof}
\stage{The common scale}
Put \(Z_i=y_i/h\). The polynomial in the proof of
Lemma~\ref{lem:sylowendmoments} is already constant
here, by the moment hypothesis. Its value at the largest
coordinate is positive, so the coordinates are distinct.
Evaluation at zero gives
\begin{equation}\label{eq:sylowscale}
    m:=\frac{M_s}{h^s d}
       =\frac{C_0\prod_{i=1}^{s-1}(C_0-Z_i)}{d}
       =\frac{C_0\prod_{i=1}^{s-1} Z_i}{Q_0}.
\end{equation}
We prove \(m=1\). Its denominator divides \(h^s\)
by the first expression. If \(h=s\), then
\(\sum_{i=0}^{s-1} W_i=B\) and \(s\mid B\), so there
is some \(i>0\) with \(s\nmid W_i\). For this index
\(Z_i\) is integral. Since \(s\nmid Q_0\) in this case,
the last expression in \eqref{eq:sylowscale} bounds the
\(s\)-part of the denominator by \(s^{s-2}\). Combining
this with the first denominator bound gives, in both cases,
\[
                         h^{s-2} m\in\ZZ .
\]
It matters that at least one more position besides
the unit has integral coordinate after rescaling.

Modulo \(R\), the moment identities imply
\(\sum_i Z_i^j\equiv0\) for \(1\le j<s\).
Since the primes dividing \(R\) exceed \(s\),
Newton's identities and the root \(Z_0=C_0\) give
\[
          \prod_{i=0}^{s-1}(T-Z_i)\equiv T^s-C_0^s\pmod R .
\]
Here \(h\) is invertible modulo \(R\). Differentiate at \(C_0\) and multiply by \(C_0\).
Equation~\eqref{eq:sylowscale} gives \(m\equiv1\bmod R\),
because \(d\equiv s\equiv s C_0^s\bmod R\).

Since \((s-1)/2^s\le1/4\) and
\((1+q^{-s})^{s-1}\le\exp((s-1)/2^s)<4/3\),
we have
\[
            0<m<L^{-1}(1+q^{-s})^{s-1}<16/3 .
\]
If \(h=1\), then \(R\ge2s+1\ge7\), and integrality and
the congruence force \(m=1\). If \(h=s\), then \(q\ge s+1\)
and \(L>1-1/(q-1)\ge2/3\). Thus \(0<m<2\) and
\(R/h^{s-2}=T_s/s^{s-1}>1\). The integer
\(h^{s-2}(m-1)\) is divisible by \(R\) and has absolute
value less than \(R\), again proving \(m=1\).

\stage{Individual denominators}
The two product identities are now
\begin{equation}\label{eq:sylowscaleproducts}
       \prod_{i=1}^{s-1} Z_i=Q_0/C_0,\qquad
       \prod_{i=1}^{s-1}(C_0-Z_i)=B Q_0/C_0 .
\end{equation}
Write \(C_0=p^F\). Since \(h Z_i\) are nonzero integers,
we have \(Z_i=\delta_i p^{e_i} h^{b_i}\) with
\(\delta_i\in\{1,-1\},\ e_i\ge0,\ b_i\ge-1\),
and \(\sum_{i>0} b_i=0\), taking all \(b_i=0\)
when \(h=1\). If \(b_i=0\), then \(e_i<F\)
by the bounds on the coordinates.

Suppose some \(b_i\ne0\), so \(h=s\). Put
\(u=\operatorname{val}_s(q-1)>0\). The valuation at \(s\)
of the right side of the second identity is \((s-1)u\)
since \(s\) divides no member of \(J\).
Every \(b_i\ne0\) gives valuation \(\min(0,b_i)\le0\)
on the left. At least two \(b_i\) are nonzero, so some
index with \(b_i=0\) has
\(\operatorname{val}_s(C_0-Z_i)>u\).
The presence of these three indices implies \(s\ge5\).
Put \(e=F-e_i\) and take \(b=e\) if \(\delta_i=1\),
\(b=2e\) if \(\delta_i=-1\). Then
\[
    \operatorname{val}_s(p^b-1)>
                        \operatorname{val}_s(p^f-1).
\]
The lifting formula at the common order of \(p\)
modulo \(s\) gives
\(\operatorname{val}_s(b)>\operatorname{val}_s(f)\).
In particular \(s\mid b/\gcd(b,f)\).
By Zsigmondy's theorem \cite{Zsig} there is a prime
\(\ell\) with \(\operatorname{ord}_\ell(p)=b\),
since \(b\) is a multiple of a prime at least five,
excluding the exceptional exponents two and six.
It differs from \(s\) since \(b\nmid f\). It divides
\(p^e-\delta_i\), using \(p^e\equiv-1\bmod\ell\)
in the case of exact order \(2e\), hence divides \(C_0-Z_i\).
All denominators in \eqref{eq:sylowscaleproducts}
are powers of \(s\), so \(\ell\mid B\). Thus \(b\mid fj\)
for some \(j\in J\), contrary to \(s\nmid j\).
All \(b_i\) therefore vanish.

\stage{Signs and powers}
If \(Z_i<0\) then \(p^{e_i}<q^{c-s}\),
so \(e=F-e_i>sf\). Zsigmondy's theorem at \(2e>6\)
gives a prime of order \(2e\) on \(p\) dividing \(p^e+1\).
It must divide \(B\), impossible since \(2e>nf\)
and every \(fj\) for \(j\in J\) is at most \(nf\).

Consequently \(Z_i=p^{e_i}\), and by dividing the
two identities of \eqref{eq:sylowscaleproducts},
\[
        \prod_{i=1}^{s-1}(p^{F-e_i}-1)
                         =\prod_{j\in J}(p^{fj}-1).
\]
The exponents on either side are distinct, and their
sums are equal. Indeed
\(\sum_{i>0}e_i=F(s/2-1)\) by the first product, so
\[
 \sum_{i>0}(F-e_i)=sF/2=f\sum_{j\in J}j .
\]
Divide by the common power of \(p\) to compare products
of \(1-p^{-b}\).
If after cancelling common factors the smallest remaining
exponent is \(b\), its side is at most \(1-p^{-b}\)
and the other side is strictly larger, since the sum of
any finite set of distinct \(p^{-j}\) with \(j>b\)
is less than \(p^{-b}\). This proves
\eqref{eq:sylowscalenodes}.

After division of the nodes by \(h\), the ordinary
moments from Corollary~\ref{cor:ordinarymoments}
vanish in the same range, with the same weight \(-B\)
at zero. Vandermonde inversion on the remaining \(s\)
nodes identifies their weights.
\end{proof}

\begin{remark}\label{rem:h}
For later use, suppose \(W_i=c_i d_i\) with
\(c_i=\pm1\) and \(y_i=(\lambda_i(X)-b)/R\)
at the constant positions, using \eqref{eq:centerb}.
Then \(W_i\equiv1\bmod R\) by \eqref{eq:sylowLevicong}.
If \(h=s\), then \(q\equiv1\bmod s\) implies
\(s\mid d_X,b\) because \(T_l\equiv T_n\bmod s\).
Since \(s\nmid R\) and \(\chi_i(u)\) is an integer
by the rationality from \(U\)-averaging and ordinary
integrality, \eqref{eq:can} gives \(s\mid y_i\) whenever
\(s\nmid W_i\). Thus the two arithmetic hypotheses
on the weights in Lemma~\ref{lem:sylowscale} are automatic.
\end{remark}

\section{When the odd long length is prime}
\label{sec:sylowAprime}

\begin{theorem}\label{thm:sylowAprime}
The main theorem holds if one of \(n,n-1\) is an odd prime.
\end{theorem}
\begin{proof}
Assume the center is simple. Write \(s\) for the prime
and \(l=n-s\in\{0,1\}\). Use \eqref{eq:cycles} and
\eqref{eq:primeR}, so in particular \(Q_0=Q\), and
take the cyclic torus of Lemma~\ref{lem:cycle}.
In this proof denote the shift in \eqref{eq:combinedshape}
by \(b'\), reserving \(b=A T_l-t<0\) for \eqref{eq:centerb}.
Use Proposition~\ref{prop:longmom} with \(b_0=-b\).
The nodes and the maximum are
\[
             y_i=\frac{\lambda_i(X)-b}{R},\qquad
                        y_0=a=h C_0 .
\]
These are integers, including the common varying node
\(y_*\), by rationality and the proposition.
Only the unit has value \(a\) by Lemma~\ref{lem:strict}.
Also \(y_i\ge0\) for \(l=0\) and
\[
             y_i\ge-\frac{A T_l}{R}
                    =-a\frac{1-q^{-l}}{q^s-1}>-a/q^s
\]
in both cases, by \eqref{eq:sylowAprimebound}.

\stage{Initial moments}
All moments \(M_j\) of \eqref{eq:longmom} are nonnegative
integers divisible by \(d\), since \(X-b\mathbf1\) has
nonnegative coefficients and the spectral real parts in
Proposition~\ref{prop:positive} are nonnegative.
Both \(M_0\) and \(M_1\) vanish, by degree zero and
Lemma~\ref{lem:collapsed}. For \(l=0\),
\[
        a^{s-1}/d=(h/q)^{s-1}/L<1 ,
\]
since \(h\le q-1\) and \(L=\prod_{j=1}^{s-1}(1-q^{-j})
>(1-1/q)^{s-1}\).
For \(s\ge5\) we have \(a\ge2^{s-1}>2s\), so the
moments vanish through \(s-2\) by \eqref{eq:longmom}.
For \(s=3\) this follows from \(M_1=0\) already.
For \(l=1\),
\[
         2s\,a^{s-1}/d<
                4s(h/q)^{s-1}/q^2<1 .
\]
Indeed \(4s<2^{s+1}\) when \(h=1\), and
\(4s<(s+1)^2\le q^2\) when \(h=s\). This gives
vanishing through \(s-1\).

\stage{A lower bound for individual dimensions}
We shall use Corollary~\ref{cor:individual} once the
shift \(b'\) in \eqref{eq:combinedshape} is zero.
Its numerical hypotheses hold. Indeed \(C_0\ge2^{s-1}\),
\(R<2C_0\), \(d>C_0^s/4\ge 2s\), and thus
\[
  \frac{R(d/(2s))^{1/s}}{d}
                 <\frac{8}{C_0^{s-2}(8s)^{1/s}}<1.
\]
For the last inequality \(s=3\) gives denominator
at least \(4\sqrt[3]{24}\), and \(s\ge5\) is immediate.

\stage{Constant degrees when \(l=0\)}
We prove \(p\mid d_i\) at all nonunit constant positions.
Suppose instead \(p\nmid d_i\). As \(b=-t\), we have
\(y_i=h A f_U(\chi_i)\). Thus \(A\mid d_i y_i\), and
\(A\mid y_i\) since \(A\) is a power of \(p\).
The label is noncanonical by Theorem~\ref{thm:heightzero}.
Thus \(\chi_i\) contains no trivial character and
\eqref{eq:linearratios} implies \(y_i<A\). Consequently
\(y_i=0\), and no constituent can be unipotent, since every
unipotent has nonzero \(U\)-invariants by \eqref{eq:contsum}.

By Lemma~\ref{lem:sylowLevipair}, for every index
\(\alpha\),
\[
            c_i=\langle\chi_i,R^0-\varrho_\alpha\rangle
                         =-[\chi_i:\varrho_\alpha].
\]
These distinct characters give \(d_i\ge N |c_i|B\)
with \(N\ge2\). On the other hand, an active label
\(J'\) of degree \(d\) exists at each auxiliary prime
by Theorem~\ref{thm:torus}. Since
\(\lambda_{J'}(i)=c_i\) by Corollary~\ref{cor:congr},
symmetry and integrality imply \(d_i\mid c_i d\).
Thus \(d_i\le |c_i| B\), a contradiction.

\stage{Constant degrees when \(l=1\)}
The vanishing through \(s-1\) implies at least \(s+1\)
distinct nodes, by Vandermonde inversion and the unique
maximum of weight one. Since
\(\sum_{i\in I}c_i^2\le s\), there are exactly \(s\)
constant rows, each with \(c_i=\pm1\). Equality of norms
in \eqref{eq:combinedshape} forces \(b'=0\), except
possibly \(N=2,b'=-1\), in which case interchanging
the varying indices and reversing the sign makes \(b'=0\).

Suppose \(p\nmid d_i\) for a nonunit constant row.
Apply Proposition~\ref{thm:syloworbit} with
\eqref{eq:sylowLevicong}. If \(H=1\), then \(q\) is
even since \(n=s+1\) is even, and
\(R\ge2s+1>3n/2\). If \(H>1\) and \(R>n^2\), use
the orbit of roots. In both cases all constituents must
be unipotent. They are nontrivial and have degrees
divisible by \(p\), a contradiction.

It remains to consider \(H>1,\ R\le n^2\).
Then \(q\ge3\). If \(h=s\), the equality \(q=s+1\)
would give \(H=1\), so \(q\ge2s+1\). This would give
\(R>(2s+1)^{s-1}/s>(s+1)^2\). The latter inequality
holds for \(s=3\) and follows for \(s\ge5\) already
from the fourth power. Thus \(h=1\) and
\(3^{s-1}\le q^{s-1}<R\le(s+1)^2\).
Since \(3^{s-1}>(s+1)^2\) for \(s\ge5\), we have
\(s=3\) and \(2s=s(s+1)/2\).

As in the case \(l=0\), \(d_i\mid c_i d\), hence
\(d_i\mid B\). Since \(d_i\equiv c_i\bmod R\) and
\(B\equiv s\bmod R\), the positive integer \(B/d_i\)
is congruent to \(\pm s\bmod R\) and is at least \(s\),
since \(R\ge 2s+1\).
But Corollary~\ref{cor:individual} gives
\[
 d_i\ge R(d/(2s))^{1/s}
            >q^{2s}/(4s)^{1/s}=Q/(4s)^{1/s}>B/s
\]
using \(L>1/2,\ B<Q\), and \(4s<s^s\).
This finishes the proof of the constant degree condition.

\stage{Interpolation and contradiction}
Theorems~\ref{thm:torus} and \ref{thm:sylowLevilifts},
with Proposition~\ref{prop:ordinarydifference}, now give
\(b'=0,\ W_*=-B,\ y_*=0,\ \sum_I c_i^2=s\) in the
indexing by the individual lifts. Indeed the ordinary
scalar of each \(\varrho_\alpha\) is \(b\).
For \(l=0\) vanishing through \(s-2\) implies
\(|I|\ge s-1\) by the same Vandermonde argument.
The sum of squares forces \(|I|=s\) with all
\(c_i=\pm1\), since a square bigger than one is at
least four. Lemma~\ref{lem:sylowendmoments} gives
the last vanishing \(M_{s-1}=0\) for \(l=0\), already
known for \(l=1\).

Lemma~\ref{lem:sylowscale} and Remark~\ref{rem:h}
identify the nodes and signed degrees. At the largest
nonunit node \(i\), the absolute degree is, respectively,
\[
       d_i=
       \begin{cases}
         t-1 & l=0,\\[2pt]
         t(q^s-q^2)/(q^2-1)& l=1 .
       \end{cases}
\]
Indeed these are the degrees of \((n-1,1)\) and
\((n-2,2)\) by \eqref{eq:green}, or by subtracting
the permutation characters on lines and planes via Pieri.
In either case Corollary~\ref{cor:individual} gives
\(d_i>R C_0/(8s)^{1/s}\).
For \(l=0\), \(t=hR\) and
\(C_0/h\ge q^2/(q-1)\ge4>(8s)^{1/s}\).
For \(l=1\),
\[
       \frac{t(q^s-q^2)}{q^2-1}
            <\frac{h R C_0}{q^2-1}
            \le\frac{R C_0}{q+1}
            <\frac{R C_0}{(8s)^{1/s}},
\]
where the first inequality follows from
\(t=qT_s+1\) and \(q^3 T_s>q^s-q^2\). The last uses
\(8s<3^s\) for \(s\ge3\).
Both contradictions prove that the center is not simple.
Use Proposition~\ref{prop:braidend}.
\end{proof}

\section{An evaluation on the complementary space}
\label{sec:planes}

We have finished the prime case. For an odd composite long
length the natural dimension is at least nine. The next
argument gives an exact value of \(\chi_X\) on the shorter
cycles that we will use in that range.

\begin{theorem}\label{thm:planes}
If \(n\ge9\) there is an actual character \(W\) of
\(G_2=\GL_2(q)\) of degree \(q^2-1\) such that
the restriction of \(h_{n-2}*W\) to \(\SL_n(q)\) is the
inflation of \(\chi_X\).
Consequently if \(s>n/2\), \(l=n-s\ge2\) and \(x\)
acts irreducibly on the \(s\)-space and trivially on
the complement in \(\SL_n(q)\), then
\begin{equation}\label{eq:planevalue}
                 \chi_X(\bar x)=n_u:=T_l(q^{l-1}-1).
\end{equation}
Here \(\bar x\) denotes the image in \(G\).
\end{theorem}
\begin{proof}
\stage{The degree bound}
Choose a general linear irreducible above each constituent
of \(\chi_X\). Its degree is at most \(H d_X<2H q^{2n-2}\).
Indeed one can extend the constituent trivially over the
scalar group, since the intersection acts trivially, and
induce across index \(H\). Choose the irreducible from this
induction. By \eqref{eq:green} its degree is
strictly greater than \(q^e/4\), where
\[
            e=\binom n2-\sum_{\alpha,i} d_\alpha
                                \binom{\lambda_{\alpha i}}2 .
\]
This follows by taking the leading power of \(q\), using
\(\prod_{j=1}^n(1-q^{-j})>1/4\) and dropping the denominator
factors \(1-q^{-a}\). For the exponent, the sum of the
hook lengths is the number of boxes plus the sum of the
arm and leg lengths.

Repeat each row \(d_\alpha\) times. If all lengths are
at most \(n-4\), concentrating them at \(n-4,4\) gives
\(e\ge4n-16\). This contradicts the upper bound since
\(q^{2n-14}\ge q^4>8(q-1)\ge8H\).
If the longest row has length \(n-3\), it is unique and
its datum is linear. No nonidentity determinant twist
can fix this datum, so the restriction is irreducible
and its degree is less than \(2q^{2n-2}\). Now
\(e\ge3n-9\). The last two boxes in this row have
hook lengths one and two, since the remaining total
size is three. Cancelling those two factors leaves
\(\prod_{j=3}^n(1-q^{-j})>3/4\) in the numerator of the
normalized degree. The lower bound thus becomes
\(3q^{3n-9}/4>2q^{2n-2}\), since \(q^{n-7}\ge4\).
This is a contradiction.

Thus there is a unique long row of length \(n-j\)
with \(0\le j\le2\). We may twist its datum to the
trivial one, again with irreducible restriction.
Delete this first row and let the remaining data give
a rank \(j\) character \(V_j\). In \(h_{n-j}*V_j\)
the original irreducible occurs once and every other
term has a longer first row. Indeed a horizontal strip
of length \(n-j\) requires at least that many columns.
With exactly that number each column gains one box,
recovering the original diagram. Subtracting in order
of increasing first row now writes
\begin{equation}\label{eq:twoplane}
       \chi_X=h_{n-2}*W+h_{n-1}*B'+a h_n
\end{equation}
on the special linear group, with \(B'\) a virtual
character of \(G_1\) and \(a\in\ZZ\). At the first step
the rank two tail characters enter with their original
nonnegative multiplicities, and no later step changes
them. This proves that \(W\) is actual. Each tail character
has trivial action of the scalar kernel. Indeed a scalar
\(z\in Z(\SL_n(q))\) acts on the whole induction by
the scalar of the tail at \(z I_j\), since the other
factor is trivial. This must agree with its action on
the original constituent.

\stage{Two vanishing evaluations}
For \(j=n,n-1\) choose a prime \(\ell\) of order
\(j\) on \(q\) by \cite{Zsig}. The multiplication
torus of that length, with the scalar quotient and
a determinant correction on a spare line if present,
is cyclic. It contains a Sylow subgroup \(P_\ell\) and
equals \(C_G(x)\) for every \(1\ne x\in P_\ell\). This is the centralizer
calculation of Lemma~\ref{lem:cycle}, independent of
the parity of \(j\).

Since \(d_X=t(A-1)\) contains the full \(\ell\)-part
of \(D\) for either choice, \(S e_X=S_{\ell'}e_X\)
by Lemma~\ref{lem:local}. For \(1\ne x\in P_\ell\),
the \(S_{\ell'}\)-block at \(X_x\) contains all the
canonical \(X_{xz}\) with \(z\) in the complementary
factor of that torus, and no other canonical labels,
by Theorem~\ref{thm:hall}. In particular it misses \(X\).
It follows from \eqref{eq:can} that \(\chi_X(xz)=0\)
on every element of the torus with nontrivial
\(\ell\)-part.

For \(j=n\) there is no invariant line or plane, so
\eqref{eq:twoplane} gives \(a=0\). For \(j=n-1\)
there is no invariant plane and just one invariant
line. The eigenvalue on this line can be prescribed
arbitrarily in \(\mathbb F_q^\times\), by norm
surjectivity on the prime-to-\(\ell\) part of the field
group. Indeed the norm kills the Sylow \(\ell\)-subgroup,
so the nontrivial \(\ell\)-part can be kept fixed while
the norm varies. Hence \(B'\) vanishes identically. Here
we have placed the smaller space on the subspace
side of the induction formula, by commutativity of
the characteristic map.

There are \(t(A-1)/(q^2-1)\) planes in dimension \(n\),
so \(W(1)=q^2-1\). For \(x\) as in the statement,
the invariant planes are precisely those in the
complement. There are \(T_l(q^{l-1}-1)/(q^2-1)\)
of them, each contributing \(W(1)\). This gives
\eqref{eq:planevalue}.
\end{proof}

\section{Shorter prime cycles and two additional evaluations}
\label{sec:sylowLeviValues}

Take \(n\ge9\) and a prime \(n/2<s\le n-2\).
Thus \(s\ge5\) and \(2\le l=n-s<s\). We use
\eqref{eq:cycles}, \eqref{eq:primeR} and \eqref{eq:centerb}.
Here \(R=T_s/h\), \(h=(s,q-1)\), \(b=A T_l-t>0\)
and \(d_X-b=T_s C_0\). Write
\[
                      a=h C_0,\qquad
                 \frac{d_X-b}{R}=a .
\]
The determinant-one preimage of \(T\) maps onto \(G_l\)
as in Lemma~\ref{lem:cycle}. We will use the resulting
conjugation action on complementary unipotents. The
ordinary pairing of
Lemma~\ref{lem:sylowLevipair} remains available, although
we have yet to establish an ordinary image for the constant
part of a column.

\begin{theorem}\label{thm:sylowALevi}
The conclusion \eqref{eq:sylowLevilift} holds for these
shorter cycles. Writing \(C=\sum_{i\in I}c_i e_i\), we have
\[
        V_\alpha=C-e_{Y_\alpha},\qquad
        \chi_{Y_\alpha}=\varrho_\alpha,\qquad
              \deg C=B,\qquad \lambda_{Y_\alpha}(X)=b .
\]
Every \(f^\ell_{a',t'}\) with \(t'\) of order \(\ell\)
and \(a'\ne0\bmod R_\ell\) is a positive position of degree \(d\).
\end{theorem}
\begin{proof}
We check the constant degree condition.
For \(H=1\) we have \(R>2n\). For \(H>1\) we have
\(R>n^2\). Indeed if \(h=s\) then \(q\ge s+1\) and
\[
           R>(s+1)^{s-1}/s>(2s-1)^2 .
\]
If \(h=1,\ H>1\) use \(q\ge3\) and
\((3^s-1)/2>(2s-1)^2\). Otherwise \(2^s-1>2(2s-1)\)
suffices. At \(s=5\) the three left sides are
\(6^4/5,121,31\), respectively. At each increment their
ratios are greater than two, while the right sides
increase by a factor less than two.
For a nonunit constant row of degree prime to \(p\),
Proposition~\ref{thm:syloworbit} and \eqref{eq:sylowLevicong}
would now force only unipotent constituents. None is trivial
by Theorem~\ref{thm:heightzero}, so their degrees are
divisible by \(q\), a contradiction.

Also \(Q_0=q^{cs/2}>2s(1+q^{s/2})\), since \(c\ge s+3\)
gives \(Q_0/q^{s/2}\ge 2^{(s+2)s/2}>4s\) for \(s\ge5\).
Since \(\ell\le R<q^s\),
\eqref{eq:largeq0} holds. Use Proposition~\ref{prop:ordinarydifference}
and Theorem~\ref{thm:sylowLevilifts}. The last assertion
follows from \eqref{eq:layerdeg} with \(A_\beta=1\).
\end{proof}

\subsection{Counting the nodes before exact vanishing}

Use the weights and nodes
\begin{equation}\label{eq:shortnodes}
   W_i=c_i d_i,\qquad y_i=(\lambda_i(X)-b)/R
       \quad(i\in I),\qquad W_*=-B,\quad y_*=0 .
\end{equation}
The position \(*\) denotes any specified \(Y_\alpha\).
For a polynomial \(P\) write
\[
       \mathcal L(P)=\sum_{i\in I}W_i P(y_i)-B P(0),
                          \qquad M_j=\mathcal L(T^j).
\]
The indeterminate \(T\) here and below is distinct from
the centralizer, and \(M_0=0\) by the degree equation.

\begin{proposition}\label{thm:sylowALevigaps}
There are \(s\) constant positions, each with
\(c_i=\pm1\). All \(s+1\) nodes are distinct integers,
with \(y_0=a\) and
\begin{equation}\label{eq:shortbounds}
                 -a/q^s<y_i<a/q\qquad(0\ne i\in I).
\end{equation}
One has
\begin{align}
 d&\mid\mathcal L(P)\qquad(P\in\ZZ[T]),\label{eq:sylowALevimom}\\
 m_0&:=\frac{a\prod_{i\in I\setminus\{0\}}(a-y_i)}{d}
          \in\ZZ_{>0},\qquad m_0<2h^s .
                                         \label{eq:sylowALevim}
\end{align}
For any central simple \(Z\),
\begin{align}
 a&\mid m_0(d_Z-\lambda_{Y_\alpha}(Z)),\label{eq:sylowALeviY}\\
 a-y_i&\mid m_0(d_Z-\lambda_i(Z))
         \quad(0\ne i\in I) . \label{eq:sylowALevii}
\end{align}
\end{proposition}
\begin{proof}
Integrality follows from \eqref{eq:sylowLevicong} and
\eqref{eq:sylowAprimebound}. The lower bound is
\(-A T_l/R=-a(1-q^{-l})/(q^s-1)>-a/q^s\).
There is no trivial constituent, so
\eqref{eq:linearratios} gives
\(\lambda_i(X)\le d_X(A-1)/(qA-1)<d_X/q\).
Since \(b>0\), this gives \(y_i<a/q\).
By Proposition~\ref{thm:sylowLeviwhole} applied to
\(P((X-b\mathbf1)/R)\), after clearing denominators
prime to \(d\), we get \eqref{eq:sylowALevimom}.
The divisibility still holds on multiplying the summand
at each position by its eigenvalue on a second test \(Z\),
using \(Y_\alpha\) at \(*\).

Take \(P\) monic with simple roots all the distinct nodes
other than \(a\). Then \(d\mid P(a)\). If it has at most
\(s-1\) roots,
\[
          0<\frac{P(a)}d\le
            \frac{h^{s-1}(1+q^{-s})^{s-1}}{C_0 L}<1
\]
since \(L>3/4,\ (1+q^{-s})^{s-1}<4/3\), and
\(h^{s-1}/C_0<q^{-2l}\). This is impossible.
Since \(\sum c_i^2=s\), this proves the count, the signs
and distinctness. Using the actual product gives
\(0<m_0\le h^s L^{-1}(1+q^{-s})^{s-1}<2h^s\).
Finally omit the root \(y_j\) of \(P\) for a specified
nonunit position and take the second test
\(Z-\lambda_j(Z)\mathbf1\). Only the unit contributes.
Thus \(d\) divides \(m_0 d(d_Z-\lambda_j(Z))/(a-y_j)\),
which proves the remaining assertions.
\end{proof}

\subsection{The displacement}

Write \(n_u=T_l(q^{l-1}-1)\) as in \eqref{eq:planevalue}.
Put
\begin{equation}\label{eq:shift}
 z=\frac{n_u-b}{R}=h q^{l-1}(q+1-q^l),\qquad
 \Delta=\frac{d_X}{R d}\big(\chi_C(u)-\varrho_\alpha(u)\big),
                   \qquad z'=z-\Delta .
\end{equation}
These numbers are independent of \(\alpha\), since
\(\kappa_{\varrho_\alpha}=b\) and \(\varrho_\alpha(1)=B\).
The formula for \(z\) follows by substitution.

\begin{theorem}\label{thm:sylowLevierror}
One has \(q^{l-1}n_u\mid\Delta\).
The functional
\[
        \mathcal M(P)=\mathcal L(P)+d\big(P(z')-P(z)\big)
\]
satisfies
\begin{equation}\label{eq:sylowLevierror}
 \mathcal M(T^j)=0\quad(0\le j<s),\qquad
 |\mathcal M(T^j)|\le 4s\,\gamma^j\quad(j\ge0),
                \qquad \gamma=\frac{d_X+b}{R}.
\end{equation}
Both \(z,z'\) lie strictly between \(-a/q^s\) and \(a/q\).
\end{theorem}
\begin{proof}
The first moment is \(M_1=d\Delta\) by \eqref{eq:can}
and \(M_0=0\), so \(\Delta\) is an integer by
\eqref{eq:sylowALevimom}. Fix an auxiliary prime \(\ell\)
and an element \(t'\in P_\ell\) of order \(\ell\).
For every \(a'\ne0\bmod R_\ell\), the positive label
\(J_{a'}=f^\ell_{a',t'}\) has degree \(d\). By
\eqref{eq:layerforget} and \eqref{eq:planevalue},
\begin{align}
  \chi_{J_{a'}}&=\chi_{X_{t'}}-\chi_C+\varrho_{\ell,a'},
                                            \label{eq:Jforget}\\
       \lambda_{J_{a'}}(X)&=n_u-R\Delta,\qquad
       \lambda_{X_{t'}}(X)=n_u .             \label{eq:Jscalar}
\end{align}
For the last equality use \(\lambda_{X_{t'}}(X)=\chi_X(t')\).
The lower bounds on \(z,z'\) follow as for \eqref{eq:shortbounds}.
The upper bound for \(z\) follows from \(z<0\). For \(z'\)
take \(a'\) prime to \(\ell\), so \(J_{a'}\) has nontrivial
local twist and its character has no trivial constituent.

\stage{A trace on the Sylow subgroup}
Keep \(a'\) prime to \(\ell\). We claim that
\begin{equation}\label{eq:sylowLeviRonly}
        \chi_{J_{a'}}(x)=
               \sum_{\gamma'\in\Gamma_\ell}\xi_\ell(x)^{a'\gamma'}
                            \qquad(1\ne x\in P_\ell).
\end{equation}
Let \(|x|=\ell^j\). The left side equals
\(\lambda_{J_{a'}}(X_x)\) by symmetry and the equal
degrees. By Theorem~\ref{thm:digits} and \eqref{eq:dgtest}
it is a rational linear combination of orbit sums with
indices in \(a'\Gamma_\ell\) modulo \(\ell\), the
coefficients summing to one. Indeed the first digit set
of \(J_{a'}\) is the set for the pair whose first entry is
\(a'\), and this set is preserved by \(S_{\ell'}\).
This proves the assertion
for \(j=1\). For \(j>1\) the difference between the two
sides is independent of \(a'\) by \eqref{eq:Jforget}
and the regular field-block value of \(\varrho_{\ell,a'}\)
on \(x\). Put \(\omega=\xi_\ell(x)\).
The powers \(1,\omega,\ldots,\omega^{\ell-1}\)
are independent over \(\mathbb Q(\omega^\ell)\).
For each \(a'\) the difference lies in the span of the
powers from its orbit modulo \(\ell\). Two disjoint
orbits exist since \((\ell-1)/s\ge2\). Their spans
intersect trivially, proving the claim.

Place \(u\) on the complementary \(l\)-space.
The \(\ell\)-section of \(u\) consists of its class and
the classes of \(xu\), one per nonidentity orbit of
\(P_\ell\). Indeed \(P_\ell\) is Sylow also in \(C_G(u)\).
Every field automorphism in the normalizer action is
realized there by correcting the determinant on the field
block, without changing the complement. Thus the fusion
of elements of \(P_\ell\) in \(C_G(u)\) and in \(G\) agrees.

We have \(C_G(xu)=C_T(u)\), by separating the commuting
parts of coprime order. As shown in Lemma~\ref{lem:cycle},
the image of \(\{1\}\times\SL_l(q)\) in \(T\) is a copy
of \(\SL_l(q)\) on which \(T\) realizes conjugation by
every element of \(G_l\). In particular the \(T\)-orbit
of \(u\) consists of all complementary transvections, even
when \(l=2\). There are \(n_u\) by the rank-one count.
Hence the class of \(xu\) has size \(d n_u\).
The canonical sum of the section of \(u\) is fixed by
\(W\). Its \(S\)-image is therefore its \(V\)-image, which
has trivial local twist. Its entry at the active label
\(J_{a'}\) vanishes. By \eqref{eq:can} we get
\begin{equation}\label{eq:shortsection}
 n_u-R\Delta=\frac{d_X}{d}\chi_{J_{a'}}(u)
             =-n_u\sum_{[x]\ne[1]}\chi_{J_{a'}}(xu).
\end{equation}
Now take a line radical \(U_l\) on the complementary
space, of order \(q^{l-1}\), choosing the line so \(u\in U_l\).
All nonidentity elements are conjugate in \(T\), which
centralizes \(x\). Writing \(J=J_{a'}\), the trace of \(x\)
on the \(U_l\)-fixed space of the ordinary representation
with character \(\chi_J\) is
\[
      \frac{\chi_J(x)+(q^{l-1}-1)\chi_J(xu)}{q^{l-1}} .
\]
This is an algebraic integer, so
\[
        \chi_{J_{a'}}(xu)\equiv\chi_{J_{a'}}(x)
                                         \pmod{q^{l-1}\OO}.
\]
The sum over nonidentity orbits on the right is \(-1\)
by \eqref{eq:sylowLeviRonly}. Equation~\eqref{eq:shortsection}
gives \(n_u q^{l-1}\mid R\Delta\). Each prime of \(R\)
has order \(s>l\) on \(q\), hence \((R,n_u q)=1\),
proving the divisibility for \(\Delta\).

\stage{A bound for every moment}
Now take \(a'\) of additive order \(\ell\). The label
\(J_{a'}\) may be inactive, but \eqref{eq:Jscalar}
still holds. Use the difference
\(E=V^\ell_{a'}+e_{J_{a'}}-e_{X_{t'}}\) of
Proposition~\ref{thm:layerdifference}. By symmetry,
\[
 R^j\mathcal M(T^j)
       =\sum_L [(X-b\mathbf1)^j:L]\,d_L\,\lambda_L(E),
\]
with signed fusion coefficients. By \eqref{eq:sylowLeviRh}
the absolute value is at most \(4s(d_X+b)^j\),
using the binomial expansion. This proves the bound for
every \(j\). By \eqref{eq:sylowALevimom} the integral
moments \(\mathcal M(T^j)\) are multiples of \(d\).
Since \(0<b/(T_s C_0)<1/(q^s-1)\) by \(b<A T_l\),
the ratio of the bound to \(d\) for \(0\le j<s\)
is at most
\[
   \frac{4s h^{s-1}}{C_0 L}
       \left(1+\frac{2}{q^s-1}\right)^{s-1}<1 .
\]
Indeed the last power is below \(4/3\), since
\(2(s-1)/(2^s-1)\le8/31<5/18<\log(4/3)\).
As \(L>3/4\) the ratio is less than
\(64s h^{s-1}/(9 C_0)\). For \(h=1\) use
\(C_0\ge2^{s+3}\), and for \(h=s\) use
\(C_0/h^{s-1}>q^4,\ q\ge s+1\).
This proves \eqref{eq:sylowLevierror}.
\end{proof}

\section{Eliminating the displacement}
\label{sec:sylowLeviCancel}

Continue with the hypotheses and notation of
Section~\ref{sec:sylowLeviValues}. We use an upper bound
at each of \(z,z'\) and the divisibility of their difference.

\begin{lemma}\label{lem:sylowLevicost}
Suppose \(\Delta\ne0\). For \(w=z,z'\) set
\[
     P_w=\prod_{i\in I\setminus\{0\}}\max(1,|w-y_i|).
\]
Then
\begin{equation}\label{eq:sylowLevicost}
                \frac{|w\Delta|P_w}{a h^s}<8s^2 .
\end{equation}
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:sylowLevierror} the corrected
functional vanishes on polynomials of degree less than
\(s\), with the bound \(4s\gamma^j\) on every monomial.
We have
\[
      a\le\gamma<a(1+2/(q^s-1)),\quad
      \gamma/a<11/10,\quad (\gamma/a)^s<3/2 ,
\]
using \(s\ge5\) and \(2s/(2^s-1)\le10/31<\log(3/2)\).

For \(i\ne0\) in \(I\) we have
\(-a/q^s<y_i<a/q\). This follows from
\eqref{eq:shortbounds}, and the same holds for \(z,z'\)
by Theorem~\ref{thm:sylowLevierror}.
In particular neither point is \(a\).
Furthermore \(d_i\mid d\), \(c_i d_i\equiv1\bmod R\)
and \(d\equiv s\bmod R\). Thus \(d/(c_i d_i)\)
is an integer congruent to \(s\bmod R\), and
\(d_i\le d/s\) since \(R\ge2s+1\).

We may take \(w\ne0\). Write \(w'\) for the other
additional point. Use
\[
      P(T)=T(T-w')\prod_{\substack{i\ne0\\y_i\ne w}}(T-y_i).
\]
The product runs over the nonunit constant positions.
This polynomial has degree \(s+1\), or \(s\) if there
is a coincidence. Its evaluation at \(w\) has absolute
value \(|w\Delta|P_w\), since all nonzero distances
between these integral nodes are at least one. Its net
weight is \(\pm d\), possibly augmented by a single
\(c_i d_i\) of absolute value at most \(d/s\). Hence even
at a coincidence its absolute weight is at least \(d(1-1/s)\).
The only other possible contribution is at \(a\), where
\[
    |P(a)|\le m_0d\,|a-w'|<4h^s d a .
\]
Indeed removing any factor \(a-y_i\) from the unit
product can only decrease it. If the degree is \(s+1\),
the coefficient of \(T^s\) has absolute value at most
\(s a/q\), since the roots other than the prescribed zero
have absolute value below \(a/q\). All lower degrees give
zero. Thus
\[
     |\mathcal M(P)|\le4s\gamma^s(\gamma+s a/q).
\]
If the degree is \(s\), \(4s\gamma^s\) alone suffices.
Since \(d=(a/h)^s L\) and \(L>3/4\), the left side
of \eqref{eq:sylowLevicost} is bounded above by
\[
        \frac{s}{s-1}\left(4+8s(11/10+s/2)\right)<8s^2 ,
\]
as claimed.
\end{proof}

\begin{theorem}\label{thm:sylowLeviCancel}
For every prime \(n/2<s\le n-2\) and every \(n\ge9\),
\[
              \Delta=0,\qquad M_j=0\quad(0\le j<s).
\]
The constant nodes \(y_i/h\) and weights \(c_i d_i\)
are the numbers \(q^{c-j}\) and signed degrees
\(\varepsilon_j\rho_j(1)\) of Proposition~\ref{prop:ordinarydifference}.
\end{theorem}
\begin{proof}
Suppose \(\Delta\ne0\) and put \(D_1=|\Delta|\).
We first use both inequalities \eqref{eq:sylowLevicost}
together. For \(l\ge3\),
\[
 D_1\ge q^{l-1}n_u\ge q^{3l-3},\qquad
     \tfrac12h q^{2l-1}\le |z|<h q^{2l-1}
                      \le (1-1/q)D_1 .
\]
For the estimate on \(n_u\), use
\((1+1/q)(1-q^{1-l})\ge1\).
Thus \(|z'|\ge D_1/q\). For each integral \(y_i\)
the two distances to \(z,z'\), each raised to one
if zero, have product at least \(D_1-1\).
Indeed when both are positive integers their product
is at least their sum minus one. Consequently
\(P_z P_{z'}\ge(D_1-1)^{s-1}\). Use
\(D_1-1\ge D_1(1-q^{-6})\), so the numerator in the
product of the two inequalities is at least
\(\tfrac12 h q^{2l-2}D_1^{s+2}(1-q^{-6})^{s-1}\).
Substitution of \(a=h q^{s+2l-1}\) gives
\[
     64s^4 >
       \frac{|zz'|D_1^2P_zP_{z'}}{a^2 h^{2s}}
       \ \ge\ \frac{(1-q^{-6})^{s-1}}{2h^{2s+1}}\,
                           q^{(3l-5)s+4l-6}.
\]
This is impossible. For \(h=1\) the last expression
is at least \(2^{4s+5}(63/64)^{s-1}\).
For \(h=s\), use \(q\ge s+1\ge6\) to bound it below
by \(\tfrac12 6^{2s+5}(63/64)^{s-1}\).
Both bounds exceed \(64s^4\) at \(s=5\), and at
each increment of \(s\) grow by a larger factor.

It remains to control a complement of dimension two.
Here \(s\ge7,\ c=s+3,\ n_u=q^2-1,\ z=h q(q+1-q^2)\).
We need a lower bound on the product of distances at
\(z\) alone. Consider
\[
       D_0(T)=T\prod_{i\in I}(T-y_i),\qquad
       F(T)=\frac{D_0(T)}{d}\left(
           \sum_{i\in I}\frac{c_i d_i}{T-y_i}-\frac B T\right).
\]
The expression in parentheses has expansion
\(\sum_{j\ge0} M_j T^{-j-1}\) at infinity. Since
\(D_0(T)\in\ZZ[T]\) and every \(M_j\) is divisible by
\(d\) by \eqref{eq:sylowALevimom}, \(F\in\ZZ[T]\).
In particular
\[
           F(a)=m_0,\qquad
           F(0)=a\prod_{i\ne0}y_i/Q_0\equiv m_0\pmod a .
\]
As \(h<q\) and \(c=s+3\), we have
\(0<m_0<2h^s<a/2\). Thus every integer congruent to
\(m_0\bmod a\) has absolute value at least \(m_0\).
Applying this to \(F(0)\) gives
\begin{equation}\label{eq:sylowLevicancelproduct}
      \prod_{i\ne0}|y_i|\ge m_0 Q_0/a,\qquad
      \prod_{i\ne0}\frac{|y_i|}{a-y_i}\ge1/B .
\end{equation}
For the second inequality use the defining product at
\(a\). For negative coordinates each ratio is less than
\(q^{-s}\), and for positive ones each is less than
\(1/(q-1)\le1\). Since \(B<Q_0=q^{cs/2}\), the number
of negative coordinates is at most \(c/2-1\).

For positive \(y_i\), the distance to \(z<0\) exceeds
\(y_i\). For a negative coordinate, even in case of
coincidence, one has
\[
  |y_i|\le (1+|z|)\max(1,|z-y_i|),\qquad
                 1+|z|\le h q^3(1-1/q).
\]
Combining these estimates with
\eqref{eq:sylowLevicancelproduct}, we obtain
\[
     P_z\ \ge\ \frac{m_0 Q_0}{a\,[h q^3(1-1/q)]^{c/2-1}} .
\]
Use \(|z|\ge h q^3/4,\ D_1\ge q(q^2-1)\ge3q^3/4\)
and write \(E=(s-5)(s+1)/2\). Substitution using
\(9+(s-7)c/2=E+1\) gives
\[
 \frac{|z\Delta|P_z}{a h^s}
  \ \ge\ \frac{3m_0}{16h^s}
         \frac{q^{E+1}}{h^{c/2}(1-1/q)^{c/2-1}} .
\]
If \(h=1\), \(m_0=1\). The right hand side is then
at least \(\tfrac3{16}\,2^{E+1}\cdot16\) for \(q=2\),
or \(\tfrac3{16}\,3^{E+1}\) for \(q\ge3\).
If \(h=s\), the product at \(a\) gives
\(m_0/h^s\ge(1-1/q)^{s-1}>1/3\), since
\(q\ge s+1\) and \((1+1/s)^s<\exp(1)<3\).
The lower bound is now at least
\[
        \frac1{16}\frac{(s+1)^{E+1}}{s^{(s+3)/2}} .
\]
All three lower bounds exceed \(8s^2\) for \(s\ge7\).
For the last one this follows at the lower endpoint from
\((8/7)^5\cdot 8^4>128\cdot7^2\), and thereafter
\(E+1-(s+3)/2\ge9\) for integers \(s\ge8\).
For the first two use \(E=8\) at \(s=7\) and
\(E(s+1)-E(s)=s-3/2\), viewing \(E\) as a polynomial.
This again contradicts \eqref{eq:sylowLevicost}.

Thus \(\Delta=0\) and \eqref{eq:sylowLevierror} gives
the required vanishing. Apply Lemma~\ref{lem:sylowscale}
and Remark~\ref{rem:h}, using Proposition~\ref{thm:sylowALevigaps}.
\end{proof}

\subsection{The two largest nonunit nodes}

The identification at this point concerns the degree
and one eigenvalue. We first identify two entire
forgetful characters.
\begin{corollary}\label{cor:sylowLevitwolifts}
Under the hypotheses of Theorem~\ref{thm:sylowLeviCancel},
the two largest nonunit coordinates among the constant
positions give simple lifts of the two corresponding
ordinary unipotent irreducibles, of twist one. If
\(l+1<s\), the first of these is the two-row
character for \((s-1,l+1)\).
\end{corollary}
\begin{proof}
Order the \(s\) positive coordinates after division by
\(h\) as \(Z_0>Z_1>\cdots>Z_{s-1}\), reindexing
the rows in this proof, and let \(D_i\) be the
corresponding absolute degrees. Comparison of residues
in the constant polynomial of Lemma~\ref{lem:sylowendmoments}
shows that the signs alternate starting with the unit,
and that for \(0\le i<s-1\),
\[
  \frac{D_{i+1}}{D_i}=
  \frac{Z_i}{Z_{i+1}}\prod_{j\ne i,i+1}
                 \frac{|Z_i-Z_j|}{|Z_{i+1}-Z_j|}.
\]
Here the zero coordinate has already contributed the
first factor. Write \(Z_i/Z_{i+1}=q^b\).
Every factor at \(j>i+1\) exceeds \(q^b\).
The product at \(j<i\) is strictly greater than
\(\prod_{a=1}^{b}(1-q^{-a})\), by completing the
finite product of factors
\((1-q^{-a})/(1-q^{-a-b})\) over the distinct
exponent differences \(a>0\) to the infinite telescoping
product. Thus \(D_{i+1}/D_i>q^{s-2-i}\), since
\(q^b\prod_{a=1}^b(1-q^{-a})\ge1\).
Also
\[
       B/D_{s-1}=\prod_{i<s-1}(1-Z_{s-1}/Z_i)>1/4 .
\]
As \(s\ge5\), the degrees increase strictly and
\(D_{s-1}/D_1>q^{2s-7}\ge8\) by using just the
ratios at \(i=1,2\). In particular \(D_1<B\).

Now Lemma~\ref{lem:sylowLevipair} gives
\(\langle\chi_i,R^0-\varrho_{\ell,a'}\rangle=c_i\)
at the constant positions. At the first position after
the unit the sign is negative. The term
\(\varrho_{\ell,a'}\) is too large, so some negatively
signed unipotent character occurs. The smallest such
character already has degree \(D_1\), hence exhausts
the row. At the next position some positively signed
unipotent character must occur. The trivial character
is absent because the position is noncanonical, and
the next positive degree \(D_2\) exhausts this row.
Trivial twist follows from the local description of
these positions. The partition assertion follows by
\eqref{eq:rimshapes} when \(l+1<s\).
\end{proof}

\section{Individual lifts of the entire signed unipotent row}
\label{sec:sylowLeviVariance}

The eigenvalue of a class sum on the forgotten character
of a central simple is a mean of ordinary eigenvalues.
Knowing that mean need not identify the constituents.
We use the \emph{ordinary} square of the class sum to
compute their variance. An individual divisibility
condition rules out positive variance.

\Needspace{8\baselineskip}
\begin{theorem}\label{thm:sylowLeviVariance}
Under the hypotheses of Theorem~\ref{thm:sylowLeviCancel},
every constant position \(i\in I\) forgets to the single
unipotent irreducible specified by its coordinate in
Theorem~\ref{thm:sylowLeviCancel}. Thus all \(s\)
irreducibles obtained by adding an \(s\)-rim hook to
\((l)\) lift individually, with twist one, and
\[
       F C=R^0,\qquad
       F V^\ell_{a'}=\operatorname{Ind}_T^G(1-\xi_\ell^{a'})
                   \quad(\ell\in\pi,\ 0\ne a'\bmod R_\ell).
\]
For each varying lift \(Y\) and every central simple \(Z\),
\[
                     q^{s+2l-1}\mid d_Z-\lambda_Y(Z)
\]
in the algebraic integers, including when \(s\mid q-1\).
\end{theorem}
\begin{proof}
Write \(Z_i=y_i/h=q^{c-j_i}\) on \(I\), with
\(j_0=0<j_1<\cdots<j_{s-1}\). Here \(Z_0=C_0=q^c\).
Retain the extra index \(*\) for the chosen varying lift,
at \(y_*=Z_*=0\). Use \(W_i=c_i d_i,\ W_*=-B\).
The moments through \(s-1\) vanish, and the moment
of order \(s\) is \(h^s d\) by the product at \(a\).
Indeed
\(C_0\prod_{j\in J}(C_0-q^{c-j})=C_0^s L=d\).
Thus \(m_0=h^s\) and
\begin{equation}\label{eq:sylowLeviDerivative}
     W_i\prod_{k\ne i}(Z_i-Z_k)=d\qquad(i\in I\cup\{*\}),
\end{equation}
by the constant polynomial argument, now on the \(Z_i\).
The asserted divisibility follows already from
\eqref{eq:sylowALeviY}, since \(h\) is prime to \(q\).

\stage{Two squares}
Let \(K_g\) be the ordinary class sum of \(g\) in
\(\CC G\). For a transvection \(u\) write
\[
 K_u^2=\sum_{[g]} b_g K_g,\qquad
 H_2=\sum_{[g]} b_g X_g,\qquad B_2=H_2-X^2 .
\]
The last square is fusion multiplication. Augmentation in
the group algebra gives \(\deg H_2=d_X^2\), so \(\deg B_2=0\).
For each ordinary irreducible \(\rho\), let
\(\kappa_\rho=d_X\rho(u)/\rho(1)\).
By the canonical formula the nonnegative weights
\[
                \frac{[\chi_i:\rho]\,\rho(1)}{d_i}
\]
sum to one, and \(\lambda_i(X),\lambda_i(H_2)\)
are the means of \(\kappa_\rho,\kappa_\rho^2\)
respectively. These are real since \(u\) is conjugate
to its inverse. Consequently
\[
       \delta_i:=\lambda_i(B_2)
          =\sum_\rho\frac{[\chi_i:\rho]\,\rho(1)}{d_i}
                                      (\kappa_\rho-\lambda_i(X))^2
\]
is a nonnegative rational integer, by rationality of
the transvection ratios and integrality of fusion eigenvalues.
It vanishes at \(0,1,2,*\), by
Corollary~\ref{cor:sylowLevitwolifts} and
Theorem~\ref{thm:sylowALevi}. At every constant position
we have
\[
                         R\mid\delta_i
\]
by \eqref{eq:sylowLevicong} extended linearly to \(B_2\),
since \(\deg B_2=0\).
Here and below \(1,2\) as position indices mean the
first and second nonunit rows in the indicated order.

\stage{The individual divisor}
Fix \(3\le i<s\) and let
\[
       L_i=Z_i(Z_0-Z_i)(Z_1-Z_i)(Z_2-Z_i)>0 .
\]
In \eqref{eq:sylowALevimom} take the polynomial with
simple roots \(y_k\) for \(3\le k<s,\ k\ne i\), monic
of degree \(s-4\), and include the test \(B_2\).
Only position \(i\) remains. The additional-test
divisibility proved after \eqref{eq:sylowALevimom} and
\eqref{eq:sylowLeviDerivative} give
\[
 \frac{W_i\delta_i}{d}
    \prod_{\substack{3\le k<s\\ k\ne i}}(y_i-y_k)
     =-\frac{h^{s-4}\delta_i}{L_i}\in\ZZ .
\]
Each prime of \(R\) has order \(s\) on \(q\), and
the exponents \(j_k\) are pairwise distinct modulo \(s\).
Thus \(\gcd(R,L_i)=1\), so the last integer is divisible
by \(R\). A nonzero variance would give
\begin{equation}\label{eq:sylowLeviVlower}
             \frac{\delta_i}{L_i}\ge\frac R{h^{s-4}}>16 .
\end{equation}
Indeed for \(h=1\) we have \(T_s\ge2^5-1\).
For \(h=s\) use \(T_s/h^{s-3}>q^2\) and \(q\ge6\).

\stage{The upper bound}
The trivial constituent is absent at \(i\), so
\(-t\le\kappa_\rho\le d_X/q\) on every constituent
by Lemma~\ref{lem:contentratio}. Taking the mean of
\((d_X/q-\kappa_\rho)(\kappa_\rho+t)\ge0\) gives
\[
     \delta_i\le(d_X/q-\lambda_i(X))(\lambda_i(X)+t)
            \le \frac{t A}{q}\big(A T_l+T_s Z_i\big),
\]
since \(\lambda_i(X)=b+T_s Z_i>0\).
Now \(t A=C_0 T_s+A T_l\) and
\(A T_l/(C_0 T_s)<q^{-s}\). Moreover the three
positive differences \(j_i-j_k\), \(k=0,1,2\), are
distinct, so
\[
     \prod_{k=0}^2(1-Z_i/Z_k)
            \ge (1-2^{-1})(1-2^{-2})(1-2^{-3})=21/64 .
\]
It follows that
\[
    \frac{\delta_i}{L_i}
      < \frac{64}{21}
         \frac{T_s^2}{q Z_1 Z_2}\,(1+q^{-s})(1+q^{j_i-s}).
\]
Here \(T_s<2q^{s-1}\) and
\(1+q^{j_i-s}\le q^l(1+q^{-l})\le(5/4)q^l\), since
\(j_i\le s+l\) and \(l\ge2\). Also
\[
               2s-3-2c+j_1+j_2+l\le0 .
\]
Indeed \(j_1+j_2\) equals \(2l+3\) plus an increment
caused by the omission of \(s\). The increment is zero for \(s-l\ge3\), one for \(s-l=2\),
and two for \(s-l=1\). It is at most \(l-2\) since
\(s\ge5\). Consequently the last upper bound is less than
\[
                \frac{64}{21}\cdot4\cdot
                             \frac{33}{32}\cdot\frac54
                             =\frac{110}{7}<16 .
\]
This contradicts \eqref{eq:sylowLeviVlower}.
Thus all the variances vanish.

\stage{Identification}
Every constituent of \(\chi_i\) has transvection
eigenvalue exactly \(b+T_s Z_i\).
In \(R^0-\varrho_{\ell,a'}\) just one irreducible
has this value, by Proposition~\ref{prop:ordinarydifference}. It must occur in \(\chi_i\) by
Lemma~\ref{lem:sylowLevipair}, since \(c_i\ne0\).
Its degree is \(d_i\), so it exhausts \(\chi_i\).
This proves the identifications and both character
equalities. The twist assertion follows from the
principal local array, as in
Corollary~\ref{cor:sylowLevitwolifts}.
\end{proof}

\section{Transfer to an odd composite cycle}
\label{sec:sylowLeviSinger}

Let \(r\) be the odd member of \(\{n,n-1\}\), and
\(n=r+\epsilon\). Assume \(r\) composite, so \(n\ge9\).
The estimates for one long column will give fewer moments
than the univariate argument could require. Two ingredients
make up the difference. The ordinary class product puts a
support bound on the variance, and the shorter cycles give
specific positions at which that variance vanishes.

\subsection{From class products to fusion multiplicities}
\label{sec:classproduct}

We give a way to obtain positive lower bounds for many
multiplicities simultaneously. The method works for any
finite group with the given character ring. It uses the
multiplication of the canonical algebra, in addition to its
decomposition into simple objects. For background on the
categorical class algebra see \cite[Sections 3 and 6]{Shi}.

\begin{proposition}\label{prop:classproduct}
For any \(x,y\in G\), the object \(X_x\otimes X_y\) in
the center contains \(X_{xy}\). More generally, if a class
meets a product of given classes, its label is a constituent
of the product of the associated labels.
\end{proposition}

\begin{proof}
Write \(A=I(\mathbf1)\) in this proof, with \(I\) the
right adjoint of \(F\). Its multiplication is the one
induced by the lax monoidal structure of the adjoint.
In particular the counit \(\varepsilon:F(A)\to\mathbf1\)
is an algebra map. Use the induced pivotal structure on the
center, so \(F\) preserves partial traces. For each class
let \(u_g:\mathbf1\to F(A)\) be the
map landing in \(F(X_g)\) with \(\varepsilon u_g=1\).
It exists and is unique since that summand contains
the unit once and the restriction of the counit is adjoint
to the nonzero inclusion of \(X_g\) in \(A\).

For \(u:\mathbf1\to F(A)\), use the half-braiding of \(A\)
to define
\[
        a_u(V)=(1_V\otimes\varepsilon)c_{A,V}(u\otimes1_V),
                                 \qquad V\in\mathcal C .
\]
This is a natural endomorphism of the identity. Suppressing
associativity constraints, if \(\mu\) denotes the multiplication
on \(F(A)\), then
\begin{align*}
 a_{\mu(u\otimes v)}(V)
   &=(1_V\otimes\varepsilon\otimes\varepsilon)
     (c_{A,V}\otimes1)(1\otimes c_{A,V})
                       (u\otimes v\otimes1_V)\\
   &=a_u(V)a_v(V).
\end{align*}
The first equality uses the half-braiding of the tensor
product, naturality for multiplication and
\(\varepsilon\mu=\varepsilon\otimes\varepsilon\).
We can also evaluate the
trace at \(V=F(i)\) for any central simple \(i\), obtaining
\[
                \operatorname{Tr} a_{u_g}(F(i))
                   =\frac{D S_{X_g^*,i}}{d_{X_g}}
                   =\chi_i(g^{-1}).
\]
Let \(\iota_g:\mathbf1\to F(X_g)\) be \(u_g\) with
codomain restricted to the summand, and let \(\varepsilon_g\)
be the restriction of the counit. The half-braiding of \(i\)
is natural for \(\iota_g\) in \(\mathcal C\), so
\(c_{i,F(X_g)}(1_{F(i)}\otimes\iota_g)=
\iota_g\otimes1_{F(i)}\). Thus the trace on the left is
\[
 \varepsilon_g\, F\!\left(
      \operatorname{ptr}_i(c_{X_g,i}c_{i,X_g})\right)\iota_g ,
\]
where the partial trace is over the first tensor factor.
This partial trace is an endomorphism of the simple
\(X_g\) in the center. Its scalar is the full trace
divided by \(d_{X_g}\), namely
\(D S_{X_g^*,i}/d_{X_g}\) in our convention. Finally use
\(\varepsilon u_g=1\) and \(X_g^*=X_{g^{-1}}\), the latter
following from \eqref{eq:can} and the independence of the
rows of \(S\).

The \(\chi_i\) span the space of class functions since
the rows \(S_{X_g,-}\) are independent. If \(A_\rho\)
is the scalar of \(a_{u_g}\) on the simple of \(\mathcal C\)
labeled by \(\rho\), we have
\[
  \sum_\rho [\chi_i:\rho]\rho(1) A_\rho=\chi_i(g^{-1})
                    \qquad\text{for every }i.
\]
Thus \(A_\rho=\rho(g^{-1})/\rho(1)\).
These are precisely the scalars of
the ordinary normalized class sums
\(\sum_{h\in g^G} h^{-1}/|g^G|\). They separate the basis
\((u_g)\) by character orthogonality. The multiplication
in this basis is therefore the ordinary product of
normalized class sums, since inversion acts by an algebra
automorphism on the center of the group algebra. In
particular the coefficient of \(u_z\) in
\(\mu(u_x\otimes u_y)\) is
\[
       \frac{\big|\{(a,b)\in x^G\times y^G:ab\in z^G\}\big|}
            {|x^G|\,|y^G|}.
\]
For any number of factors the coefficient at a class meeting
the given product is strictly positive. Its nonvanishing
requires that the iterated multiplication in the center
have a nonzero component from the given simple summands
to the indicated one. This proves the assertion.
\end{proof}

\subsection{A dimension argument for spaces of products}

We need the following special case of the linear Kneser
inequality of Mirandola and Z\'emor \cite[Theorem 3.3]{MZ}.
Indeed, in the notation of the lemma, the stabilizer
\(\{f\in\CC^J:fUV\subseteq UV\}\) is a unital algebra contained
in \(UV\), since \(1\in UV\). A nonconstant element would give
the indicator of a nonempty proper level set by polynomial
interpolation. The stabilizer therefore has dimension one.
We include a direct proof.

\begin{lemma}\label{lem:rankproducts}
Let \(U,V\subset\mathbb C^J\) be linear subspaces on a
finite nonempty set, each containing the constant function
one. Let \(UV\) be the span of their pointwise products.
If \(UV\) contains no indicator of a nonempty proper
subset, then
\[
                     \dim UV\ge\dim U+\dim V-1.
\]
\end{lemma}

\begin{proof}
Write evaluation at position \(i\) on the two spaces
as \(u_i,v_i\). Choose a set \(B\) indexing a basis
of the span of the tensors \(u_i\otimes v_i\).
For each index outside \(B\) mark the set of basis
positions with nonzero coefficients in its expansion.
These marked sets connect \(B\). Otherwise choose a linear
functional on the tensor span equal on one component
to the evaluation by \(1\otimes1\), and zero on all
others. Each outside index is supported on a single
component, and its coefficients sum to one by contraction
with \(1\otimes1\). The functional extends to the full
tensor space, so its values give a function in \(UV\).
This is a forbidden indicator.

Start with singletons and join parts whenever a marked
set meets more than one of them. For each part \(D\)
we maintain
\[
 \dim\langle u_i:i\in D\rangle+
 \dim\langle v_i:i\in D\rangle\le |D|+1 .
\]
This holds for singletons. When \(j\) parts are joined,
use the direct sums of their respective first and
second spaces. The indicated expansion in these direct
sums is a block diagonal matrix with \(j\) nonzero blocks.
Indeed each block is a nonempty combination with nonzero
coefficients of distinct basis tensors. The rank is
therefore at least \(j\). On mapping each direct sum
by addition to the actual span it becomes a tensor
of rank one. Thus at least \(j-1\) is lost from the sum
of the two dimensions, since taking quotients in the
two factors lowers rank at most by the sum of the kernel
dimensions. This proves the maintained inequality.
Finally the spans on \(B\) are the full dual spaces. To see this,
contract the expansions by the constant function on
either side. Since \(|B|=\dim UV\), the claim follows.
\end{proof}
\Needspace{5\baselineskip}
\begin{lemma}\label{lem:sylowLeviRank}
Let \(n\ge3\), and let \(2\le j\le K<n\) be integers with
\begin{equation}\label{eq:sylowLeviRank}
               2K-\lceil K/j\rceil\ge n,\qquad
               2K\ge n+j-2.
\end{equation}
Use positions \(I\cup\{*\}\) with nonzero integral
weights \(W_i\) having no nonempty proper subsum zero.
Let \(x_i,y_i\) be rational numbers with \(x\) nonconstant,
\(x_*=y_*=0\), and suppose
\[
          \sum_i W_i x_i^a y_i^b=0
                      \quad(a,b\ge0,\ a+2b\le K).
\]
Suppose at least \(j+1\) distinct \(x\)-values occur
at positions with \(y_i=0\). Let \(\ell>n\) be prime,
and assume
\begin{enumerate}
 \item \(W_i\equiv b_i\bmod\ell\) for \(i\in I\), with
 positive integers \(b_i\) summing to \(n\).
 \item each \(x_i\) is integral at \(\ell\), and the
 distinct nonzero \(x\)-values at positions with \(y_i=0\)
 reduce to distinct \(n\)-th roots of unity modulo \(\ell\).
\end{enumerate}
Then \(y_i=0\) everywhere.
\end{lemma}
\begin{proof}
For \(a\le K\) write \(U_a\) for the space of evaluations
of polynomials in \(x,y\) of weighted degree at most \(a\),
with weights one and two. Its dimension is at most
\(|I|\le n\) and it contains no indicator of a nonempty
proper subset. This follows from the vanishing functional
and the subsum condition. There are at least \(K+2\)
distinct \(x\)-values, since otherwise Vandermonde inversion
would give sum zero at each level of the nonconstant \(x\).

Let \(b\) be the number of distinct \(x\)-values at
positions with \(y_i\ne0\). Suppose \(b\ge j-1\).
For every \(1\le a\le j\) the following \(2a\) terms
are linearly independent as functions on the positions,
\[
                 1,x,\ldots,x^a,\ y,xy,\ldots,x^{a-2}y ,
\]
omitting all terms in \(y\) for \(a=1\).
Indeed setting \(y=0\) first kills the pure polynomial
by the \(j+1\) distinct values. The coefficient of \(y\)
then vanishes on at least \(j-1\) distinct values.
Split \(K\) as a sum of \(\lceil K/j\rceil\) positive
integers \(a\le j\). Apply Lemma~\ref{lem:rankproducts}
successively to the corresponding spaces \(U_a\).
We get
\[
               \dim U_K\ge 1+2K-\lceil K/j\rceil>n,
\]
a contradiction. Hence \(b\le j-2\).

Over the residue field consider the monic polynomial
\[
                P(T)=\prod_{i\in I}(T-\bar x_i)^{b_i}.
\]
The first \(K\) power sums of its roots vanish. Indeed reduce
only the moments with \(b=0\) and \(1\le a\le K\), using
\(x_*=0\). No integrality of the \(y_i\) is needed.
Since \(K<n<\ell\), Newton's identities give
\(\deg(P-(T^n-1))\le n-K-1\) unless the difference
is zero. Yet at least \(K+1-b\) distinct nonzero
\(x\)-values occur at positions with \(y_i=0\), and
each reduces to a common root. Since
\(K+1-b\ge K+3-j>n-K-1\), the polynomials agree.
The roots are all simple and nonzero since \(\ell>n\).
Thus each \(b_i=1\), the reductions of the \(x_i\) on
\(I\) are distinct and nonzero, and the original \(x_i\)
are distinct even after including zero at \(*\). There
are at most \(j-2\) positions with \(y_i\ne0\).
The equations with the first power of \(y\) and
powers \(0,\ldots,K-2\) of \(x\) now give the conclusion
by Vandermonde inversion.
\end{proof}

\subsection{The long column and its intersections}

Use the notation of \eqref{eq:cycles} with \(s=r,\ l=\epsilon\).
In particular \(c=r+2\epsilon-1\), \(Q_0=Q\), and \(d=QB\).
The quantity \(R\) is the product of the full parts at
primes \(\ell\) with \(\ord_\ell(q)=r\). It is at least
\(2r+1\). Here it need not equal \(T_r/(r,q-1)\).
Assume for now that \(R>n^2\) or \(q=2\).

Every nonunit constant position has degree divisible by \(p\).
Otherwise Proposition~\ref{thm:syloworbit} forces all
constituents to be unipotent, using the root orbit if
\(R>n^2\), or \(H=1\) and \(R\ge2r+1>3n/2\) if \(q=2\).
Such a position is noncanonical and every nontrivial unipotent
degree is divisible by \(q\), a contradiction. Thus
Theorem~\ref{thm:sylowLevilifts} applies by
Proposition~\ref{prop:ordinarydifference}. Choose one
\(\ell\mid R\) and one \(a\) of additive order \(\ell\)
modulo \(R_\ell\), and write
\begin{equation}\label{eq:longAcolumn}
 Z=V^\ell_a=\sum_{i\in I} c_i e_i-e_{Y_*},\qquad
       \sum_{i\in I} c_i\chi_i=R^0,\qquad
                      \chi_{Y_*}=\varrho_{\ell,a}.
\end{equation}
Define weights, nodes and variances on \(I\cup\{*\}\) by
\begin{equation}\label{eq:longweights}
 \begin{gathered}
   W_i=c_i d_i\ (i\in I),\qquad W_*=-B,\\
   x_i=\frac{\lambda_i(X)-b}{T_r},\qquad
   y_i=\lambda_i(B_2),\qquad b=A T_\epsilon-t ,
 \end{gathered}
\end{equation}
where \(*\) indexes \(Y_*\) and \(B_2\) is the difference
of squares in Section~\ref{sec:sylowLeviVariance}.
These numbers are rational, \(x_0=q^c\), \(x_*=0\),
and \(y_0=y_*=0\).

\begin{lemma}\label{lem:sylowLeviSinger}
For each prime \(n/2<s\le n-2\), some constant position
in \eqref{eq:longAcolumn} forgets to the single unipotent
character \(\rho_s\) of the \emph{long} expansion in
Proposition~\ref{prop:ordinarydifference}. It has
\(x_i=q^{c-s}\) and \(y_i=0\).
\end{lemma}
\begin{proof}
Choose a prime \(\nu\) with \(\ord_\nu(q)=s\) and
one shorter column \(Z'\) at \(\nu\). We first show
\(\langle Z,Z'\rangle=0\). Every position in the support
of \(S Z\) has degree divisible by \(d\) by
Proposition~\ref{prop:positive}.
The long torus order is prime to \(\nu\), since
\(s<r<2s\). Hence these degrees contain the full
\(\nu\)-part of \(D\). By Lemma~\ref{lem:local} the
local group at \(\nu\) fixes \(S Z\), so also \(Z\),
since \(S\) normalizes that local group.
The vector \(Z\) is orthogonal to each canonical
\(e_{X_z}\), \(1\ne z\in P_\nu\), by
Theorem~\ref{thm:heightzero}. The local translates
of these vectors span a space containing \(Z'\),
which proves orthogonality.

The shorter column has been identified position by
position in Theorem~\ref{thm:sylowLeviVariance}.
The shorter and longer signed unipotent expansions
have just two common terms. Indeed the short list
has the unit and the shapes in \eqref{eq:rimshapes}
with \(l=n-s\ge2\). For \(\epsilon=0\) the long
list consists of hooks. For \(\epsilon=1\) its
nontrivial terms are \((1^n)\) and
\((n-j,2,1^{j-2})\) for \(2\le j\le n-2\).
The intersection apart from the unit has short index
\(n-\epsilon\) and long index \(s\). In fact with
\(\epsilon=0\) the only short nonunit hook has shape
\((l,1^s)\). With \(\epsilon=1\) the first family in
\eqref{eq:rimshapes} has second row at least three, and
the second has second row two only at short index \(n-1\),
giving \((l,2,1^{s-2})\). Neither family gives \((1^n)\).

Every other term of the short list, including its varying
character, vanishes on an element of order \(\ell\) in
the long torus. For unipotents expand in flag characters.
The invariant flags for the long element count flags
of subsets fixed by a permutation of cycle type
\((r,1^\epsilon)\), because the field block is irreducible
and the other block is at most a line. The corresponding
permutation characters on flags of subspaces and flags of
subsets have identical Schur expansions by the characteristic
map. These expansions span, since products of complete
symmetric functions span. Thus each unipotent value is the
corresponding symmetric group character value. It vanishes
off the long list by Murnaghan--Nakayama. For the varying
character there
is no invariant \(s\)-space. Reduction at \(\ell\)
now shows that each of these other degrees is divisible
by \(\ell\). All positions of \(Z\) have degree prime
to \(\ell\) by Theorem~\ref{thm:heightzero}.

Only the two common unipotents of the short list can
therefore contribute to the inner product. The unit
contributes one. The other position must contribute
minus one, so belongs to the support of \(Z\).
It is constant since its image differs from
\(\varrho_{\ell,a}\). Its scalar and variance follow
from \eqref{eq:longAroots} and irreducibility.
\end{proof}

\subsection{Forcing the Steinberg character}

\begin{theorem}\label{thm:sylowLeviSinger}
Suppose \(R>n^2\) or \(q=2\). Assume that for some
integers \(2\le j\le K<r\) there are at least \(j-1\)
primes in \((n/2,n-2]\), and
\begin{equation}\label{eq:sylowLeviSinger}
       2K-\lceil K/j\rceil\ge r,\qquad
       2K\ge r+j-2,\qquad
                       2r(d_X/R)^K<d .
\end{equation}
Then \(\St\) has an individual lift, and the main theorem
holds.
\end{theorem}
\begin{proof}
On \(I\cup\{*\}\) the weights have sum zero and no
nonempty proper subsum vanishes. Indeed \(W_i\equiv c_i^2\bmod R\)
on \(I\), and the positive squares sum to \(r<R\).
Use a complement for a subsum involving \(*\).

Recall the functional \(\mathfrak m_Z\) of
Section~\ref{sec:long}. We claim
\[
             \mathfrak m_Z(X^k)=0\qquad(0\le k\le K).
\]
Degree zero starts the induction. At the next step the
lower moments permit replacing \(X^k\) by
\((X-d_X\mathbf1)^k\). At every position
\(\lambda_i(X)\equiv d_X\bmod R\) by
\eqref{eq:sylowLevicong} and Lemma~\ref{lem:collapsed}.
Hence \(R^k\mid\mathfrak m_Z(X^k)\). It is also
divisible by \(d\), and \((d,R)=1\). By \eqref{eq:positive}
its absolute value is at most \(2r d_X^k<d R^k\),
using \(d_X=T_n(A-1)\ge T_r\ge R\) and
\eqref{eq:sylowLeviSinger}.
It is a rational integer by \eqref{eq:sylowAprimebound},
proving the claim.

By \eqref{eq:positive}, all summands of each such \(X^k\)
are outside the support of \(S Z\).
Proposition~\ref{prop:classproduct} shows that every simple
in the support of \(B_2\) occurs in \(X^2\). Thus a product
of \(a\) factors \(X\) and \(b'\) factors \(B_2\) has support
contained in the support of \(X^{a+2b'}\). Expand each
signed factor in simples, and use nonnegative product
multiplicities. Thus \(\mathfrak m_Z(X^a B_2^{b'})=0\)
for \(a+2b'\le K\). The shift by \(b\) only introduces
terms with fewer factors \(X\). After the shift and
rescaling in \eqref{eq:longweights} this gives
\[
             \sum_{i\in I\cup\{*\}}W_i x_i^a y_i^{b'}=0
                           \qquad(a+2b'\le K).
\]
Lemma~\ref{lem:sylowLeviSinger}, together with the unit
and the varying position, gives at least \(j+1\)
distinct \(x\)-values at variance zero.

Take the prime \(\ell\) used in \(Z\). Then
\(\ell>r\) and \((T_r)_\ell=R_\ell\), so each \(x_i\)
is integral at \(\ell\), since
\(\lambda_i(X)\equiv d_X\bmod R\) and
\(d_X-b=T_r q^c\). Suppose \(y_i=0\) and \(x_i\ne0\).
All constituents of \(\chi_i\) have the same transvection
scalar. By Lemma~\ref{lem:sylowLevipair} one of them occurs
in \(R^0-\varrho_{\ell,a}\), since its pairing is \(c_i\ne0\).
It cannot be \(\varrho_{\ell,a}\), which has \(x\)-value
zero. Thus \(x_i\) is on the list \eqref{eq:longAroots}.
Those powers of \(q\) reduce to distinct \(r\)-th roots
modulo \(\ell\), since \(\{0\}\cup J\) is a full residue
system modulo \(r\). Apply Lemma~\ref{lem:sylowLeviRank}
with \(r\) in place of \(n\) and \(b_i=c_i^2\).
All variances vanish.

Finally the Steinberg character occurs with sign
\(\tau=\pm1\) in \(R^0\), hence at some constant position
by \eqref{eq:longAcolumn}. At every such position all
constituents have transvection scalar zero, so
\(\chi_i=m_i\St\) by Lemma~\ref{lem:contentratio}.
The ordinary pairing gives \(c_i=\tau m_i\).
Comparing Steinberg coefficients in \eqref{eq:longAcolumn}
gives \(\sum m_i^2=1\) over these positions. This proves
an individual lift of dimension \(Q\), a power of \(p\).
Proposition~\ref{prop:braidend} finishes the proof.
\end{proof}

\section{Uniform estimates and completion of the proof}
\label{sec:sylowLeviOdd}

We verify the hypotheses of Theorem~\ref{thm:sylowLeviSinger}
for every odd composite \(r\). The estimates depend on the
factorization of the integer \(r\). They require no checks
of individual groups or character tables.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:longAarith}
Let \(r\) be odd and composite and \(n=r+\epsilon\),
\(\epsilon\in\{0,1\}\). With the long cycle of length \(r\)
the hypotheses of Theorem~\ref{thm:sylowLeviSinger} hold
for every \(q\).
\end{lemma}
\begin{proof}
Write \(\nu=\omega(r)\) for the number of distinct prime
factors, \(g=\varphi(r)\), and \(e=\Phi_r(q)/R\), with
\(\Phi_r\) the cyclotomic polynomial. We first show
\begin{equation}\label{eq:longAphi}
     e\le r/3,\qquad
     \Phi_r(q)>(1-q^{-1})q^g,\qquad g\ge2\sqrt r .
\end{equation}
For an odd prime \(P\nmid q\) put \(a=\ord_P(q)\).
In \(q^m-1\) its valuation is zero unless \(a\mid m\),
and then equals \(v_P(q^a-1)+v_P(m/a)\).
Factoring into cyclotomic polynomials, or applying
M\"obius inversion, shows that \(P\) can contribute
to \(e\) only when \(r=a P^b\) with \(b\ge1\), and
then to exponent one. Such a prime is the largest prime
factor of \(r\) since \(a\mid P-1\). The prime two cannot
contribute, since for odd \(q\) all odd powers give the
same valuation of \(q^m-1\) at two.
Thus \(e=1\) or \(e=P\le r/3\).

For the middle inequality use
\(\Phi_r(q)/q^g=\prod_{d'\mid r}(1-q^{-d'})^{\mu(r/d')}\).
If \(1-q^{-1}\) is absent from the numerator, discard
the denominator. The product of the remaining numerator
factors is at least one minus the corresponding finite
sum of \(q^{-d'}\), and that sum is strictly less than
\(\sum_{d'\ge2}q^{-d'}=1/(q(q-1))\le q^{-1}\).
If the first factor is present then \(\mu(r)=1\), and the denominator
has a factor \(1-q^{-D'}\) at the smallest prime \(D'\)
of \(r\). The other numerator factors have product greater
than \(1-q^{-D'}\), by the tail starting at \(D'+1\).
Finally \(\varphi(r)/\sqrt r\) is multiplicative, at
least one on odd prime powers, at least two on powers of
exponent at least two, and at least \(8/\sqrt{15}>2\)
on two distinct odd primes. This proves \eqref{eq:longAphi}.
For \(q\ge3\) it follows that
\[
            R> 2\cdot 3^{2\sqrt r}/r>(r+1)^2\ge n^2 .
\]
The middle inequality holds at \(r=9\) and remains strict
since \(\log(3)/\sqrt r\ge3\log(3)/r>1/r+2/(r+1)\).

\stage{Choice of the two integer bounds}
Take
\begin{equation}\label{eq:longAj}
 j=\begin{cases}
       2&\nu=1,\\
       3&\nu=2,\ e=1,\\
       4&\nu=2,\ e>1,\\
       2\nu&\nu\ge3,
    \end{cases}
       \qquad K=\left\lceil\frac{rj}{2j-1}\right\rceil .
\end{equation}
The corresponding lower bounds for \(r\) are
\(9,15,21,105\cdot3^{\nu-3}\).
In the third line another odd prime divides \(P-1\), so
the largest prime \(P\) is at least seven. These bounds
give \(j\le K<r\) and \(r/(2j-1)\ge j-2\).
In the last line one can start at \(\nu=3\) and use that
tripling the lower bound more than covers the increase
of \((4\nu-1)(2\nu-2)\).
Thus \(2K\ge r+j-2\), and \((2j-1)K\ge rj\)
gives \(2K-\lceil K/j\rceil\ge r\).

Neither \(n\) nor \(n-1\) is prime. By Ramanujan's
elementary estimates \cite[Theorem 1 and (1)]{Sondow},
the number of primes in \((x/2,x]\) is at least
\(1,2,3,5\) for \(x\ge2,11,17,41\), respectively.
Taking \(x=n\) gives the required \(j-1\) primes through
\(\nu=3\). For \(\nu\ge4\), \(n\ge1155\cdot3^{\nu-4}\),
and the same estimates give
\[
      \pi(n)-\pi(n/2)>
       \frac{n/6-3\sqrt n}{\log n}>
                 \frac{n}{14\log n}>2\nu-1 .
\]
Indeed \(\sqrt n>63/2\) gives the middle inequality.
For the last, at \(1155\) use \(\log(1155)<8\).
The function \(x/\log x\) is increasing here, and
tripling its argument more than doubles its value since
\(\log x>2\log 3\).

\stage{The moment estimate}
Put
\[
        b'=g-\frac{(2K-r)(r-1)}K,\qquad
               \delta=(2j-1)K-rj\in[0,2j-2].
\]
Then
\begin{equation}\label{eq:rounding}
 b'=g-\frac{r-1}{j}-\frac{\delta(r-1)}{j K},
 \qquad
   0\le\frac{\delta(r-1)}{j K}<
                    \frac{(2j-2)(2j-1)}{j^2}.
\end{equation}
Use \(d=q^{cr} L\), \(c=r+2\epsilon-1\), and
\(d_X<q^{2(n-1)}/(1-q^{-1})\). Since
\[
          cr-2(n-1)K+gK=K b'+2\epsilon(r-K),
\]
it suffices for the last inequality of
\eqref{eq:sylowLeviSinger} that
\begin{equation}\label{eq:longAcut}
       \left(\frac{q^{b'}(1-q^{-1})^2}{e}\right)^K
                              >2r/L .
\end{equation}
This uses \eqref{eq:longAphi}. For a prime power \(r\)
we can omit one factor \(1-q^{-1}\) on the left, since
\(\Phi_r(q)>q^g\) by its geometric series.

If \(\nu=1\), then \(e\mid q-1\) and
\(b'\ge r/6+1/2\). Indeed for powers of three,
\(K=g=2r/3\) gives equality. For powers of larger
primes, \(g\ge4r/5,\ r\ge25\), and the correction in
\eqref{eq:rounding} is less than \(3/2\).
Moreover
\[
 L>(1-2^{-1})(1-2^{-2})
                \left(1-\sum_{j'\ge3}2^{-j'}\right)=9/32 .
\]
The improved left side of \eqref{eq:longAcut}
is at least
\[
          q^{(b'-1)K}\ge 2^{r(r-3)/9}\ge64r/9>2r/L .
\]
The penultimate inequality is equality at \(r=9\)
and increases relative to its right side thereafter,
since \((2r-3)\log(2)/9>1/r\). The strict product
estimate for \(L\) supplies the strict last inequality
also at \(r=9\).

For the other lines of \eqref{eq:longAj} it suffices
to have \(2^{b'-2}/e>2\). Indeed then the left side of
\eqref{eq:longAcut} exceeds \(2^K>2^{r/2}>8r>2r/L\),
where \(r\ge15\).

If \(\nu=2,\ e=1\), we have \(j=3\).
For \(5\mid r\) there is no rounding correction and
\(g\ge8r/15\), so \(b'\ge r/5+1/3>3\).
If \(5\nmid r\), then \(g\ge4r/7\), \(r\ge21\), and
\[
          b'>5r/21+1/3-20/9>3 .
\]
This proves the required inequality.

If \(\nu=2,\ e>1\), then \(j=4,\ g\ge4r/7\).
For \(7\mid r\) there is no correction and
\(b'\ge9r/28+1/4\), hence
\[
        2^{b'-2}/e\ge3\cdot2^{9r/28-7/4}/r>2
                              \quad(r\ge21).
\]
If \(7\nmid r\), then \(P\ge11,\ r\ge33\) and
the correction is less than \(21/8\). The same lower
bound divided by \(2^{21/8}\) still exceeds two for
\(r\ge33\). Indeed the exponents of two in these two
bounds are \(5\) at \(21\) and greater than \(6\) at \(33\),
respectively. In both ranges \(9\log(2)/28>1/r\), giving
monotonicity.

Finally, if \(\nu\ge3\), the \(i\)-th smallest prime
factor is at least \(i+2\), so \(g\ge2r/(\nu+2)\).
Since \(j=2\nu\), \eqref{eq:rounding} gives
\(b'>r/(2\nu)-4\). Also \(e\le r/15\), whence
\[
         2^{b'-2}/e>15\cdot 2^{r/(2\nu)-6}/r>2 .
\]
The bound increases with \(r\ge105\cdot3^{\nu-3}\),
since \(r\log(2)>2\nu\). It holds at \(105\) for \(\nu=3\).
Replacing \((r,\nu)\) by \((3r,\nu+1)\) increases the
exponent by \(r(2\nu-1)/(2\nu(\nu+1))>2\), more than
compensating for the factor three in the denominator.
This proves the last estimate in
all cases.
\end{proof}

\subsection{Proof of the main theorem}
For \(n=2\) use Corollary~\ref{cor:Aone}. For \(n\ge3\)
take the odd integer \(r\) among \(n,n-1\). If it is
prime, use Theorem~\ref{thm:sylowAprime}. Otherwise
Lemma~\ref{lem:longAarith} verifies the hypotheses of
Theorem~\ref{thm:sylowLeviSinger}. In every case
\[
                        \mathcal C\simeq_\otimes\Rep_\CC G .
\]
This proves the main theorem. \hfill\(\square\)

\subsection{Consequence for Sylow restriction}

We spell out what the theorem gives for a divisibility
test in the center. Write \(P\in\operatorname{Syl}_p(G)\)
and \(Q=|P|\). Call a prime \(\ell\mid D\) \emph{nonadjacent
to \(p\)} if \(\ell\ne p\) and \(G\) has no element of
order \(p\ell\). Such primes are available here. For \(n\ge3\)
take any prime of order \(r\) on \(q\), using the cyclic
centralizer of Lemma~\ref{lem:cycle}. For \(n=2\) use the
odd torus prime in Corollary~\ref{cor:Aone}. In both cases
the centralizer of every element of order \(\ell\) has order
prime to \(p\).

\begin{corollary}\label{cor:sylowfinal}
Suppose \(i,j\) are central simples of degree prime to \(p\).
For each of them assume that its degree is also prime to
some prime nonadjacent to \(p\), possibly different for
the two simples. With \(N_{ij}^k=[i\otimes j:k]\), put
\[
                   \Xi_{ij}=\sum_k N_{ij}^k(1-\theta_k)\chi_k .
\]
Then \(\Xi_{ij}=0\). In particular
\[
 Q\mid\Xi_{ij}(1),\qquad
 \frac{\Xi_{ij}(1)}{Q}
     =\sum_k N_{ij}^k(1-\theta_k)
                    \langle\chi_k|_P,1_P\rangle_P .
\]
No integral form of the associator is required.
\end{corollary}
\begin{proof}
By the main theorem and the induced equivalence on centers,
we can work in the ordinary double of \(G\). The positive
spherical structure and hence the twists are preserved.
A simple in the double is a simple conjugation-equivariant
bundle on \(G\), supported on one conjugacy class, with
degree the class size times the dimension of its fibre
\cite[Proposition 8.3.8 and Examples 8.5.4 and 8.5.6]{EGNO}.
Equivalently the double acts on a \(G\)-graded vector
space, and \(g\) carries the fibre at \(x\) to the fibre at
\(gxg^{-1}\). If the degree is prime to \(p\), a representative
\(x\) of the class can be chosen to centralize \(P\), since
its centralizer contains a Sylow \(p\)-subgroup.

Here \(C_G(P)\le P\). Indeed, take for \(P\) the image of
the upper unitriangular group. A lift of \(x\) commutes
with its elements since a nonidentity central scalar times
a unipotent is no longer unipotent. Commuting with all the
upper elementary matrices forces this lift to be a scalar
matrix plus a multiple of the matrix unit in position
\((1,n)\), proving the claim. Thus \(x\) is a \(p\)-element.
Since the class size is also prime to the specified
\(\ell\), its centralizer contains an element of order
\(\ell\). Nonadjacency forces \(x=1\).

Both bundles are consequently supported at the identity.
The same holds for each summand of their tensor product
by the grading. On the identity fibre the double twist
acts by the identity group element, so \(\theta_k=1\) for
every such summand. Both displayed identities follow
term by term, independently of the original based-ring
labeling.
\end{proof}

\phantomsection
\addcontentsline{toc}{section}{Acknowledgments}
\section*{Acknowledgments}
The National Natural Science Foundation of China supported this work
(Grant~12471031).

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\normalsize
\raggedright

\endgroup
\par\medskip
{\small\noindent\textsc{Beijing Institute of Mathematical Sciences and
Applications, Huairou District, Beijing 101408, China}\par
\noindent\emph{Email address:}
\href{mailto:sebastienpalcoux@gmail.com}{\nolinkurl{sebastienpalcoux@gmail.com}}\par}
\end{document}